\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,etoolbox,needspace,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\BeforeBeginEnvironment{theorem}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{lemma}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{corollary}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{proposition}{\Needspace{6\baselineskip}}
\makeatletter
\appto\th@plain{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\def\@cite#1#2{{\@citestyle[\citeform{#1}\if@tempswa,~#2\fi]}}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.3\linespacing\@plus.7\linespacing}{.65\linespacing}%
  {\normalfont\scshape\centering\leftskip=\z@\@plus.5\hsize\rightskip=\leftskip\spaceskip=\fontdimen2\font}}
\makeatother
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Q}{\mathcal E}
\newcommand{\B}{\mathrm B}
\newcommand{\HH}{\mathcal H}
\newcommand{\eps}{\varepsilon}
\newcommand{\dif}{\,d}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\by}[1]{\overset{\raisebox{1.4pt}{\text{\scriptsize #1}}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:\nolinkurl{#1}}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{doi:\nolinkurl{#1}}}}

\newcommand{\ga}{\gamma_{\rm E}}
\newcommand{\smooth}{C_c^\infty}

\newcommand{\ind}{\mathbf 1}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\begin{document}

\title[Sharp Sobolev bounds for $|f|$ and $f_+$]{Sharp Sobolev bounds for the modulus and positive part}

\newcommand{\paperauthor}{David Turturean}
\author{\paperauthor}
\email{davidturturean@gmail.com}
\date{}
\hypersetup{pdfauthor={\paperauthor},pdftitle={Sharp Sobolev bounds for the modulus and positive part}}

\begin{abstract}
Let $0<s<1/2$ and $\sigma=\sin(\pi s)$.
We prove that the modulus $|f|$ of every real $f\in H^{1+s}(\R^n)$ has at most
$(1+\sigma)/(1-\sigma)$ times the energy of $f$ (its squared homogeneous Sobolev seminorm of order $1+s$),
and the positive part at most $1/(1-\sigma^2)$ times that energy.
In this space, a finite sum of nonnegative functions whose pairwise products vanish almost everywhere
has energy at most $1+\sigma$ times the sum of their energies.
All three factors are sharp in every dimension.
The same sharp bounds hold on the form domain of the power $1+s$ of the Gaussian number operator,
with the quadratic form of this power in place of the energy.
\end{abstract}

\maketitle

\section*{AI disclosure}

{\setlength{\emergencystretch}{2.5em}
The theorems of this paper and their proofs were obtained fully autonomously using \mbox{GPT-6.3 Astra},
which also wrote an earlier version of the text.
Claude Fable~5.2 checked the proofs and reworked several of them, added Corollary~\ref{cor:complex},
revised and extended the text, and wrote the accompanying programs.
David Turturean is responsible for the paper.\par}

\linespread{1.08}\selectfont
\section{Introduction}\label{sec:intro}

For a real function $f$ write $f_+=\max(f,0)$ and $f_-=\max(-f,0)$.
If $f\in H^1(\R^n)$, the chain rule gives
\[
 \|\nabla f_+\|_2^2\le \|\nabla f\|_2^2=\|\nabla |f|\|_2^2.
\]
At order $1+s$, with $0<s<1/2$, how large can the squared homogeneous
Sobolev seminorms of $|f|$ and $f_+$ be relative to that of $f$?

The maps $f\mapsto|f|$ and $f\mapsto f_+$ are the two truncations, and $|f|$ is the modulus of $f$.

Bourdaud and Meyer~\cite{BM91} had shown that the modulus maps the space $H^{1+s}(\R^n)$
into itself for $0<s<1/2$, in every dimension, as reported by
Bourdaud~\cite[p.~IV-1]{B90}.
On the line Oswald~\cite[Theorem~1]{Oswald} had proved boundedness of
the modulus on $H^{1+s}$ for $0<s<1/2$.

For $0<s<1/2$ the composition theorem of Bourdaud and Meyer~\cite[Th\'eor\`eme~4(ii)]{BM} had bounded
the squared seminorms of $|f|$ and $f_+$, for real $f$ in every dimension, by $C$ times that of $f$,
where $C$ is an unspecified constant depending on $n$ and $s$.

The bound of Hientzsch, Scandone and Wegner~\cite[Theorem~1.8(i)]{HSW}, of October 2026, had given
$C=8(1-2s)^{-2}$ for $|f|$, even for complex $f$.
At $s=1/2$, the end of the range $0<s<1/2$ of these results, either truncation can take a function outside $H^{3/2}$ (Section~\ref{sec:threehalves} below).

In this paper we prove that, for $0<s<1/2$, the modulus of every real $f\in H^{1+s}(\R^n)$ has at most
$(1+\sigma)/(1-\sigma)$ times the squared seminorm of $f$, and $f_+$ at most $1/(1-\sigma^2)$ times that squared seminorm,
where $\sigma=\sin(\pi s)$ (Theorem~\ref{thm:main} below).

A constant in an inequality is sharp, or best possible, when every constant that would make the inequality stronger makes it fail
for some function of the class named.

Both constants of Theorem~\ref{thm:main} are sharp in every dimension, and on the line already among functions with one change of sign
(Section~\ref{sec:sharp} below), so further changes of sign require no larger constants.
For one change of sign they are the squares of the norms on $L^2(\R,|\xi|^{2s}\dif\xi)$ of the Hilbert transform
and of the Riesz projection, the orthogonal projection of $L^2(\R)$ onto the Hardy space of a half-plane
(Section~\ref{sec:weighted} below).

A finite sum of nonnegative functions of $H^{1+s}(\R^n)$ whose pairwise products vanish almost everywhere
has squared seminorm at most $1+\sigma$ times the sum of theirs (Theorem~\ref{thm:pieces} below).
The bounds of Theorem~\ref{thm:main} follow from this sharp bound, applied to $f_+$ and multiples of $f_-$.

For complex $f$ the bound for $|f|$ holds with the additional factor $\pi^2/8$, and so with $C=2(1-2s)^{-2}$, by the inequality~\eqref{eq:growth} below for $(1+\sigma)/(1-\sigma)$ (Corollary~\ref{cor:complex} below).

The proof of Theorem~\ref{thm:pieces} reduces to dimension one, where the squared seminorm of the sum is the sum of the
squared seminorms plus a fixed multiple of $\iint u(x)v(y)|x-y|^{-3-2s}\dif x\dif y$ for each pair $u$, $v$
(Lemma~\ref{lem:kernel} below).

We bound each product $u(x)v(y)$ by weighted squares of its factors.
The weight of the square of $u(x)$ is singular at the end nearer to $y$ of the largest
interval around $x$ on which $u$ is positive. A Hardy inequality (Lemma~\ref{lem:hardy} below) bounds the integrals of the squares with such weights.

Figure~\ref{fig:map} below shows how the statements of the paper depend on one another.
Table~\ref{tab:constants} below lists constants of the paper with their values, their ranges and the places where they are defined.

For $f\in L^2(\R^n)$ and $s\ge0$ put
\[
 \Q_s(f)=\int_{\R^n}|\xi|^{2+2s}|\widehat f(\xi)|^2\dif\xi ,
\]
where $\widehat f$ is the unitary Fourier transform with phase $-ix\cdot\xi$.
We call $\Q_s(f)$ the energy of $f$.

The functions of finite energy form $H^{1+s}(\R^n)$, and $\Q_s$ is the
square of the homogeneous seminorm of order $1+s$.
Throughout, the order of a seminorm, of a space or of an inequality is this number $1+s$.

\begin{theorem}\label{thm:main}
Let $n\ge1$, $0<s<1/2$ and $\sigma=\sin(\pi s)$. For every real
$f\in H^{1+s}(\R^n)$,
\begin{equation}\label{eq:main}
 \Q_s(|f|)\le \frac{1+\sigma}{1-\sigma}\Q_s(f),
 \qquad
 \Q_s(f_+)\le \frac{1}{1-\sigma^2}\Q_s(f).
\end{equation}
Both constants are best possible in each dimension, even for $f\in\smooth(\R^n)$.
\end{theorem}

Here $(1+\sigma)/(1-\sigma)=\cot^2(\pi(1-2s)/4)\le16/(\pi^2(1-2s)^2)$, with asymptotic equality as
$s\uparrow1/2$, and $1/(1-\sigma^2)=\sec^2(\pi s)$.

As $s\uparrow1/2$ both constants of Theorem~\ref{thm:main} grow like $(1-2s)^{-2}$, the rate of the bound of Hientzsch, Scandone and Wegner.
Those authors give complex examples, built from real functions $g_k$, that attain this rate~\cite[Lemmas~6.1 and~6.2]{HSW}.
We show in Section~\ref{sec:threehalves} below that for $f=g_k$ with $k=\lceil(1-2s)^{-1}\rceil$
the quotients $\Q_s(|f|)/\Q_s(f)$ and $\Q_s(f_+)/\Q_s(f)$ are at least a positive constant times $(1-2s)^{-2}$ when $s$ is near $1/2$.

Section~\ref{sec:corollaries} below shows how the constant $8(1-2s)^{-2}$ of Hientzsch, Scandone and Wegner is read from their inequality~\cite[(1.12)]{HSW}, which is written with another seminorm.

For one change of sign the Hilbert transform and the Riesz projection arise from the derivative of $f$.
On the line, let $0<s<1/2$ and suppose a real $f\in H^{1+s}(\R)$
is nonpositive to the left of zero and nonnegative to the right. Then $(|f|)'=\sgn(x)f'$ and $(f_+)'=\ind_{\{x>0\}}f'$.

In the Fourier variable the multiplications of $f'$ by $\sgn(x)$ and by $\ind_{\{x>0\}}$ amount to a Hilbert
transform times $-i$ and the Riesz projection.
The energy $\Q_s(f)=\int_\R|\xi|^{2s}|\widehat{f'}(\xi)|^2\dif\xi$ is the squared norm of $\widehat{f'}$ in $L^2(\R,|\xi|^{2s}\dif\xi)$, and the energies of $|f|$ and $f_+$ are the squared norms of the images of $\widehat{f'}$ under these two operators.

For such $f$ the bound for $|f|$ in~\eqref{eq:main}
then follows from the norm, found by Verbitsky and
Krupnik~\cite{VK80}, of the Cauchy singular integral operator on the unit circle with a power weight, as reported by Rodman and Spitkovsky~\cite[Section~3.2.3]{RS}.

For $f_+$, Kalton and Le Merdy~\cite[(2.2)--(2.3)]{KLM}
give the norm of the Riesz projection with the corresponding power weight and refer to Krupnik and Verbitsky~\cite{KV84} for the upper bound.
Each of the two norms determines the other (Section~\ref{sec:weighted} below), so for such $f$ both truncation bounds follow from either norm.

The inversion $x\mapsto1/x$ of the line then allows a second change
of sign, by a formula of Dipierro and Grunau~\cite[Lemma~3]{DG} (Section~\ref{sec:inversion} below).
The arguments by the two norms and by inversion cover at most two changes of sign, and already on the line the sets $\{f>0\}$ and $\{f<0\}$ may each consist of infinitely many intervals.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Disjoint pieces and the interaction.} For a general $f$ the proof treats $f_+$ and $f_-$ as two nonnegative functions whose product vanishes.
We call nonnegative functions $u_1,\ldots,u_m$ disjoint pieces when $u_iu_j=0$ almost everywhere for $i\ne j$.

We write $\Q_s(u,v)$
for the bilinear form associated with the energy on real functions in $H^{1+s}(\R^n)$, so that
$\Q_s(u+v)=\Q_s(u)+\Q_s(v)+2\Q_s(u,v)$.

When $u$ and $v$ are disjoint pieces, we call $\Q_s(u,v)$ the interaction of $u$ and $v$.
It is half of the part of the energy of $u+v$ that neither function has alone.

For $0<s<1/2$, Musina and Nazarov~\cite[Theorem~1]{MN} proved that $\Q_s(|f|)>\Q_s(f)$
whenever a real $f\in H^{1+s}(\R^n)$ changes sign.
The interaction of $f_+$ and $f_-$ is a quarter of the difference of the energies of $|f|$ and $f$:
\[
 \Q_s(|f|)-\Q_s(f)=4\Q_s(f_+,f_-).
\]
Musina and Nazarov~\cite[after (4)]{MN} use this polarization.
With the formula of their Theorem~1, the proof of their Lemma~3 gives
$\Q_s(f_+,f_-)\le C\,\Q_s(f)$ with an unspecified constant $C$ depending on~$n$ and~$s$.

For any finite family of disjoint pieces the energy of the sum is the sum of the energies plus the sum of the
interactions, each pair counted in both orders, and this last sum has the following~bound.

\begin{theorem}\label{thm:pieces}
Let $n\ge1$, $m\ge1$ and $0<s<1/2$. If $u_1,\ldots,u_m\in H^{1+s}(\R^n)$ are nonnegative and
$u_i u_j=0$ almost everywhere for $i\ne j$, then
\begin{equation}\label{eq:many}
 \sum_{i\ne j}\Q_s(u_i,u_j)
 \le \sin(\pi s)\sum_i\Q_s(u_i).
\end{equation}
The sum on the left counts both orders of each pair. The constant is sharp for $m\ge2$, even when only two
functions are nonzero.
\end{theorem}

Let $0<s<1/2$, and let $u$ and $v$ be nonzero disjoint pieces in $H^{1+s}(\R^n)$.
At order one they are orthogonal, that is, $\Q_0(u,v)=\int_{\R^n}\nabla u\cdot\nabla v\dif x=0$.
At order $1+s$ the angle $\theta\in[0,\pi]$ between them, defined by
$\cos\theta=\Q_s(u,v)/\sqrt{\Q_s(u)\Q_s(v)}$, lies between $\pi/2-\pi s$ and $\pi/2$.
These two bounds on $\theta$ are the pair inequality~\eqref{eq:pair} below,
\[
 0\le\Q_s(u,v)\le\sigma\sqrt{\Q_s(u)\Q_s(v)},\qquad \sigma=\sin(\pi s)=\cos(\pi/2-\pi s),
\]
whose second inequality is Theorem~\ref{thm:pieces} applied to $u$ and to the positive multiple of $v$
that has the energy of $u$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw,rectangle,line width=0.4pt,inner sep=3pt,align=flush center,font=\footnotesize,text width=#1},
  box/.default=6.39cm,
  arr/.style={-{Stealth[length=1.5mm,width=1.2mm]},line width=0.5pt}]
% left column: the gradient inequality and what follows from it
\node[box=2.94cm,minimum height=1.48cm] (cross) at (2.025,0) {\textbf{Lemma~\ref{lem:cross}}\\ bounds a sum over\\ $f(x)=a$, $f(y)=b$};
\node[box=2.94cm,minimum height=1.48cm] (finite) at (5.475,0) {\textbf{Lemma~\ref{lem:finite}}\\ constants $j_+$ and\\ $j=(1-\sigma)\,j_+$};
\node[box] (grad) at (3.75,-1.75) {\textbf{Theorem~\ref{thm:gradient}}\\
  $K_s^+\int|\nabla f|^{2+2s}f^{-2s}\dif x\le\Q_s(f)$ for $f\ge0$;\\
  for real $f$, with $|f|^{-2s}$ and $K_s=(1-\sigma)K_s^+$};
\node[box] (gauss) at (3.75,-3.95) {\textbf{Theorem~\ref{thm:gauss}}\\
  Theorems~\ref{thm:main}, \ref{thm:pieces} and~\ref{thm:gradient}\\ for the Gaussian measure};
\node[box=5.69cm,anchor=north] (log) at ([xshift=-3.5mm,yshift=-4.4mm]gauss.south) {\textbf{Theorem~\ref{thm:log}}\\
  a bound for $\int|\nabla f|^2\log(|\nabla f|^2/f^2)\dif x$\\ and its Gaussian form, with\\
  $L=\pi+2\ga+2\log2$; $L-\pi$ for $f\ge0$};
\node[box,anchor=north] (hilb) at ([xshift=3.5mm,yshift=-4.2mm]log.south) {\textbf{Corollary~\ref{cor:hilbert} and Proposition~\ref{prop:signs}}\\
  the inequalities with $K_s$ and with $L$\\ for Hilbert-space valued functions;\\
  a second bound for the Gaussian forms};
% right column: the interaction bound and the truncations
\node[box=7.19cm] (kernel) at (11.65,0) {\textbf{Lemma~\ref{lem:kernel}}, the case $n=1$\\
  $\Q_s(u,v)=C_s\iint u(x)\,v(y)\,|x-y|^{-3-2s}\dif x\dif y$};
\node[box=5.74cm] (hardy) at (10.925,-1.75) {\textbf{Lemma~\ref{lem:hardy}}, on the line\\
  $\frac{\Gamma(1+\nu)^2}{\pi}\sum_I\int_Iu^2\,V_I\dif x\le\Q_s(u)$};
\node[box=7.19cm] (pieces) at (11.65,-3.95) {\textbf{Theorem~\ref{thm:pieces}}\\
  $\sum_{i\ne j}\Q_s(u_i,u_j)\le\sin(\pi s)\sum_i\Q_s(u_i)$};
\node[box=7.19cm,anchor=north] (pair) at ([yshift=-6mm]pieces.south) {\textbf{Pair inequality~\eqref{eq:pair}}\\
  $0\le\Q_s(u,v)\le\sigma\sqrt{\Q_s(u)\,\Q_s(v)}$};
\node[box=7.19cm,anchor=north] (main) at ([yshift=-6mm]pair.south) {\textbf{Theorem~\ref{thm:main}}, for real $f$\\[1pt]
  $\Q_s(|f|)\le\frac{1+\sigma}{1-\sigma}\,\Q_s(f)$,\quad $\Q_s(f_+)\le\frac{1}{1-\sigma^2}\,\Q_s(f)$};
\node[box=4.39cm,anchor=north,minimum height=1.78cm] (cors) at ([xshift=-14mm,yshift=-5.3mm]main.south) {\textbf{Corollaries~\ref{cor:convex} and~\ref{cor:complex}}\\
  $\phi(f)$ for convex $1$-Lipschitz $\phi$;\\ $\|F\|$ with the factor $\pi/2$,\\ $\pi^2/8$ for complex values};
\node[box=2.29cm,anchor=north,minimum height=1.78cm] (vector) at ([xshift=23.5mm,yshift=-5.3mm]main.south) {\textbf{Corollary~\ref{cor:vector}}\\ $\|F\|$ for\\ $F=\sum_iv_iu_i$,\\ unit vectors $v_i$};
% arrows of the left column
\draw[arr] (cross.south) -- (cross.south |- grad.north);
% in every path below the first node named is the statement used and the last node named is the statement proved
\draw[arr] (finite.south) -- (finite.south |- grad.north);
\draw[arr] (grad.south) -- (gauss.north);
\draw[arr] (gauss.south -| log.north) -- (log.north);
\draw[arr] (log.south) -- (log.south |- hilb.north);
\draw[arr] (6.7,0 |- gauss.south) -- (6.7,0 |- hilb.north);
\draw[arr] (grad.west) -- (0.1,0 |- grad.west) |- (log.west);
\draw[arr] (grad.west) -- (0.1,0 |- grad.west) |- (hilb.west);
% arrows between the columns
\draw[arr] (grad.east) -- (grad.east -| hardy.west);
\draw[arr] ([yshift=1.5mm]pieces.west |- gauss.east) -- ([yshift=1.5mm]gauss.east);
\draw[arr] ([yshift=2mm]main.west) -- ([yshift=2mm]7.5,0 |- main.west) |- ([yshift=-3.5mm]gauss.east);
% arrows of the right column
\draw[arr] (14.6,0 |- kernel.south) -- (14.6,0 |- pieces.north);
\draw[arr] (hardy.south) -- (hardy.south |- pieces.north)
  node[midway,fill=white,inner sep=2pt,font=\footnotesize] {$C_s\,\B(1+\nu,1+\nu)=\sin(\pi s)\,\frac{\Gamma(1+\nu)^2}{\pi}$};
\draw[arr] (pieces.south) -- (pair.north);
\draw[arr] (pair.south) -- (main.north);
\draw[arr] (main.south -| cors.north) -- (cors.north);
\draw[arr] (pieces.east) -- (15.85,0 |- pieces.east) |- ([yshift=-2mm]vector.east);
\draw[arr] (pair.east) -- (15.6,0 |- pair.east) |- ([yshift=2mm]vector.east);
\end{tikzpicture}
\caption{The chain of the proofs. Each box holds one statement or two, and an arrow from one
box to another means that the proof of a statement in the second uses a statement in the first.
In the boxes $0<s<1/2$, $\sigma=\sin(\pi s)$ and $\nu=1/2+s$; $u$, $v$ and $u_i$ are disjoint pieces, $F$ is Hilbert-space valued, and $\phi(0)=0$;
$I$ runs over the components of the set $\{u>0\}$, and $V_I(x)$ is the sum of the powers $-(2+2s)$ of the
distances from $x$ to the two ends of $I$.
Table~\ref{tab:constants} below gives the values of the constants.
The identity on the arrow from Lemma~\ref{lem:hardy} to Theorem~\ref{thm:pieces} gives the constant $\sin(\pi s)$
of that theorem.
The proof bounds the sum of the interactions by $C_s\B(1+\nu,1+\nu)$, with the beta function $\B$, times the
integrals of Lemma~\ref{lem:hardy} for the $u_i$, and that lemma has the constant $\Gamma(1+\nu)^2/\pi$.
Lemma~\ref{lem:kernel} also gives the lower bound in~\eqref{eq:pair} and in part~\textup{(ii)} of
Theorem~\ref{thm:gauss}; these two uses have no arrow.
Lemma~\ref{lem:hardy} uses Theorem~\ref{thm:gradient} only for $f\ge0$; Theorem~\ref{thm:log} and
Corollary~\ref{cor:hilbert} use Theorem~\ref{thm:gauss} only for its Gaussian form of Theorem~\ref{thm:gradient}.
Corollary~\ref{cor:hilbert} also uses Theorem~\ref{thm:log}.
The proof of Proposition~\ref{prop:signs} repeats steps of the proofs of Theorems~\ref{thm:gauss}
and~\ref{thm:log}.
The arrows leave out the proofs that the constants of the theorems are sharp
(Sections~\ref{sec:sharp} and~\ref{sec:gausssharp} to~\ref{sec:eucllogsharp}).
Lemmas~\ref{lem:cut} and~\ref{lem:mehler} have no box; they serve second proofs, which are not drawn
(Section~\ref{sec:inversion} and the appendices).
The figure was drawn with Claude Fable~5.2.}\label{fig:map}
\end{figure}

\begin{table}[t]
\caption{Constants of the paper. The third column gives the values of $s$, or of $d$, for which the paper uses the constant;
Section~\ref{sec:logs} also uses the formulas for $K_s^+$ and $K_s$ at $s=0$, and Section~\ref{sec:vectors} the one for $K_s$.
Here $\Gamma$ is the gamma function, $\B$ the beta function, $\ga$ Euler's constant and $Z$ a standard normal variable.}\label{tab:constants}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{llll}
\hline
Constant & Value & Range & Defined in\\
\hline
$\sigma$ & $\sin(\pi s)$ & $0<s\le1$ & Theorem~\ref{thm:main}\\
$p$, $q$, $\nu$ & $1+2s$, $2+2s$, $1/2+s$ & $0<s\le1$ & Section~\ref{sec:levels}\\
$K_s^+$ & $\Gamma(\nu)^2/(\pi\nu^{2s})$ & $0<s\le1$ & Theorem~\ref{thm:gradient}\\
$K_s$ & $(1-\sigma)K_s^+$ & $0<s<1/2$ & Theorem~\ref{thm:gradient}\\
$j_+$ & $-p^{1-p}\B(1-s,\nu)/(2(p-1))$ & $0<s<1$ & Lemma~\ref{lem:finite}\\
$j$ & $(1-\sigma)j_+$ & $0<s<1/2$ & Lemma~\ref{lem:finite}\\
$c_s$, $d_s$ & $4^s\Gamma(\nu)/\sqrt\pi$, $\Gamma(1-s)/s$ & $0<s<1$ & Section~\ref{sec:gradproof}\\
$C_{n,s}$ & $4^{1+s}s(1+s)\Gamma(n/2+1+s)/(\pi^{n/2}\Gamma(1-s))$ & $0<s<1$ & Lemma~\ref{lem:kernel}\\
$C_s$ & $C_{1,s}$ & $0<s<1$ & Section~\ref{sec:kernelformula}\\
$\Lambda$ & $\sqrt{(1+\sigma)/(1-\sigma)}$ & $0<s<1/2$ & Section~\ref{sec:corollaries}\\
$\Theta_d$ & $\pi\,\Gamma((d+1)/2)^2/(d\,\Gamma(d/2)^2)$ & integers $d\ge1$ & Corollary~\ref{cor:complex}\\
$\mathfrak m_d$ & $\E|Z|^d=2^{d/2}\Gamma((1+d)/2)/\sqrt\pi$ & real $d>-1$ & Sections~\ref{sec:gauss} and~\ref{sec:hermite}\\
$L$, $L_+$ & $\pi+2\ga+2\log2$, $L-\pi$ & & Theorem~\ref{thm:log}\\
$\kappa$ & $2-\ga-\log2$ & & Section~\ref{sec:eucllogsharp}\\
\hline
\end{tabular}
\end{table}

\begingroup\displaywidowpenalty=\widowpenalty\relax
For a real $f\in H^{1+s}(\R^n)$ that\enlargethispage{0.5\baselineskip} changes sign, $f_+$ and $f_-$ are two nonzero disjoint pieces in $H^{1+s}(\R^n)$; let $\theta$ be the
angle between them. As $|f|=f_++f_-$ and $f=f_+-f_-$, the energies of the modulus and of $f$ are
\[
 \Q_s(f_+\pm f_-)=\Q_s(f_+)+\Q_s(f_-)\pm2\cos\theta\sqrt{\Q_s(f_+)\Q_s(f_-)} .
\]
\endgroup

Since $\cos\theta\ge0$ and $2\sqrt{\Q_s(f_+)\Q_s(f_-)}\le\Q_s(f_+)+\Q_s(f_-)$, the quotient
$\Q_s(|f|)/\Q_s(f)$ is at most $(1+\cos\theta)/(1-\cos\theta)=\cot^2(\theta/2)$, with equality when $f_+$
and $f_-$ have equal energy, and at most $(1+\sigma)/(1-\sigma)$ because $\cos\theta\le\sigma$.

For the positive part, completing the square in the energy of $f$ gives
\[
 \Q_s(f)=\bigl(\Q_s(f_-)^{1/2}-\cos\theta\,\Q_s(f_+)^{1/2}\bigr)^2+\sin^2\theta\,\Q_s(f_+) ,
\]
so that $\Q_s(f_+)/\Q_s(f)$ is at most $1/\sin^2\theta$, with equality when
$\Q_s(f_-)=\cos^2\theta\,\Q_s(f_+)$, and at most $1/(1-\sigma^2)$ because $0\le\cos\theta\le\sigma$.

The angle $\pi/2-\pi s$ is approached on the line.
For $\beta>\nu=1/2+s$ the disjoint pieces $u_\beta(x)=x_+^\beta e^{-x}$ and $v_\beta(x)=u_\beta(-x)$ have equal energy, and the cosine of
their angle, $\Q_s(u_\beta,v_\beta)/\Q_s(u_\beta)$, tends to $\sigma$ as $\beta$ decreases to $\nu$
(Section~\ref{sec:sharp} below).
The quotient $\Q_s(|f|)/\Q_s(f)$ for $f=u_\beta-v_\beta$ and the quotient $\Q_s(f_+)/\Q_s(f)$ for
$f=u_\beta-\sigma v_\beta$, where $\Q_s(f_-)=\sigma^2\Q_s(f_+)$, then tend to the two constants of Theorem~\ref{thm:main}.

For every convex $1$-Lipschitz $\phi\colon\R\to\R$ with $\phi(0)=0$ and every real $f\in H^{1+s}(\R^n)$, the function $\phi(f)$ obeys the first bound of
Theorem~\ref{thm:main} (Corollary~\ref{cor:convex} below), so among the $\phi$ of this class the modulus has the largest best constant.

Summing the pair inequality~\eqref{eq:pair} over all pairs of pieces would give~\eqref{eq:many} with the additional factor
$m-1$. Section~\ref{sec:pieces} below avoids that loss. It bounds each product $u_i(x)u_j(y)$ of two pieces by weighted squares of its factors. For each piece, the Hardy inequality of Lemma~\ref{lem:hardy} below then
bounds the sum of the integrals of its weighted squares, taken over its products with all the other pieces, by a multiple of the energy of that piece.

The Hardy inequality, whose weight is singular at both ends of an interval, follows from
Theorem~\ref{thm:gradient} below.
A second proof, in Appendix~\ref{sec:dyda}, starts from Dyda's interval inequality~\cite[Corollary~1.3]{Dyda}
applied to the derivative and does not use the inequalities of Theorem~\ref{thm:gradient}.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Further results.} For $0<s<1$ and nonnegative $f$, the proof of a theorem of Lions and Villani~\cite[Th\'eor\`eme~2]{LV}
on the regularity of $f^{1/(1+s)}$ bounds $\int|\nabla f|^{2+2s}f^{-2s}$ by an unspecified constant times $\Q_s(f)$.
Theorem~\ref{thm:gradient} gives the best constant.
For $0<s<1/2$ it has a second inequality, for real $f$, with $|f|^{-2s}$ in place of $f^{-2s}$ in the integral and again with its best constant.

The inequality for nonnegative $f$ holds on the larger range $0<s\le1$.
At $s=1/2$, the end of the range of Theorem~\ref{thm:main}, this inequality gives
\[
 \frac1\pi\int_{\R^n}\frac{|\nabla f|^3}{f}\dif x
 \le \Q_{1/2}(f)
 \qquad (0\le f\in H^{3/2}(\R^n)),
\]
with the integrand read as $0$ where $\nabla f=0$.
The coefficient $1/\pi$ is the value at $s=1/2$ of the constant $K_s^+=\Gamma(\nu)^2/(\pi\nu^{2s})$ of Theorem~\ref{thm:gradient}.

At $s=0$, a value outside the range of Theorem~\ref{thm:gradient}, the two sides of each of its inequalities are both equal to $\int|\nabla f|^2$.
Differentiating in $s$ there gives the logarithmic inequality of Theorem~\ref{thm:log} below, as Beckner~\cite[Section~2, (10)]{Beckner} obtains the logarithmic uncertainty inequality from Pitt's inequality.

For real $f\in H^{1+\delta}(\R^n)$ with $\delta>0$ the logarithmic inequality bounds $\int|\nabla f|^2\log(|\nabla f|^2/f^2)$ by
$\int|\xi|^2\log|\xi|^2\,|\widehat f(\xi)|^2\dif\xi$ plus $L\int|\nabla f|^2$, where $L=\pi+2\ga+2\log2$ and $\ga$ is Euler's constant.
For nonnegative $f$ the constant is $L-\pi$, and both constants are sharp.

For $0<s<1/2$, the bounds of Theorems~\ref{thm:main}
and~\ref{thm:pieces} also hold on $\R^n$ with the standard Gaussian measure, with the quadratic form of $N^{1+s}$
in place of $\Q_s$ (Theorem~\ref{thm:gauss} below).
Here $N$ is the number operator, which multiplies each Hermite polynomial by its degree.
Theorem~\ref{thm:gauss} gives the inequalities of Theorem~\ref{thm:gradient} for the Gaussian measure as well.
The logarithmic inequality also holds there, and all these constants remain sharp (Section~\ref{sec:logs} below).

Appendix~\ref{sec:kernel} proves the Gaussian forms of the second inequality of Theorem~\ref{thm:gradient} and of the bound for $|f|$ in~\eqref{eq:main} a second time, on the line with the Gaussian measure and without Theorems~\ref{thm:main}, \ref{thm:pieces} and~\ref{thm:gradient}.

For a real or complex Hilbert space $H$, define $\Q_s(F)$ using
$\|\widehat F(\xi)\|^2$ in the Fourier integral.
When $H$ is real, use its complexification for the transform.
We write $H^{1+s}(\R^n;H)$ for the functions $F\in L^2(\R^n;H)$ of finite energy.

The inequality of Theorem~\ref{thm:gradient} for real $f$ and the logarithmic inequality hold for such $F$ with the same constants,
with the norm of $H$ in place of the modulus, and so do their Gaussian forms (Corollary~\ref{cor:hilbert} below).

For each of the two Gaussian forms Proposition~\ref{prop:signs} below gives a second bound, whose right side has expectations of functions of sums of independent signs.
By Haagerup's theorem on the best constant in Khintchine's inequality for exponents between $2$ and $3$~\cite[Theorem~B]{Haagerup}, the second bound for each Gaussian form implies that form.

\Needspace{9\baselineskip}
This paper leaves open whether the first bound of Theorem~\ref{thm:main} holds for such $F$ with the same constant.

\smallskip
\noindent\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\textbf{Question.} Let $n\ge1$ and $0<s<1/2$, and let $H$ be a Hilbert space. Does
\[
 \Q_s(\|F\|)\le\frac{1+\sin(\pi s)}{1-\sin(\pi s)}\,\Q_s(F)
\]
hold for every $F\in H^{1+s}(\R^n;H)$?
Corollary~\ref{cor:complex} below gives this bound with the additional factor $\pi/2$, and $\pi^2/8$ when $H=\C$.
Corollary~\ref{cor:vector} below gives it without a factor when $F=\sum_i v_iu_i$ for disjoint pieces $u_i\in H^{1+s}(\R^n)$ and unit vectors $v_i\in H$, so that the direction $F/\|F\|$ is constant on each piece.
\end{minipage}}
\smallskip

For $H=\R$ the direction is the sign, and Theorem~\ref{thm:main} gives the bound for every real $F$.

\section{A gradient inequality from level crossings}\label{sec:levels}

This section proves Theorem~\ref{thm:gradient} below.
On the line the proof compares the points at which $f$ takes two given values, called levels.

A level $a$ is regular for $f$ when $f'\ne0$ at every point of $\{f=a\}$.
Almost every level is regular, by Sard's theorem.

The points of $\{f=a\}$ are the crossings of the level $a$. A smooth function $f$ of compact support on the line can have infinitely many zeros in a bounded interval, and these are crossings of the level zero.
At each nonzero regular level there are only finitely many crossings.
The graph passes upward through the level where $f'>0$ and downward where $f'<0$,
and upward and downward passages alternate along the line.

For $0<s\le1$ put
\[
 p=1+2s,\qquad q=1+p,\qquad \nu=p/2,\qquad
 K_s^+=\frac{\Gamma(\nu)^2}{\pi\nu^{2s}},
 \qquad K_s=(1-\sin(\pi s))K_s^+ .
\]

The integrands of the next theorem are $G^{1+s}B^{-s}$ with $G=|\nabla f|^2$ and $B=f^2$.
We set $G^{1+s}B^{-s}=0$ wherever $G=0$, including the points where $B=0$ as well, and
take it to be $+\infty$ where $G>0=B$.

By the chain rule for truncations the weak gradient vanishes almost
everywhere on each level set. So the integrand is zero almost everywhere on $\{f=0\}$,
and it takes the value $+\infty$ only on a set of measure zero.

The convention makes $G^{1+s}B^{-s}$ a lower semicontinuous function of $(G,B)$ on $[0,\infty)^2$.
The passage to the limit at the end of the proof uses this lower semicontinuity.

\begin{theorem}\label{thm:gradient}
For $0<s\le1$ and nonnegative $f\in H^{1+s}(\R^n)$,
\begin{equation}\label{eq:positive}
 K_s^+\int_{\R^n}|\nabla f|^q f^{-2s}\dif x\le\Q_s(f).
\end{equation}
For $0<s<1/2$ and real $f\in H^{1+s}(\R^n)$,
\begin{equation}\label{eq:signed}
 K_s\int_{\R^n}|\nabla f|^q |f|^{-2s}\dif x\le\Q_s(f).
\end{equation}
Here $q=2+2s$, the coefficients are $K_s^+=\Gamma(\nu)^2/(\pi\nu^{2s})$ and $K_s=(1-\sin(\pi s))K_s^+$ with $\nu=1/2+s$, and the integrands are $0$ where $\nabla f=0$ and $+\infty$ where $\nabla f\ne0=f$.
The coefficients $K_s^+$ and $K_s$ are sharp in every dimension.
\end{theorem}

We call~\eqref{eq:positive} the gradient inequality for nonnegative functions and~\eqref{eq:signed}
the signed gradient inequality.

For $0<s<1$ the inequality~\eqref{eq:positive} with an unspecified constant in place of $K_s^+$
is contained in the proof of a theorem of Lions and Villani~\cite[Th\'eor\`eme~2]{LV}
on the regularity of $f^{1/(1+s)}$, in the case of integrability exponent $2$ of that theorem. The case $s=1$, again with an unspecified constant,
is~\cite[Th\'eor\`eme~1(ii)]{LV} with the same exponent.

At $s=1$ the coefficient in~\eqref{eq:positive} is $K_1^+=\Gamma(3/2)^2/(\pi\cdot(3/2)^2)=1/9$, because $\Gamma(3/2)=\sqrt\pi/2$, and $\Q_1(f)=\int(\Delta f)^2$.

On the line, for nonnegative $f\in\smooth(\R)$, the inequality $\int f'^4f^{-2}\le9\int f''^2$
is the one-dimensional case of a lemma of Maz'ya and Kufner~\cite[Lemma~2.2]{MK}, taken with the exponent $2$ and the parameter $1/2$, which are $p$ and $\delta$
in the notation of that lemma.
In dimension $n$ their lemma has the constant $n+8$ and the matrix of second derivatives.

Ka\l amajska and Peszek~\cite[Proposition~6.1 and Remark~6.1]{KP} attribute the inequality on the line,
with the constant $9$, to Maz'ya's book~\cite[Section~8.2.1, Lemma~1]{Mazya}; the inequality is the case $p=4$, $\theta=1/2$ of their Proposition~6.1.

Alazard and Bresch~\cite[Proposition~2.8]{AB}
proved $\int|\nabla\sqrt f|^4\le(9/16)\int(\Delta f)^2$ on the torus
for positive $H^2$ functions, in every dimension. They describe their inequality as a multi-dimensional
version of an inequality of Bernis~\cite{Bernis} in dimension one~\cite[Remark~2.9(ii)]{AB}.
For positive $f$, $|\nabla f|^4/f^2=16|\nabla\sqrt f|^4$, since $\nabla\sqrt f=\nabla f/(2\sqrt f)$, so their constant $9/16$ is the constant $9$ above.

For $0<s<1$ Theorem~\ref{thm:gradient} replaces the unspecified constant of the proof of Lions and Villani by the explicit value $K_s^+$.
For $0<s<1/2$ it has the signed inequality~\eqref{eq:signed} as well.
The proof below obtains the case $s=1$ of~\eqref{eq:positive} as the limit $s\uparrow1$.
Section~\ref{sec:powers} proves that $K_s^+$ and $K_s$ are best possible.

The signed inequality stops at $s=1/2$.
For $s\ge1/2$ the integral on the left of~\eqref{eq:signed} is infinite whenever a smooth $f$ has a zero with nonzero gradient.
Near such a zero the integrand is at least a positive multiple of the distance to the zero set to the power $-2s$.

For $0<s<1/2$ the signed coefficient is a multiple of the
largest constant in Pitt's inequality on the line, displayed below. The duplication formula for $\Gamma$ at the argument $\nu/2$ and the reflection formula at $(1+\nu)/2$ read
\[
 \Gamma(\nu/2)\,\Gamma((1+\nu)/2)=2^{1-\nu}\sqrt\pi\,\Gamma(\nu),
 \qquad
 \Gamma((1+\nu)/2)\,\Gamma((1-\nu)/2)=\frac{\pi}{\cos(\pi\nu/2)} .
\]
Since $1-\sin(\pi s)=2\cos^2(\pi\nu/2)$ and $2\cdot4^{\nu-1}=4^s$, and since $\nu/2=(1+2s)/4$ and $(1-\nu)/2=(1-2s)/4$, they give
\[
 \begin{aligned}
 K_s&\by{duplication}=\nu^{-2s}\,
 \frac{4^s\cos^2(\pi\nu/2)}{\pi^2}
 \Gamma(\nu/2)^2\Gamma((1+\nu)/2)^2\\
 &\by{reflection}=\nu^{-2s}\,4^s
 \frac{\Gamma((1+2s)/4)^2}{\Gamma((1-2s)/4)^2}.
 \end{aligned}
\]
The factor after $\nu^{-2s}$ is the largest constant $c$ in the inequality
\[
 c\int_\R|x|^{-2s}|u|^2\dif x\le\int_\R|\xi|^{2s}|\widehat u(\xi)|^2\dif\xi
\]
for Schwartz functions $u$ on the line.
This inequality is Beckner's form of Pitt's inequality~\cite[(3) and Theorem~1]{Beckner}, in our Fourier convention.

The factor $\nu^{-2s}$ comes from the model power $\sgn(x)|x|^\nu$, for which $f'/f=\nu/x$.
In~\eqref{eq:signed} on the line the weight on $|f'|^2$ is $|f'/f|^{2s}$, which equals $\nu^{2s}|x|^{-2s}$ on this power.
So for this power, \eqref{eq:signed} has the form of the inequality above with $u=f'$.

\subsection{An inequality for the crossings of two levels}
For the proof on the line take a real $f\in\smooth(\R)$ and $g=f'$.
We take $0<s<1$ and $f\ge0$ for~\eqref{eq:positive}
and $0<s<1/2$ for~\eqref{eq:signed}.
We call these two cases the nonnegative case and the signed case.

On the line the energy $\Q_s(f)$ is a multiple of the double integral of $|g(x)-g(y)|^2|x-y|^{-p}$,
by the last equality in~\eqref{eq:space} below.
The number $q$ is the degree of the multiplier $|\xi|^q$ of $\Q_s$ and the exponent of $|\nabla f|$ in Theorem~\ref{thm:gradient}.

Write
\[
 w(z)=|z|^{1/\nu-1},\qquad D(a,b)=\int_a^b w(z)\dif z .
\]
The weight $w$ is chosen so that $|g|w(f)$ is constant on either side of zero for the power $f(x)=|x|^\nu$.
H\"older's inequality in the proof of Lemma~\ref{lem:cross} below is then an equality for that function.

At a crossing $x$ of a regular level write $\tau_x=\sgn g(x)$.
It is $+1$ at an upward passage and $-1$ at a downward one.

\begin{lemma}\label{lem:cross}
Let $f\in\smooth(\R)$ be real and $g=f'$, and let $a<b$ be regular levels of $f$.
Assume either that $0<s<1$, $f\ge0$ and $a>0$ (the nonnegative case, for~\eqref{eq:positive}),
or that $0<s<1/2$ and $a$ and $b$ are nonzero (the signed case, for~\eqref{eq:signed}).
Then, with $p$, $q$, $w$, $D$ and $\tau$ as above, where $p=1+2s$ and $q=2+2s$, and the sum over all pairs of a crossing $x$ of the level $a$ and a crossing $y$ of the level $b$,
\begin{equation}\label{eq:cross}
 \sum_{f(x)=a,\ f(y)=b}\frac{\tau_x\tau_y}{|x-y|^p}
 \le \frac{1}{D(a,b)^q}
       \int_{\{a<f<b\}} |g|^q w(f)^q\dif x .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1. Finiteness and alternation.} Each of the two preimages is compact and discrete, hence finite.
Each is closed, and it is bounded because the level is nonzero and $f$ has compact support.
Its points are isolated because $g\ne0$ at each of them.

The signs alternate along each of the two levels.
Between two consecutive crossings of the level $a$ the function $f-a$ has no zero, so it keeps one sign.

If $f>a$ between the two crossings, then $g\ge0$ at the left one and $g\le0$ at the right one.
If $f<a$ between them, both inequalities are reversed.
In either case $g$ vanishes at neither crossing, because the level is regular.
The same argument holds on the level $b$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. The pairs with $x<y$.} To prove~\eqref{eq:cross} we bound the part of its sum with $x<y$ first, and then the part with $y<x$. For $x<y$ use
\[
 (y-x)^{-p}=\frac1{\Gamma(p)}\int_0^\infty
                    v^{p-1}e^{vx}e^{-vy}\dif v .
\]

Fix $v>0$ and group the $a$-crossings by the first $b$-crossing to
their right. An $a$-crossing contributes to the sum over $x<y$ only
if a $b$-crossing follows it.

Let $x_0$ be the rightmost point of a group and $y_0$ the first $b$-crossing to the right of $x_0$.
We claim that $\tau_{x_0}=\tau_{y_0}=1$.

The interval $(x_0,y_0)$ contains no $b$-crossing, so $f<b$ on it, because $f(x_0)=a<b$.
It contains no $a$-crossing either, because the first $b$-crossing to the right of such a crossing would again be $y_0$, while $x_0$ is the rightmost point of the group.
Hence $f-a$ keeps one sign on the interval, and $f>a$ there because $f(y_0)=b>a$.

Since $f>a$ to the right of $x_0$ and $f<b$ to the left of $y_0$, we have $g(x_0)\ge0$ and $g(y_0)\ge0$.
Neither vanishes, because both levels are regular, so $\tau_{x_0}=\tau_{y_0}=1$.

For every $x$ in the group the $b$-crossings to the right of $x$ are the same: $y_0$ and those after it.
The alternating sum of $\tau_y e^{-vy}$ over $y\ge y_0$ at level $b$
lies between zero and $e^{-vy_0}$.
Its terms alternate in sign, the first is $\tau_{y_0}e^{-vy_0}=e^{-vy_0}$, and their absolute values decrease, because $e^{-vy}$ decreases in $y$.

The group consists of all $a$-crossings to the left of $y_0$ and to the right of the preceding $b$-crossing, if there is one.
So its points are consecutive on the level $a$.
Summing backwards from $x_0$, the
alternating sum of $\tau_x e^{vx}$ in the group lies between zero
and $e^{vx_0}$, for the same reason as at level $b$.
Here the first term is $\tau_{x_0}e^{vx_0}=e^{vx_0}$, and the absolute values decrease because $e^{vx}$ increases in $x$.

Write $\Xi_a$ for the group of $a$-crossings and $\Xi_b$ for the common
tail of $b$-crossings. Then
\begin{align*}
 \sum_{x\in \Xi_a,\,y\in \Xi_b}\frac{\tau_x\tau_y}{(y-x)^p}
 &\by{Laplace}=\int_0^\infty\frac{v^{p-1}}{\Gamma(p)}
  \Big(\sum_{x\in \Xi_a}\tau_x e^{vx}\Big)
  \Big(\sum_{y\in \Xi_b}\tau_y e^{-vy}\Big)\dif v\\
 &\by{alternation}\le\int_0^\infty\frac{v^{p-1}}{\Gamma(p)}
            e^{-v(y_0-x_0)}\dif v
 \by{gamma}=(y_0-x_0)^{-p}.
\end{align*}

Each pair $x<y$ of the sum in~\eqref{eq:cross} lies in exactly one of the products $\Xi_a\times\Xi_b$, one for each group.
So the part of the sum with $x<y$ is at most the sum of $|I|^{-p}$ over the intervals $I=(x_0,y_0)$ of the groups.
We call these the upward selected intervals.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. The pairs with $y<x$.} For the part of the sum with $y<x$ reflect the line.
The function $x\mapsto f(-x)$ has the reflected crossings, and its derivative at $-x$ is $-g(x)$.
So every sign changes, while each product $\tau_x\tau_y$ and each distance $|x-y|$ stays the same.
A pair $y<x$ becomes a pair with the $a$-crossing on the left, and Step~2 applies to the reflected function.

The intervals selected for the function $x\mapsto f(-x)$, reflected back, are intervals $(y_0,x_0)$ with $f(y_0)=b$, $f(x_0)=a$ and $a<f<b$ inside.
On them the graph passes from $b$ down to $a$.
The part of the sum with $y<x$ is at most the sum of $|I|^{-p}$ over these downward selected intervals.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. The selected intervals are distinct components.} In the ordered list
of crossings, the selected intervals join consecutive points at
different levels and hence have disjoint interiors.
Each selected interval lies in the open set $\{a<f<b\}$ and its ends do not, so it is a connected component of this set.

No component is selected twice.
Two upward intervals, or two downward ones, have different ends $y_0$, and an upward interval has $f=a$ at its left end, where a downward one has $f=b$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 5. The bound on each selected interval, and the sum.} To bound $|I|^{-p}$ for a selected interval~$I$ we use the primitive of $w$. This primitive is continuously differentiable on $[a,b]$,
because a passage through zero occurs only in the signed case,
where $1/\nu-1>0$. Thus on each selected interval $I$,
\[
 D(a,b)\by{chain rule}=\left|\int_I g\,w(f)\dif x\right|
 \by{H\"older}\le |I|^{p/q}
       \left(\int_I |g|^q w(f)^q\dif x\right)^{1/q}.
\]
Raising the bound to the power $q$ gives
$|I|^{-p}\le D(a,b)^{-q}\int_I|g|^q w(f)^q\dif x$.

Sum over the disjoint interiors.
The selected intervals $I$, upward and downward, lie in $\{a<f<b\}$, so the integrals over them add up to at most the integral in~\eqref{eq:cross}:
\begin{align*}
 \sum_{f(x)=a,\ f(y)=b}\frac{\tau_x\tau_y}{|x-y|^p}
 &\by{Steps 2 and 3}\le\sum_I|I|^{-p}
 \by{H\"older}\le\frac{1}{D(a,b)^q}\sum_I\int_I|g|^q w(f)^q\dif x\\
 &\by{Step 4}\le\frac{1}{D(a,b)^q}\int_{\{a<f<b\}}|g|^q w(f)^q\dif x . \qedhere
\end{align*}
\end{proof}

\subsection{The finite part of the level integral}
Section~\ref{sec:gradproof} integrates the inequality~\eqref{eq:cross} over the pairs of levels $a<b$ whose distance exceeds a given number, and then averages over this number.
By Tonelli's theorem the right side becomes an integral over $x$ of $|g(x)|^qw(f(x))^q$ times the integral of $D(a,b)^{-q}$ over the pairs with $a<f(x)<b$.

Scaling both levels by $|f(x)|$, and reflecting them when $f(x)<0$, turns this inner integral into a power of $|f(x)|$ times the same integral over the pairs with $a<1<b$, whose distance now exceeds the given number divided by $|f(x)|$.
This subsection computes that integral as a function of the least distance.

For a least distance $\eps>0$ let
\[
 T_+(\eps)=\iint_{\substack{0<a<1<b\\ b-a>\eps}}D(a,b)^{-q}\dif a\dif b .
\]
Write $T$ for the same integral with $a<1$ of either sign.
We call $T_+$ and $T$ the level integrals.

The finite parts of the two level integrals are the constants $j_+$ and $j$ of Lemma~\ref{lem:finite} below.

In Lemma~\ref{lem:finite} and below $O_s(X)$ denotes a quantity bounded in absolute value by $CX$ with a constant $C$ that depends only on $s$; other subscripts are read in the same way.

\begin{lemma}\label{lem:finite}
Let $1<p<3$, $s=(p-1)/2$ and $\nu=p/2$. As $\eps\downarrow0$,
\begin{equation}\label{eq:finite}
 T_+(\eps)=\frac{\eps^{1-p}}{p-1}+j_++O_s(\eps^{3-p}),
 \qquad j_+=-\frac{p^{1-p}}{2(p-1)}\B(1-s,\nu).
\end{equation}
For $1<p<2$ the formula for $T$ has the same leading term and error, with
\begin{equation}\label{eq:signedfinite}
 j=j_++\nu^{1-p}\B(\nu,\nu+1)=(1-\sin(\pi s))j_+ .
\end{equation}
In either formula the difference from the leading term is bounded on
$0<\eps<\infty$.
\end{lemma}

\begin{proof}
\emph{Step 1. The integral in the ratio of the levels.} Let $0<\eps<1/2$. In the part of the domain of $T_+(\eps)$ where $a/b<1-\eps$, put $r=a/b$.
There $b-a=b(1-r)>\eps$, since $b>1$, so the condition $b-a>\eps$ holds on the whole of this part.
The part is the set $0<r<1-\eps$, $1<b<1/r$, and $\dif a\dif b=b\dif r\dif b$.

Since $D(a,b)=\nu b^{1/\nu}(1-r^{1/\nu})$ and $1-q/\nu=-1-1/\nu$, the contribution is
\begin{align*}
 T_+^{(1)}&\by{$r=a/b$}=\nu^{-q}\int_0^{1-\eps}\frac{1}{(1-r^{1/\nu})^q}
                        \int_1^{1/r} b^{-1-1/\nu}\dif b\dif r\\
  &\by{integrate in $b$}=\nu^{-p}\int_0^{1-\eps}(1-r^{1/\nu})^{-p}\dif r\\
  &\by{$r\mapsto v$}=\nu^{-p}\int_{v_\eps}^1\Bigl(\frac{2v}{1+v}\Bigr)^{-p}\,2\nu\,(1-v)^{\nu-1}(1+v)^{-\nu-1}\dif v\\
  &\by{$p=2\nu$}=p^{1-p}\int_{v_\eps}^1 v^{-p}(1-v^2)^{\nu-1}\dif v .
\end{align*}
The substitution is $v=(1-r^{1/\nu})/(1+r^{1/\nu})$, for which
\[
 r=\Bigl(\frac{1-v}{1+v}\Bigr)^{\nu},\qquad
 1-r^{1/\nu}=\frac{2v}{1+v},\qquad
 \dif r=-2\nu\,(1-v)^{\nu-1}(1+v)^{-\nu-1}\dif v .
\]
It takes $r=0$ to $v=1$ and $r=1-\eps$ to $v_\eps$, where
\begin{align*}
 (1-\eps)^{1/\nu}&\by{Taylor}=1-\frac{\eps}{\nu}+\frac{(1-\nu)\eps^2}{2\nu^2}+O_s(\eps^3),\\
 v_\eps=\frac{1-(1-\eps)^{1/\nu}}{1+(1-\eps)^{1/\nu}}
       &=\frac{(\eps/\nu)\bigl(1-(1-\nu)\eps/(2\nu)+O_s(\eps^2)\bigr)}{2\bigl(1-\eps/(2\nu)+O_s(\eps^2)\bigr)}\\
       &=\frac{\eps}{p}\bigl(1+\eps/2+O_s(\eps^2)\bigr).
\end{align*}

Differentiation gives
\[
 \frac{d}{dv}\big[v^{1-p}(1-v^2)^\nu\big]
   =-(p-1+v^2)v^{-p}(1-v^2)^{\nu-1}.
\]
Consequently
\begin{align*}
 T_+^{(1)}&\by{parts}=\frac{p^{1-p}}{p-1}
  \left[v_\eps^{1-p}(1-v_\eps^2)^\nu
       -\int_{v_\eps}^1 v^{2-p}(1-v^2)^{\nu-1}\dif v\right]\\
  &\by{Taylor}=\frac{\eps^{1-p}}{p-1}-\frac12\eps^{2-p}
       -\frac{p^{1-p}}{2(p-1)}\B(1-s,\nu)+O_s(\eps^{3-p}).
\end{align*}
For the second line,
\begin{align*}
 v_\eps^{1-p}(1-v_\eps^2)^\nu
  &=(\eps/p)^{1-p}\bigl(1-(p-1)\eps/2+O_s(\eps^2)\bigr),\\
 \int_{v_\eps}^1 v^{2-p}(1-v^2)^{\nu-1}\dif v
  &=\frac12\B(1-s,\nu)-\int_0^{v_\eps} v^{2-p}(1-v^2)^{\nu-1}\dif v .
\end{align*}
The integral from $0$ to $v_\eps$ is $O_s(v_\eps^{3-p})$.
For the beta integral use $v^2$ as integration variable; its first argument is $(3-p)/2=1-s$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. The boundary triangle.} The rest of the domain is a triangle with vertices
$(1-\eps,1)$, $(1,1+\eps)$ and $(1,1/(1-\eps))$.
It is the set where $a\ge(1-\eps)b$, $b>a+\eps$ and $a<1$.
Its area is $\eps^3/(2(1-\eps))$: the side on the line $a=1$ has length $\eps^2/(1-\eps)$, and the opposite vertex is at distance $\eps$ from that line.

Throughout the triangle $D(a,b)=\eps(1+O_s(\eps))$,
because $\eps<b-a\le\eps b\le\eps/(1-\eps)$ there and $w=1+O_s(\eps)$ on $[1-\eps,1/(1-\eps)]$.

The triangle's contribution
$\eps^{2-p}/2+O_s(\eps^{3-p})$ cancels the second term of $T_+^{(1)}$.
This contribution is the area times $\eps^{-q}(1+O_s(\eps))$, and $3-q=2-p$.
The third term of $T_+^{(1)}$ is $j_+$, so the two parts add up to the first formula of~\eqref{eq:finite}:
\begin{align*}
 T_+(\eps)&=\Bigl[\frac{\eps^{1-p}}{p-1}-\frac12\eps^{2-p}+j_++O_s(\eps^{3-p})\Bigr]
           +\Bigl[\frac12\eps^{2-p}+O_s(\eps^{3-p})\Bigr]\\
  &=\frac{\eps^{1-p}}{p-1}+j_++O_s(\eps^{3-p}).
\end{align*}

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. Opposite signs.} For $1<p<2$ the additional part of $T(\eps)$ has $a<0$,
so $b-a>1$. Setting $r=-a/b$ gives, on the set $r>0$, $b>1$,
\[
 D(a,b)=\nu\bigl(b^{1/\nu}+|a|^{1/\nu}\bigr)=\nu b^{1/\nu}(1+r^{1/\nu}),
 \qquad \dif a\dif b=b\dif r\dif b .
\]
Since $1-q/\nu=-1-1/\nu$, the additional part is the extra integral
\[
 \nu^{-q}\int_1^\infty b^{-1-1/\nu}\dif b
          \int_0^\infty(1+r^{1/\nu})^{-q}\dif r
 \by{beta}=\nu^{1-p}\B(\nu,\nu+1).
\]
Here $x=r^{1/\nu}$ turns the integral in $r$ into $\nu\int_0^\infty x^{\nu-1}(1+x)^{-q}\dif x=\nu\B(\nu,q-\nu)$, and $q-\nu=\nu+1$.
The integral in $b$ is $\nu$, and $2-q=1-p$.

The extra integral is the same for every $\eps$, so for $0<\eps<1/2$
\begin{align*}
 T(\eps)&=T_+(\eps)+\nu^{1-p}\B(\nu,\nu+1)\\
  &\by{\eqref{eq:finite}}=\frac{\eps^{1-p}}{p-1}+j_++\nu^{1-p}\B(\nu,\nu+1)+O_s(\eps^{3-p}).
\end{align*}
This is the formula for $T$, with $j=j_++\nu^{1-p}\B(\nu,\nu+1)$ as in~\eqref{eq:signedfinite}.

The beta functions are quotients of gamma functions,
\[
 \B(\nu,\nu+1)=\frac{\Gamma(\nu)\Gamma(\nu+1)}{\Gamma(p+1)},\qquad
 \B(1-s,\nu)=\frac{\Gamma(1-s)\Gamma(\nu)}{\Gamma(3/2)},
\]
and the duplication formula at the argument $s+1$ reads $\Gamma(p+1)=2^p\Gamma(s+1)\Gamma(\nu+1)/\sqrt\pi$.
With $p/\nu=2$, $\Gamma(3/2)=\sqrt\pi/2$, $p-1=2s$ and $\Gamma(s+1)=s\Gamma(s)$, and by reflection,
\[
 \begin{aligned}
 \frac{\nu^{1-p}\B(\nu,\nu+1)}{-j_+}
 &\by{\eqref{eq:finite}}=2^p(p-1)\frac{\B(\nu,\nu+1)}{\B(1-s,\nu)}
 \by{beta}=
 \frac{2^p(p-1)\Gamma(\nu+1)\Gamma(3/2)}
      {\Gamma(p+1)\Gamma(1-s)}\\
 &\by{duplication}=\frac{(p-1)\pi}{2\Gamma(s+1)\Gamma(1-s)}
 =\frac{\pi}{\Gamma(s)\Gamma(1-s)}
 \by{reflection}=\sin(\pi s),
 \end{aligned}
\]
as required in~\eqref{eq:signedfinite}.

For the last sentence of the lemma, the two formulas bound the difference from the leading term when $\eps$ is near zero. Away from zero,
$T_+$, $T$ and $\eps^{1-p}/(p-1)$ are bounded since each is
nonnegative and nonincreasing.
\end{proof}

At $p=2$ the second formula of~\eqref{eq:finite} gives $j_+=-\B(1/2,1)/4=-1/2$, and direct integration gives the same value.
Here $D(a,b)=b-a$.
For a given difference $t=b-a$ the values of $a$ with $0<a<1<b$ fill an interval of length $\min(t,1)$, so for $0<\eps<1$
\[
 T_+(\eps)=\int_\eps^1 t^{-2}\dif t+\int_1^\infty t^{-3}\dif t
           =\eps^{-1}-1/2 .
\]

\subsection{Proof of the gradient inequality}\label{sec:gradproof}
\begin{proof}[Proof of the inequalities in Theorem~\ref{thm:gradient}]
The first four steps are on the line, for a real $f\in\smooth(\R)$ and $g=f'$.
They treat in two ways the behaviour, as $\delta\downarrow0$, of a double integral $L_\delta$ of $g(x)g(y)|x-y|^{-p}$ that is damped where $|f(y)-f(x)|<\delta$.

Step~2 writes $L_\delta$ as an integral over pairs of levels.
By Lemmas~\ref{lem:cross} and~\ref{lem:finite} it is at most a divergent term $L_\delta^0$ plus a negative multiple of $P=\int|g|^q|f|^{-2s}\dif x$, up to a term that tends to zero.
Step~1 shows that $P$ is finite.

Steps~3 and~4 show, from the definition of $L_\delta$, that $L_\delta-L_\delta^0$ tends to a negative multiple of $\Q_s(f)$.
Together this limit and the bound of Step~2 give each inequality of Theorem~\ref{thm:gradient} between $P$ and $\Q_s(f)$, with its coefficient.
Step~5 passes to $\R^n$ by slicing, to $H^{1+s}$ by approximation, and to $s=1$ by a limit.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 1. Integrability.} For $f\in\smooth(\R)$ the quantity
$P=\int |g|^q|f|^{-2s}\dif x$ is finite in the nonnegative case and in the signed case.

In the nonnegative case $|g|^2\le2\|f''\|_\infty f$; this is the inequality in the title of~\cite{MK}.
For every real $t$ we have $0\le f(x+t)\le f(x)+tg(x)+t^2\|f''\|_\infty/2$,
so the discriminant $g(x)^2-2\|f''\|_\infty f(x)$ of the quadratic in $t$ is at most zero.

Hence the integrand is bounded by a constant times $f^{1-s}$.
Since $s<1$, the function $f^{1-s}$ is bounded and has compact support.

In the signed case set
$\Omega_\eps(z)=\int_0^z(|t|+\eps)^{-2s}\dif t$. Then
\[
 \int |g|^q(|f|+\eps)^{-2s}\dif x
   \by{parts}= -\int (|g|^{2s}g)' \Omega_\eps(f)\dif x .
\]
Here $|g|^{2s}g$ is continuously differentiable with derivative $p|g|^{2s}g'$, and $\Omega_\eps(f)$ has derivative ${(|f|+\eps)}^{-2s}g$.

The bound $|\Omega_\eps(z)|\le |z|^{1-2s}/(1-2s)$ is uniform in $\eps>0$.
So the right side is at most $p\|g\|_\infty^{2s}\|g'\|_1\|f\|_\infty^{1-2s}/(1-2s)$ for every $\eps>0$.

Let $\eps\downarrow0$.
The integrand on the left increases to $|g|^q|f|^{-2s}$ on $\{f\ne0\}$.
On $\{f=0\}$ it vanishes almost everywhere, because $g=0$ almost everywhere there.
Monotone convergence gives $P<\infty$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. The integral over pairs of levels.} To integrate~\eqref{eq:cross} we weight each pair of levels by
$\chi((b-a)/\delta)$, where $\delta>0$ and $\chi(z)=\min(z^2,1)$.
Put $c_s=4^s\Gamma(\nu)/\sqrt\pi$, $d_s=\Gamma(1-s)/s$ and
\[
 L_\delta=c_s\iint_{\R^2}
 \frac{g(x)g(y)}{|x-y|^p}\chi\left(\frac{f(y)-f(x)}{\delta}\right)
 \dif x\dif y .
\]

The integrand near $x=y$ is $O_{f,\delta}(|x-y|^{2-p})$ on a bounded
set,
because $\chi(z)\le z^2$ and $|f(y)-f(x)|\le\|g\|_\infty|x-y|$, and the integrand vanishes unless $x$ and $y$ lie in the support of $g$.
Since $p<3$, the integral $L_\delta$ converges absolutely.

Change variables on each pair of components of $\{g\ne0\}$
and sum absolutely. The components are countably many open intervals, and $f$ is strictly monotone on each of them.
On a pair of components put $a=f(x)$ and $b=f(y)$.
The Jacobians leave the signs of the derivatives, so $g(x)g(y)\dif x\dif y$ becomes $\sgn g(x)\,\sgn g(y)\dif a\dif b$.

The change of variables $a=f(x)$, $b=f(y)$ applies to the absolute value of the integrand.
Summed over the pairs of components it gives the integral of the absolute value of the integrand of $L_\delta$, which is finite.
So the sum over the pairs of components may be exchanged with the integral over the levels.

For each pair of levels the sum then runs over the points $x$ of $\{f=a\}$ and $y$ of $\{f=b\}$ at which $g\ne0$.
Critical values have measure zero by Sard's theorem.
So for almost every pair $(a,b)$ both levels are regular and nonzero, and the sum runs over all crossings of the two levels.
In the nonnegative case the inequality $|g|^2\le2\|f''\|_\infty f$ of Step~1 gives $f>0$ wherever $g\ne0$, so only positive levels occur.

The two orders of each pair of levels contribute equally to $L_\delta$, because its integrand does not change when $x$ and $y$ are exchanged. Thus
\[
 L_\delta\by{levels}=2c_s\iint_{a<b}\chi((b-a)/\delta)
 \sum_{f(x)=a,\ f(y)=b}\frac{\tau_x\tau_y}{|x-y|^p}
 \dif a\dif b .
\]

We apply~\eqref{eq:cross} to the sum in the last display. On the right side of this inequality we may restrict the integral to $\{f\ne0\}$
since $g=0$ almost everywhere on the zero set. To treat the two cases together, set $(T_*,j_*)$ equal to $(T_+,j_+)$ for~\eqref{eq:positive} and to $(T,j)$ for~\eqref{eq:signed}.

In the nonnegative case the first two lines of the next display have $a>0$.
Using $\chi(z)=\int_0^1 2r\,\ind_{\{|z|>r\}}\dif r$ at $z=(b-a)/\delta$ and then Tonelli on the nonnegative
bound, we find
\begin{align*}
 L_\delta
 &\by{\eqref{eq:cross}}\le 2c_s\iint_{a<b}\int_0^1 2r\,\ind_{\{b-a>\delta r\}}
 D(a,b)^{-q}\int_{\{a<f<b\}} |g|^q w(f)^q\dif x\dif r\dif a\dif b\\
 &\by{Tonelli}=2c_s\int_{\{f\ne0\}} |g|^q w(f)^q
 \int_0^1 2r\iint_{\substack{a<f(x)<b\\b-a>\delta r}}
             D(a,b)^{-q}\dif a\dif b\dif r\dif x\\
 &\by{scaling}=2c_s\int_{\{f\ne0\}} |g|^q |f|^{-2s}
      \int_0^1 2r\,T_*(\delta r/|f|)\dif r\dif x .
\end{align*}

On $\{f\ne0\}$ scale both levels by $|f|$, reflecting for negative $f$.
The power of $|f|$ is $q{(1/\nu-1)}+2-q/\nu=-2s$.
Its three terms come from $w(f)^q$, from $\dif a\dif b$ and from $D(a,b)^{-q}$.
The scaling uses $D(ta,tb)=t^{1/\nu}D(a,b)$ for $t>0$, and the reflection uses $D(-b,-a)=D(a,b)$.

By Lemma~\ref{lem:finite}, $T_*(\eps)$ is $\eps^{1-p}/(p-1)=\eps^{-2s}/(2s)$ plus a bounded function of $\eps$.
At $\eps=\delta r/|f|$ the first part is $\delta^{-2s}r^{-2s}|f|^{2s}/(2s)$, and its factor $|f|^{2s}$ cancels $|f|^{-2s}$.
Since $\int_0^1 2r^{1-2s}\dif r=1/(1-s)$, the leading term is
\[
 L_\delta^0=\frac{c_s\delta^{-2s}}{s(1-s)}\int |g|^q\dif x .
\]
The integral may be taken over the whole line, since $g=0$ almost everywhere on $\{f=0\}$.

After subtraction of the leading term the inner integral becomes
\[
 \int_0^1 2r\Bigl[T_*(\eps)-\frac{\eps^{-2s}}{2s}\Bigr]_{\eps=\delta r/|f|}\dif r
 \by{Lemma~\ref{lem:finite}}\longrightarrow j_*
 \qquad(f\ne0).
\]
By Lemma~\ref{lem:finite} the bracket is a bounded function of $\eps$ and tends to $j_*$ as $\eps\downarrow0$.
So for each $x$ with $f(x)\ne0$ the limit just displayed holds by bounded convergence in $r$.

Let $C$ be a constant that bounds the absolute value of the bracket.
For every $\delta$ the inner integral is at most $C$ in absolute value, so $C|g|^q|f|^{-2s}$ dominates the integrand in $x$.
This dominating function is integrable because $P$ is finite. Dominated convergence gives
\begin{equation}\label{eq:levelbound}
 \limsup_{\delta\downarrow0}(L_\delta-L_\delta^0)\by{domination}\le 2c_s j_*P .
\end{equation}

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. Midpoint subtraction.} Step~2 bounded the upper limit of $L_\delta-L_\delta^0$. We now compute its limit, from the definition of $L_\delta$ as an integral over $(x,y)$.

Write $x=m-h/2$, $y=m+h/2$.
We have
\[
 L_\delta^0=c_s\iint |h|^{-p}g(m)^2\chi(hg(m)/\delta)\dif m\dif h .
\]
Indeed for $g(m)\ne0$ put $\ell=\delta/|g(m)|$. Then
\[
 \int_\R |h|^{-p}\chi(h/\ell)\dif h
 \by{split at $\ell$}=2\ell^{1-p}\left(\frac1{3-p}+\frac1{p-1}\right)
 \by{$p=1+2s$}=\frac{\ell^{-2s}}{s(1-s)}.
\]
For $g(m)=0$ the integrand vanishes.

In the rest of this step $C$ denotes a constant that depends only on $f$ and $s$ and may change from one bound to the next.

For $|h|\le1$ Taylor's formula at $m$ gives
\[
 |g(x)g(y)-g(m)^2|\le C h^2,\qquad
 |f(y)-f(x)-hg(m)|\le C |h|^3 .
\]

To compare the cutoffs in the integrands of $L_\delta$ and $L_\delta^0$ we use a bound for $\chi$ alone. For $z\ne0$, every real $z'$ and every $\delta>0$ we have
$|\chi(z'/\delta)-\chi(z/\delta)|\le4|z'-z|/|z|$.
Indeed if $\delta\ge |z|/2$ use the Lipschitz constant $2$ of $\chi$.
Otherwise both cutoffs are equal to~$1$ when $|z'-z|<|z|/2$, and for larger differences
the left side is at most $1$ and the right side at least $2$.

Hence, by the second Taylor bound with $z=hg(m)$ and $z'=f(y)-f(x)$,
\[
 g(m)^2\left|\chi\left(\frac{f(y)-f(x)}\delta\right)
      -\chi\left(\frac{hg(m)}\delta\right)\right|
 \by{cutoff}\le C h^2|g(m)|.
\]
When $hg(m)=0$ the left side vanishes.

The difference of the integrands of $L_\delta$ and $L_\delta^0$ is $c_s|h|^{-p}$ times
\[
 \bigl(g(x)g(y)-g(m)^2\bigr)\chi\left(\frac{f(y)-f(x)}\delta\right)
 +g(m)^2\left[\chi\left(\frac{f(y)-f(x)}\delta\right)-\chi\left(\frac{hg(m)}\delta\right)\right].
\]

For $|h|\le1$ the difference of the integrands is therefore bounded
by $C|h|^{2-p}$ on a fixed compact interval of $m$ and vanishes outside it. For $|h|>1$ the absolute difference is at most $c_s|h|^{-p}(|g(x)g(y)|+g(m)^2)$, so its integral in $m$ is at most
$2c_s|h|^{-p}\|g\|_2^2$ by Cauchy--Schwarz.

Neither the bound for $|h|\le1$ nor the bound for the integral in $m$ for $|h|>1$ depends on $\delta$.
The first is integrable over $|h|\le1$ because $p<3$, and the second over $|h|>1$ because $p>1$.

As $\delta\downarrow0$ we have $\chi(z/\delta)\to1$ for every $z\ne0$.
Pairs with $f(x)=f(y)$ and $g(x)g(y)\ne0$ have area zero, by the
changes of variables of Step~2 on monotonicity intervals.
Where $g(x)g(y)=0$ the first product of the next display is zero for every $\delta$, and where $g(m)=0$ the second is.
So for almost every $(m,h)$
\begin{align*}
 g(x)g(y)\,\chi\left(\frac{f(y)-f(x)}\delta\right)&\longrightarrow g(x)g(y),\\
 g(m)^2\,\chi\left(\frac{hg(m)}\delta\right)&\longrightarrow g(m)^2 ,
\end{align*}
and the difference of the integrands tends to $c_s|h|^{-p}(g(x)g(y)-g(m)^2)$.

With the bound $C|h|^{2-p}$ for $|h|\le1$, the bound $c_s|h|^{-p}(|g(x)g(y)|+g(m)^2)$ for $|h|>1$ gives one function of $(m,h)$ that dominates the absolute difference, is integrable over the plane and does not depend on $\delta$.
Dominated convergence on the plane gives
\begin{equation}\label{eq:space}
\begin{aligned}
 \lim_{\delta\downarrow0}(L_\delta-L_\delta^0)
 &\by{limit}=c_s\int |h|^{-p}\int (g(x)g(y)-g(m)^2)\dif m\dif h\\
 &\by{translation}=-\frac{c_s}{2}\iint\frac{|g(x)-g(y)|^2}{|x-y|^p}\dif x\dif y
 \by{Step 4}=-d_s\Q_s(f).
\end{aligned}
\end{equation}
For the translation at fixed $h$ use
\[
 \int g(m)^2\dif m
 =\frac12\int\big(g(m-h/2)^2+g(m+h/2)^2\big)\dif m .
\]

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. The Fourier integral and the coefficients.} The last equality in~\eqref{eq:space} holds
for any $f\in H^1(\R)$ with $g=f'$, allowing infinite values.
For $t>0$ the heat kernel $e^{-h^2/(4t)}/\sqrt{4\pi t}$ has integral one, and convolution with it multiplies $\widehat g(\xi)$ by $e^{-t\xi^2}$. So
\begin{align*}
 &\frac12\iint \frac{e^{-(x-y)^2/(4t)}}{\sqrt{4\pi t}}\,|g(x)-g(y)|^2\dif x\dif y\\
 &\qquad=\int g(x)^2\dif x-\iint \frac{e^{-(x-y)^2/(4t)}}{\sqrt{4\pi t}}\,g(x)g(y)\dif x\dif y\\
 &\qquad\by{Plancherel}=\int(1-e^{-t\xi^2})|\widehat g(\xi)|^2\dif\xi .
\end{align*}
Integrate against $t^{-1-s}\dif t$.
For $h\ne0$ and $\lambda\ge0$ the integrals in $t$ are
\begin{align*}
 \int_0^\infty t^{-1-s}\frac{e^{-h^2/(4t)}}{\sqrt{4\pi t}}\dif t
   &\by{$h^2/(4t)$}=\frac{4^s\Gamma(\nu)}{\sqrt\pi}|h|^{-p}=c_s|h|^{-p},\\
 \int_0^\infty t^{-1-s}(1-e^{-t\lambda})\dif t
   &\by{parts}=\frac1s\int_0^\infty t^{-s}\lambda e^{-t\lambda}\dif t
   =\frac{\Gamma(1-s)}{s}\lambda^s= d_s\lambda^s .
\end{align*}
Since
$|\widehat g(\xi)|^2=\xi^2|\widehat f(\xi)|^2$, Tonelli gives the
last equality in~\eqref{eq:space}, with $h=x-y$ and $\lambda=\xi^2$:
\begin{align*}
 \frac{c_s}{2}\iint\frac{|g(x)-g(y)|^2}{|x-y|^p}\dif x\dif y
 &=d_s\int|\xi|^{2s}|\widehat g(\xi)|^2\dif\xi\\
 &=d_s\int|\xi|^{2+2s}|\widehat f(\xi)|^2\dif\xi=d_s\Q_s(f).
\end{align*}

By~\eqref{eq:space} the left side of~\eqref{eq:levelbound} equals $-d_s\Q_s(f)$.
So~\eqref{eq:levelbound} reads $d_s\Q_s(f)\ge-2c_sj_*P$, where $j_*<0$.
Since $p-1=2s$, $1-s+\nu=3/2$, $\Gamma(3/2)=\sqrt\pi/2$ and $p=2\nu$,
\begin{align*}
 \frac{-2c_sj_+}{d_s}
 &\by{\eqref{eq:finite}}=\frac{4^s\Gamma(\nu)p^{-2s}}{2\sqrt\pi\,\Gamma(1-s)}
          \B(1-s,\nu)
 \by{beta}=\frac{\Gamma(\nu)^2}{\pi\nu^{2s}}=K_s^+,\\
 \frac{-2c_sj}{d_s}
 &\by{\eqref{eq:signedfinite}}=(1-\sin(\pi s))\,\frac{-2c_sj_+}{d_s}=K_s .
\end{align*}
Dividing $d_s\Q_s(f)\ge-2c_sj_*P$ by $d_s$ therefore gives
\[
 K_s^+P\le\Q_s(f)\quad\text{in the nonnegative case},\qquad
 K_sP\le\Q_s(f)\quad\text{in the signed case}.
\]
These are~\eqref{eq:positive} and~\eqref{eq:signed} on the line for $f\in\smooth(\R)$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 5. Slicing and approximation.} Let $f\in\smooth(\R^n)$, nonnegative for~\eqref{eq:positive}, and let $\theta$ be a unit vector.
For each $z\in\theta^\perp$ the restriction $t\mapsto f(z+t\theta)$ is smooth with compact support on the line.
It is nonnegative when $f$ is, and its derivative is $\theta\cdot\nabla f(z+t\theta)$.
So Steps~1 to~4 give~\eqref{eq:positive} and~\eqref{eq:signed} on the line for every restriction.

In $\R^n$ integrate the inequalities on $z+\R\theta$ over $z\in\theta^\perp$.
By Tonelli's theorem the left sides integrate to the coefficient times $\int_{\R^n}|\theta\cdot\nabla f|^q|f|^{-2s}\dif x$.

For the right sides, Plancherel's theorem gives $|\xi\cdot\theta|^q$ on the Fourier side.
In the coordinates $x=z+t\theta$ the Fourier transform on $\R^n$ is the transform in $t$ followed by the transform in $z$,
and $\xi\cdot\theta$ is the frequency dual to $t$.
So Plancherel's theorem in $z$ gives
\begin{equation}\label{eq:slicing}
 \int_{\theta^\perp}\Q_s\bigl(t\mapsto f(z+t\theta)\bigr)\dif z
 =\int_{\R^n}|\xi\cdot\theta|^q|\widehat f(\xi)|^2\dif\xi .
\end{equation}

The same computation, with Tonelli's theorem for the exchange of the integrals,
gives the slicing identity~\eqref{eq:slicing} for every $f\in L^2(\R^n)$, with both sides possibly infinite.
For almost every $z\in\theta^\perp$ the restriction $t\mapsto f(z+t\theta)$ of such an $f$ is square integrable, and the transforms in $t$ and in $z$ are unitary on $L^2(\R^n)$.
Section~\ref{sec:pieces} uses the identity in this generality.

Now take the expectation $\E$ over $\theta$ uniform on the unit sphere.
The gradient and Fourier integrals
gain the same factor $\E|\theta_1|^q$, since
$\E|\xi\cdot\theta|^q=|\xi|^q\E|\theta_1|^q$ for every $\xi\in\R^n$.
All integrands are nonnegative, so by Tonelli's theorem the expectation may be taken under the integrals.
Dividing by $\E|\theta_1|^q$ gives~\eqref{eq:positive} and~\eqref{eq:signed} for $f\in\smooth(\R^n)$.

For density, let $f\in H^{1+s}(\R^n)$, with $s<1$ and $f\ge0$ for~\eqref{eq:positive} and with $s<1/2$ for~\eqref{eq:signed}.
Convolve $f$ with dilates of a nonnegative $\smooth$ kernel of integral one.

The Fourier transform of each convolution is $\widehat f$ times a dilate of a Schwartz function
that is bounded by one and equals one at the origin.
So the convolutions are smooth, and by dominated convergence they tend to $f$ in $H^{1+s}$ as the scale of the dilate tends to zero.

Each convolution lies in $H^2$. By the product rule,
multiplying it by a nonnegative cutoff $\eta(x/R)$, with
$\eta\in\smooth(\R^n)$ equal to one on the unit ball, changes it
by $o(1)$ in $H^2$ as $R\to\infty$.
Indeed a derivative that falls on the cutoff brings a factor $1/R$.
The other terms are $1-\eta(x/R)$ times a square integrable function, and they tend to zero in $L^2$ by dominated convergence.

For approximation in $H^{1+s}$ let the radius tend to infinity
before removing the mollifier.
Take the dilate at the scale $1/k$, and choose the radius so large that the cutoff changes the convolution by at most $1/k$ in $H^2$.
Call the cutoff times the convolution $f_k$.

Each $f_k$ lies in $\smooth(\R^n)$.
Since the $H^2$ norm dominates the $H^{1+s}$ norm, $f_k\to f$ in $H^{1+s}$.
The cutoffs and convolution preserve
nonnegativity.

The square root of $\Q_s$ is a seminorm bounded by the $H^{1+s}$ norm, so $\Q_s(f_k)\to\Q_s(f)$.
The functions $f_k$ and their gradients converge in $L^2$ to $f$ and $\nabla f$.
Pass to a subsequence along which the functions and their gradients converge almost everywhere.

With the convention fixed before Theorem~\ref{thm:gradient}, $G^{1+s}B^{-s}$ is a lower semicontinuous function of $(G,B)$ on $[0,\infty)^2$.
It is continuous where $B>0$. It tends to $+\infty$ at every point $(G,0)$ with $G>0$.
It is nonnegative and vanishes at the origin.

So the integrand for $f$ is at most the lower limit of the integrands for the $f_k$, almost everywhere.
Fatou's lemma and the convergence of $\Q_s$ along the sequence give each inequality of Theorem~\ref{thm:gradient} for $f$.
In the nonnegative case,
\[
 K_s^+\int_{\R^n}|\nabla f|^qf^{-2s}\dif x
 \by{Fatou}\le\liminf_{k\to\infty}K_s^+\int_{\R^n}|\nabla f_k|^qf_k^{-2s}\dif x
 \by{\eqref{eq:positive}}\le\lim_{k\to\infty}\Q_s(f_k)=\Q_s(f).
\]
The signed case is the same with $K_s$ and $|f|^{-2s}$.

Finally let $s\uparrow1$ for nonnegative $f\in H^2$.
Such an $f$ lies in $H^{1+s}$ for every $s<1$, so~\eqref{eq:positive} holds for it at every $s<1$.

The spectral
multiplier is bounded by $1+|\xi|^4$, and $(1+|\xi|^4)|\widehat f|^2$ is integrable.
So $\Q_s(f)\to\Q_1(f)$ by dominated convergence.
The coefficient $K_s^+$ tends to $\Gamma(3/2)^2/(\pi\cdot(3/2)^2)=1/9$.

Where $f>0$ the integrand $|\nabla f|^{2+2s}f^{-2s}$ tends to $|\nabla f|^4f^{-2}$.
On $\{f=0\}$ the gradient vanishes almost everywhere, and there the integrand is zero for every $s$.
So Fatou on the left gives
\eqref{eq:positive} at $s=1$:
\[
 \int_{\R^n}|\nabla f|^4f^{-2}\dif x
 \by{Fatou}\le\liminf_{s\uparrow1}\int_{\R^n}|\nabla f|^{2+2s}f^{-2s}\dif x
 \by{\eqref{eq:positive}}\le\lim_{s\uparrow1}\frac{\Q_s(f)}{K_s^+}=9\Q_1(f). \qedhere
\]
\end{proof}

\section{The interaction of disjoint nonnegative functions}\label{sec:pieces}

This section proves the bound of Theorem~\ref{thm:pieces} and, from it, the bounds of Theorem~\ref{thm:main}.

If $u,v\in H^{1+s}(\R^n)$ are nonzero and nonnegative with $uv=0$ almost everywhere, their gradients are orthogonal in $L^2$, because each gradient vanishes almost everywhere on the zero set of its function. So at order one the interaction is zero, while for $0<s<1/2$ the interaction $\Q_s(u,v)$ is positive, by
Lemma~\ref{lem:kernel} below. The size of
the interaction depends on how rapidly the functions vanish near one another.

\subsection{A kernel formula for the interaction}\label{sec:kernelformula}
For $0<s<1/2$ the formula~\eqref{eq:kernel} of the next lemma is Theorem~1 of
Musina and Nazarov~\cite{MN}, with their display~(4), applied to $u-v$. Their Theorem~1 states that their display~(4) holds at the order $1+s$ for $0<s<1/2$. That display is the formula~\eqref{eq:kernel} for the positive and the negative part of one function, and the positive and the negative part of $u-v$ are $u$ and $v$.

We give a proof from the heat semigroup, by the method of
Ignatev, Nazarov, Nichitenko and Tursunbaev~\cite[Lemmas~5 and~7]{INNT}.
They remark that their argument, applied to the positive and negative parts of a function on $\R^n$, gives another proof of Theorem~1 of Musina and Nazarov~\cite[Remark~9]{INNT}.

Step~1 below is the identity~\cite[(5)]{INNT} of Ignatev, Nazarov, Nichitenko and Tursunbaev with $m=1$ in their notation, and Step~3 follows their Lemma~7.
Their argument ends with the sign of the interaction, which gives the inequality $\Q_s(|f|)>\Q_s(f)$ of Theorem~1 of Musina and Nazarov for a function $f$ that changes sign.
Step~4, which gives the kernel, is added here.
The proof below holds for $0<s<1$, a larger range than the range $0<s<1/2$ of Theorem~1 of Musina and Nazarov.

For compactly supported $u$ and $v$ with disjoint supports, Musina and
Nazarov~\cite[Theorem~2]{MN} prove the formula at every non-integer order.
They note that this formula had been pointed out independently in two earlier works, which they cite, with an unspecified constant~\cite[Section~2, before Theorem~2]{MN}.

\begin{lemma}\label{lem:kernel}
Let $n\ge1$ and $0<s<1$. If $u,v\in H^{1+s}(\R^n)$ are nonnegative and $uv=0$
almost everywhere, then
\begin{equation}\label{eq:kernel}
 \Q_s(u,v)=C_{n,s}\iint_{\R^n\times\R^n}\frac{u(x)v(y)}{|x-y|^{n+2+2s}}\dif x\dif y,
 \qquad C_{n,s}=\frac{4^{1+s}s(1+s)\Gamma(n/2+1+s)}{\pi^{n/2}\,\Gamma(1-s)} .
\end{equation}
The double integral is finite. The supports of $u$ and $v$ may touch.
\end{lemma}

On the line we write $C_s=C_{1,s}$. The exponent of the kernel is then $3+2s=1+q$.

\begin{proof}
\emph{Step 1. An integral for the multiplier.} Put $\Psi(r)=e^{-r}-1+r$ for $r\ge0$.
Then $\Psi\ge0$, and for every $\lambda\ge0$,
\[
 \lambda^{1+s}=\frac{s(1+s)}{\Gamma(1-s)}
   \int_0^\infty \Psi(t\lambda)\,t^{-2-s}\dif t .
\]

For $\lambda=0$ both sides vanish. For $\lambda>0$ the substitution $r=t\lambda$
takes the factor $\lambda^{1+s}$ out of the integral. Two integrations by parts give
\[
 \int_0^\infty\Psi(r)r^{-2-s}\dif r
 \by{parts}=\frac1{1+s}\int_0^\infty(1-e^{-r})r^{-1-s}\dif r
 \by{parts}=\frac1{s(1+s)}\int_0^\infty e^{-r}r^{-s}\dif r
 =\frac{\Gamma(1-s)}{s(1+s)} .
\]
The boundary terms vanish because $\Psi(r)\le\min(r^2/2,r)$ and
$1-e^{-r}\le\min(r,1)$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. An integral in time.} For $t>0$ put
\[
 b_t(u,v)=\int_{\R^n}\Psi(t|\xi|^2)\widehat u(\xi)\overline{\widehat v(\xi)}\dif\xi .
\]
With the heat semigroup $e^{t\Delta}$, Plancherel's theorem gives
\[
 b_t(u,v)=\la u,e^{t\Delta}v\ra-\la u,v\ra+t\int_{\R^n}\nabla u\cdot\nabla v\dif x .
\]

By Step~1 with $\lambda=|\xi|^2$ and Tonelli's theorem,
\[
 \int_0^\infty\int_{\R^n}\Psi(t|\xi|^2)|\widehat u(\xi)||\widehat v(\xi)|\dif\xi\,t^{-2-s}\dif t
 =\frac{\Gamma(1-s)}{s(1+s)}\int_{\R^n}|\xi|^{2+2s}|\widehat u(\xi)||\widehat v(\xi)|\dif\xi .
\]
The right side is at most a constant times $\Q_s(u)^{1/2}\Q_s(v)^{1/2}$ by the
Cauchy--Schwarz inequality. Fubini's theorem and Step~1 therefore give
\begin{align*}
 \int_0^\infty b_t(u,v)\,t^{-2-s}\dif t
 &\by{Fubini}=\int_{\R^n}\widehat u(\xi)\overline{\widehat v(\xi)}\int_0^\infty\Psi(t|\xi|^2)\,t^{-2-s}\dif t\dif\xi\\
 &\by{Step 1}=\frac{\Gamma(1-s)}{s(1+s)}\int_{\R^n}|\xi|^{2+2s}\,\widehat u(\xi)\overline{\widehat v(\xi)}\dif\xi .
\end{align*}

Since $\Q_s(u+v)=\Q_s(u)+\Q_s(v)+2\Q_s(u,v)$ and $|\widehat u+\widehat v|^2=|\widehat u|^2+|\widehat v|^2+2\operatorname{Re}(\widehat u\,\overline{\widehat v})$, the interaction $\Q_s(u,v)$ is the real part of the last integral.
The functions $u$ and $v$ are real, so the imaginary part of $\widehat u\,\overline{\widehat v}$ is odd in $\xi$, and the last integral is real. Hence
\[
 \Q_s(u,v)=\frac{s(1+s)}{\Gamma(1-s)}\int_0^\infty b_t(u,v)\,t^{-2-s}\dif t .
\]

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. Two terms vanish.} Since $uv=0$ almost everywhere, $\la u,v\ra=0$.

The gradient of $u$ vanishes almost everywhere on $\{u=0\}$, and the gradient of $v$
on $\{v=0\}$. Almost every point lies in one of these two sets, so
$\nabla u\cdot\nabla v=0$ almost everywhere.

Only the heat term of $b_t(u,v)$ remains,
\[
 b_t(u,v)=\la u,e^{t\Delta}v\ra
 =\iint_{\R^n\times\R^n}u(x)v(y)\,\frac{e^{-|x-y|^2/(4t)}}{(4\pi t)^{n/2}}\dif x\dif y .
\]

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. The kernel.} The functions $u$, $v$ and the heat kernel are nonnegative.
By Tonelli's theorem the integral in $t$ may therefore be carried out first.

For $x\ne y$ the substitution $r=|x-y|^2/(4t)$ gives
\[
 \int_0^\infty \frac{e^{-|x-y|^2/(4t)}}{(4\pi t)^{n/2}}\,t^{-2-s}\dif t
 \by{$t\mapsto r$}=
 \frac{4^{1+s}}{\pi^{n/2}|x-y|^{n+2+2s}}\int_0^\infty r^{n/2+s}e^{-r}\dif r
 =\frac{4^{1+s}\,\Gamma(n/2+1+s)}{\pi^{n/2}|x-y|^{n+2+2s}} .
\]
The diagonal $\{x=y\}$ has measure zero. So
\begin{align*}
 \Q_s(u,v)&\by{Steps 2 and 3}=\frac{s(1+s)}{\Gamma(1-s)}\int_0^\infty\iint_{\R^n\times\R^n}u(x)v(y)\,\frac{e^{-|x-y|^2/(4t)}}{(4\pi t)^{n/2}}\dif x\dif y\,t^{-2-s}\dif t\\
 &\by{Tonelli}=\frac{s(1+s)}{\Gamma(1-s)}\cdot\frac{4^{1+s}\,\Gamma(n/2+1+s)}{\pi^{n/2}}\iint_{\R^n\times\R^n}\frac{u(x)v(y)}{|x-y|^{n+2+2s}}\dif x\dif y .
\end{align*}
The product of the two constants is $C_{n,s}$, which proves~\eqref{eq:kernel}.

The double integral is finite because $\Q_s(u,v)$ is.
Its integrand is nonnegative, so the integral converges absolutely.

The proof used that $u$ and $v$ are nonnegative and that $uv=0$ almost everywhere.
It holds whatever the distance between the supports of $u$ and $v$, so the supports may touch.
\end{proof}

The kernel in~\eqref{eq:kernel} is positive. So $\Q_s(u,v)>0$ unless $u$ or $v$
vanishes almost everywhere.

\subsection{A Hardy inequality on the components of the positive set}
For a component $I=(a,b)$ of the positive set of a continuous function
on the line put
\[
 V_I(x)=(x-a)^{-q}+(b-x)^{-q},\qquad x\in I ,
\]
where an infinite endpoint contributes zero.

\begin{lemma}\label{lem:hardy}
For $0<s<1/2$ and $0\le u\in H^{1+s}(\R)$,
\begin{equation}\label{eq:endpoints}
 \Q_s(u)\ge \frac{\Gamma(1+\nu)^2}{\pi}
       \sum_{I}\int_I u^2 V_I\dif x,
 \qquad \nu=1/2+s ,
\end{equation}
where $V_I$ is the weight defined above and the sum is over the positive components of $u$:
the components $I$ of the open set $\{u>0\}$, for the continuous representative of $u$.
\end{lemma}

The constant $\Gamma(1+\nu)^2/\pi$ of Lemma~\ref{lem:hardy} is the value of $\Gamma(\varrho+1/2)^2/\pi$ at $\varrho=1+s$.
For the values $0<\varrho<1$, which lie below the value $\varrho=1+s$ of the lemma, this expression is the best constant $c$ in the inequality
\[
 c\int_0^\infty u^2x^{-2\varrho}\dif x\le\int_\R|\xi|^{2\varrho}|\widehat u(\xi)|^2\dif\xi
\]
for smooth $u$ with compact support in the half-line $(0,\infty)$, by Bogdan and Dyda~\cite[(5)]{BD}. The left side of their display~(5) should read $\mathcal K(u,u)$, the form that they define before it, which on the line is the right side of the inequality above.

\v{S}tampach and Waclawek~\cite[Theorem~1.7]{SW} proved the discrete analogue on the half-line
with the constant $\Gamma(\varrho+1/2)^2/\pi$ for every $\varrho>0$, and showed that the constant is sharp.

In a second preprint, \v{S}tampach and Waclawek~\cite[Remark~1.3]{SW2} proved, for $1<\varrho<3/2$, a Hardy inequality for the power $(-\Delta_{\mathrm D})^\varrho$ of the discrete Dirichlet Laplacian on the half-line, with the weight $n^{-2\varrho}$ at the integer $n\ge1$ and a sharp constant.
The constant is the left side of the identity
\[
 4^\varrho\,\frac{\Gamma((3+2\varrho)/4)^2}{\Gamma((3-2\varrho)/4)^2}
 =(1+\sin(\pi\varrho))\,\frac{\Gamma(\varrho+1/2)^2}{\pi},
\]
which follows from the duplication and reflection formulas for $\Gamma$ at the argument ${(1+2\varrho)/4}$.
At $\varrho=1+s$ the right side is ${(1-\sin(\pi s))\Gamma(1+\nu)^2/\pi}$.

Chen, Frank, Xiao, Yang, Yuan and Zhang~\cite[Theorem~1.3(i) and Remark~6.3]{CFXYYZ} proved a Hardy inequality at the order $1+s$ for smooth $u$ with compact support in any open set $\Omega\subset\R$, with the weight ${\operatorname{dist}(x,\R\setminus\Omega)^{-q}}$ and an unspecified constant.
This inequality gives~\eqref{eq:endpoints} for such $u$ and the components $I$ of $\Omega$, with an unspecified constant, since ${V_I\le2\operatorname{dist}(x,\R\setminus\Omega)^{-q}}$ on $I$.

\begin{proof}[Proof of Lemma~\ref{lem:hardy}]
\emph{Step 1. A change of function.} On $I$ put $w=u^{2/q}\in L^q(I)$. Then $w^q=u^2$ and
$|w'|^q=(2/q)^q |u'|^q u^{2-q}$. Here $2-q=-2s$, so the gradient inequality~\eqref{eq:positive} on the line gives
\[
 \int_I|w'|^q\dif x=\Bigl(\frac2q\Bigr)^q\int_I|u'|^qu^{-2s}\dif x
 \by{\eqref{eq:positive}}\le\Bigl(\frac2q\Bigr)^q\frac{\Q_s(u)}{K_s^+}<\infty .
\]
So $w'$ belongs to $L^q(I)$. At each finite endpoint $w$
has trace zero by continuity.

The proof rests on an inequality for $w$ on $I$, in which $\int_I|w|^qV_I$ is at most a multiple of $\int_I|w'|^q$. We prove this inequality first with a smooth $v$ of compact support in $I$ in place of $w$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. Smooth functions with compact support.} On $I$ let
$P_I=(x-a)^{1-q}-(b-x)^{1-q}$. Again an infinite end contributes zero. The absolute difference of
the two terms is at most the larger one, so
$|P_I|^{q/(q-1)}\le V_I$. Since $-P_I'=(q-1)V_I$, for every smooth $v$ with compact support in $I$ we obtain
\begin{align*}
 (q-1)\int_I |v|^q V_I
 &\by{parts}=q\int_I |v|^{q-2}v v'P_I\\
 &\by{H\"older}\le q\|v'\|_{L^q(I)}
                   \left(\int_I |v|^q V_I\right)^{1-1/q}.
\end{align*}

The integral of $|v|^qV_I$ is finite, because $V_I$ is bounded on the support of $v$.
If it is zero, the inequality for $v$ holds. Otherwise divide by its power $1-1/q$ and raise both sides of the last display to the power $q$. Hence
\[
 \int_I |v'|^q\dif x\ge \left(\frac{q-1}{q}\right)^q
                               \int_I |v|^q V_I\dif x .
\]

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. The inequality for $w$.} When $I=\R$ the weight $V_I$ vanishes and there is nothing more to prove. So let $I$ have at least one finite end.

We cut $w$ off near each finite end of $I$. For $\eps>0$ with $a+2\eps\le b$ and $a<x<a+2\eps$ the zero trace gives
\begin{align*}
 |w(x)|^q&\by{H\"older}\le(x-a)^{q-1}\int_a^{a+2\eps}|w'|^q,\\
 \eps^{-q}\int_a^{a+2\eps}|w|^q
 &\by{integration}\le\frac{2^q}{q}\int_a^{a+2\eps}|w'|^q\longrightarrow0\qquad(\eps\downarrow0).
\end{align*}
For a Lipschitz function $\eta$ with $|\eta'|\le1/\eps$ on $(a,a+2\eps)$, the left side of the second inequality bounds $\int_a^{a+2\eps}|\eta'w|^q$.

When $I$ is a half-line, $w$ is also cut off far from the finite end, at a scale $R$, so that the cut function has compact support in $I$. For a Lipschitz function $\eta$ with $|\eta'|\le1/R$ on $I$, the integral of $|\eta'w|^q$ over $I$ is at most $R^{-q}\int_I|w|^q$, and $\int_I|w|^q=\int_Iu^2$ is finite.

For small $\eps>0$ let $\eta_\eps$ be a Lipschitz function on $I$ with values in $[0,1]$.
It vanishes within distance $\eps$ of each finite end of $I$, has slope at most $1/\eps$ up to distance $2\eps$, and equals one from there on.
If $I$ is a half-line, $\eta_\eps$ equals one only up to distance $1/\eps$ from the finite end, and then decreases to zero with slope $\eps$.
This decrease is the cutoff at scale $R=1/\eps$.

The product rule and the triangle inequality give
\[
 \|(\eta_\eps w)'\|_{L^q(I)}\by{triangle}\le\|w'\|_{L^q(I)}+\|\eta_\eps'w\|_{L^q(I)} .
\]
By the two bounds for Lipschitz functions above, the second with $R=1/\eps$, the last norm tends to zero as $\eps\downarrow0$.

The function $\eta_\eps w$ is continuous with compact support in $I$, and its derivative lies in $L^q(I)$.
The convolutions of $\eta_\eps w$ with smooth mollifiers of small radius are supported in one compact subset of $I$, on which $V_I$ is bounded.
They converge to $\eta_\eps w$ uniformly, and their derivatives converge in $L^q$.
So the inequality for smooth $v$ holds for $v=\eta_\eps w$.

As $\eps\downarrow0$ the functions $\eta_\eps w$ converge to $w$ at every point of $I$. Fatou's lemma and the inequality of Step~2 for $v=\eta_\eps w$ give
\begin{align*}
 \int_I|w|^qV_I&\by{Fatou}\le\liminf_{\eps\downarrow0}\int_I|\eta_\eps w|^qV_I
 \by{Step 2}\le\left(\frac{q}{q-1}\right)^q\liminf_{\eps\downarrow0}\|(\eta_\eps w)'\|_{L^q(I)}^q\\
 &\by{triangle}\le\left(\frac{q}{q-1}\right)^q\lim_{\eps\downarrow0}\bigl(\|w'\|_{L^q(I)}+\|\eta_\eps'w\|_{L^q(I)}\bigr)^q
 \by{limit}=\left(\frac{q}{q-1}\right)^q\int_I|w'|^q .
\end{align*}

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. The sum over the components.} The integrand of~\eqref{eq:positive} is nonnegative, so its integral over the line is at least the sum of its integrals over the components $I$. Thus
\begin{align*}
 \Q_s(u)&\by{\eqref{eq:positive}}\ge K_s^+\int_\R|u'|^qu^{-2s}\dif x
 \ge K_s^+\sum_I\int_I|u'|^qu^{2-q}\dif x\\
 &\by{Step 1}=K_s^+(q/2)^q\sum_I\int_I |w'|^q\dif x
 \by{Step 3}\ge K_s^+\nu^q\sum_I\int_I u^2 V_I\dif x .
\end{align*}
The last step uses $|w|^q=u^2$ and $(q/2)^q((q-1)/q)^q=\nu^q$, which holds since $q-1=2\nu$.
Finally $K_s^+\nu^q=\Gamma(1+\nu)^2/\pi$, since $q-2s=2$ and $\nu\Gamma(\nu)=\Gamma(1+\nu)$.
\end{proof}

This proof holds on a larger range than $s<1/2$, namely $0<s\le1$, the range of~\eqref{eq:positive}.

Appendix~\ref{sec:dyda} gives a second proof of Lemma~\ref{lem:hardy}, which does not use the inequalities of Theorem~\ref{thm:gradient}.

\subsection{Proof of the interaction bound for finite families}
\begin{proof}[Proof of the bound in Theorem~\ref{thm:pieces}]
\emph{Step 1. Weighted squares for a product.} On the line the continuous representatives have disjoint positive sets, because for $i\ne j$ the open set ${\{u_i>0\}}\cap{\{u_j>0\}}$ has measure zero and is therefore empty.

Fix $x<y$ with $u_i(x)u_j(y)>0$ and
$i\ne j$. Let $I$ and $J$ be the components of $\{u_i>0\}$ and
$\{u_j>0\}$ containing $x$ and $y$, respectively. Put $b=\sup I$ and
$c=\inf J$.

The intervals $I$ and $J$ are open and disjoint, and $x<y$.
So $I$ lies to the left of $J$, which gives $x<b\le c<y$. In particular $b$ and $c$ are finite.

Then $y-b\ge y-c>0$ and $c-x\ge b-x>0$,
so $(y-b)(c-x)\ge (b-x)(y-c)$. Hence
\[
 2u_i(x)u_j(y)\by{AM--GM}\le u_i(x)^2\left(\frac{y-b}{b-x}\right)^\nu
                   +u_j(y)^2\left(\frac{c-x}{y-c}\right)^\nu .
\]
The product of the two weights is at least one, because $(y-b)(c-x)\ge(b-x)(y-c)$.
So the right side is at least twice the geometric mean of $u_i(x)^2$ and $u_j(y)^2$, which is the left side.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. Integration against the kernel.} The sum of~\eqref{eq:kernel} over ordered pairs is twice its part with $x<y$.
To see this, split each double integral into the part with $x<y$ and the part with $x>y$.
Renaming the variables turns the part $x>y$ of the pair $(i,j)$ into the part $x<y$ of the pair $(j,i)$. So
\[
 \sum_{i\ne j}\Q_s(u_i,u_j)
 \by{\eqref{eq:kernel}}=C_s\sum_{i\ne j}\iint_{x<y}\frac{2u_i(x)u_j(y)}{(y-x)^{1+q}}\dif x\dif y .
\]

Bound the numerator by the two terms of the inequality for $2u_i(x)u_j(y)$ above.
Fix $i$ and $x$ with $u_i(x)>0$, and let $b$ be the right end of the component of $\{u_i>0\}$ that contains $x$.
A point $y>x$ contributes to $j\ne i$ when $u_j(y)>0$, that is, when the integrand of the pair $(i,j)$ is not zero at $(x,y)$.
The positive sets are disjoint, so each $y$ contributes
to at most one $j$. Each contributing $y$ exceeds $b$, because $x<b\le c<y$ in Step~1.

The first term is the same for every $j$. Summing the integrals of the first term
over these $j$ therefore gives at most
\begin{align*}
 C_s\sum_{j\ne i}\int_{\{y>x,\ u_j(y)>0\}}\frac{u_i(x)^2(y-b)^\nu\dif y}{(b-x)^\nu(y-x)^{1+q}}
 &\le C_s u_i(x)^2\int_b^\infty\frac{(y-b)^\nu\dif y}
 {(b-x)^\nu(y-x)^{1+q}}\\
 &\by{beta}= C_s\B(1+\nu,1+\nu)\frac{u_i(x)^2}{(b-x)^q}.
\end{align*}
Here $y=b+(b-x)t$ gives $\int_0^\infty t^\nu(1+t)^{-1-q}\dif t=\B(1+\nu,q-\nu)$, and $q-\nu=1+\nu$.

When $b=+\infty$ no contributing $y$ exists and the first term gives nothing, in agreement with the convention for $V_I$.

Reflection assigns the second term to the left endpoint.
Fix $j$ and $y$ with $u_j(y)>0$, and let $c$ be the left end of the component of $\{u_j>0\}$ that contains $y$.
Each $x<y$ contributes to at most one $i$, and each contributing $x$ lies to the left of $c$.
The integrals of the second term therefore sum to at most $C_s\B(1+\nu,1+\nu)\,u_j(y)^2(y-c)^{-q}$.

Integrate the first bound over $x$ and the second over $y$, and sum over $i$ and $j$.
On a component $I=(a,b)$ of $\{u_i>0\}$ the first bound carries the weight $(b-x)^{-q}$.
After renaming, the second bound carries the weight $(x-a)^{-q}$ there.
The sum of the two weights is $V_I$.

Summing over components, we obtain
\begin{equation}\label{eq:charge}
 \sum_{i\ne j}\Q_s(u_i,u_j)
 \by{summation}\le C_s\B(1+\nu,1+\nu)
             \sum_i\sum_{I\subset\{u_i>0\}}\int_I u_i^2 V_I\dif x ,
\end{equation}
where $I$ runs over components.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. The constant.} Duplication, applied to $\Gamma(2+2\nu)$, and reflection, with $\Gamma(2+s)=s(1+s)\Gamma(s)$, yield
\begin{align*}
 \Gamma(2+2\nu)&=\frac{4^{1+s}}{\sqrt\pi}\,\Gamma(1+\nu)\,\Gamma(2+s),\\
 C_s\B(1+\nu,1+\nu)
 &=\frac{4^{1+s}s(1+s)\Gamma(1+\nu)}{\sqrt\pi\,\Gamma(1-s)}\cdot\frac{\Gamma(1+\nu)^2}{\Gamma(2+2\nu)}
 \by{duplication}=\frac{s(1+s)\Gamma(1+\nu)^2}{\Gamma(1-s)\Gamma(2+s)}\\
 &\by{reflection}=\sin(\pi s)\frac{\Gamma(1+\nu)^2}{\pi}.
\end{align*}
The first line holds because $1+2\nu=2+2s$ and $3/2+\nu=2+s$.
The second starts from the value of $C_s=C_{1,s}$ in~\eqref{eq:kernel}, where $\Gamma(1/2+1+s)=\Gamma(1+\nu)$, and from $\B(1+\nu,1+\nu)=\Gamma(1+\nu)^2/\Gamma(2+2\nu)$.

By~\eqref{eq:charge} and this value, the left side of~\eqref{eq:many} is at most $\sin(\pi s)\,\Gamma(1+\nu)^2/\pi$ times the sum over $i$ and $I$ of the integrals $\int_Iu_i^2V_I\dif x$.
By Lemma~\ref{lem:hardy}, applied to each $u_i$, this bound is at most $\sin(\pi s)\sum_i\Q_s(u_i)$.
The resulting inequality is~\eqref{eq:many} on the line.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. All dimensions.} For a unit vector $\theta$ and $z\in\theta^\perp$, the slice of a function $f$ on $\R^n$ is the function $t\mapsto f(z+t\theta)$ on the line.

In higher dimensions write the left side of~\eqref{eq:many} as
$\Q_s(\sum_i u_i)-\sum_i\Q_s(u_i)$, in which every term is the energy of one function, and such an energy is computed from the slices of the function.
By Step~5 of the proof of Theorem~\ref{thm:gradient}, the slicing identity~\eqref{eq:slicing} holds for every $f\in L^2(\R^n)$, with both sides possibly infinite.

Let $f\in H^{1+s}(\R^n)$. For each direction $\theta$ the slices of $f$
belong to $H^{1+s}(\R)$ on almost every line.
Their energies are finite on almost every line, because $|\theta\cdot\xi|\le|\xi|$ and the right side of~\eqref{eq:slicing} is therefore at most $\Q_s(f)$.
The slices are square integrable on almost every line by Fubini's theorem.
The statement on the slices applies to each $u_i$ and to $\sum_iu_i$.

By Fubini's theorem, on almost every line the slices of the $u_i$ are nonnegative and their products vanish almost everywhere.
So these slices are disjoint pieces on the line.

Apply the interaction bound~\eqref{eq:many} on the line to the slices and integrate over $z\in\theta^\perp$.
By~\eqref{eq:slicing} each integrated energy is the integral with $|\xi\cdot\theta|^q$ in place of $|\xi|^q$, and these integrals are finite.
Then take the expectation over uniform $\theta$, with $\E|\xi\cdot\theta|^q=|\xi|^q\E|\theta_1|^q$.
So every energy gains the same factor $\E|\theta_1|^q$, and dividing by it gives~\eqref{eq:many} on $\R^n$.
\end{proof}

This proof also holds on a larger range than $s<1/2$, namely $0<s<1$, the common range of Lemma~\ref{lem:kernel} and of the first proof of Lemma~\ref{lem:hardy}.
We state Lemma~\ref{lem:hardy} and Theorem~\ref{thm:pieces} for $0<s<1/2$, the range of Theorem~\ref{thm:main}. The restriction $s<1/2$ in Theorem~\ref{thm:main} comes from Step~1 of its proof below, where $f_+$ and $f_-$ are shown to belong to $H^{1+s}$.
In this range Theorem~\ref{thm:pieces} is used below, and its constant is shown to be sharp in Section~\ref{sec:sharp}.

It follows that the constant $\Gamma(1+\nu)^2/\pi$ of Lemma~\ref{lem:hardy} is sharp as well.
With a larger constant in~\eqref{eq:endpoints} the proof above would give~\eqref{eq:many} on the line with a constant smaller than $\sin(\pi s)$.

\subsection{Proof of the bounds for the modulus and the positive part}
Let $0<s<1/2$ and $\sigma=\sin(\pi s)$.
For two disjoint pieces $u,v\in H^{1+s}(\R^n)$, apply
Theorem~\ref{thm:pieces} to $u,\lambda v$ and divide by $2\lambda$.
The upper bound on $\Q_s(u,v)$ becomes
$\sigma(\Q_s(u)/\lambda+\lambda\Q_s(v))/2$ for $\lambda>0$.

Taking the infimum over $\lambda$ gives the pair inequality
\begin{equation}\label{eq:pair}
 0\le\Q_s(u,v)\le \sigma\sqrt{\Q_s(u)\Q_s(v)}.
\end{equation}
The lower bound is Lemma~\ref{lem:kernel}.

\begin{proof}[Proof of the bounds in Theorem~\ref{thm:main}]
\emph{Step 1. Membership on the line.} For $f\in\smooth(\R)$ the derivative of $f_+$ is
$g\ind_{\{f>0\}}$, where $g=f'$. To see that $(f_+)'\in H^s$,
use the double integral in~\eqref{eq:space}.
The function $f_+$ is Lipschitz with compact support, so it belongs to $H^1(\R)$.
By Step~4 of the proof of Theorem~\ref{thm:gradient} the last equality in~\eqref{eq:space} holds for every function in $H^1(\R)$, with infinite values allowed. For $f_+$ it reads
\[
 \frac{c_s}{2}\iint\frac{|(f_+)'(x)-(f_+)'(y)|^2}{|x-y|^p}\dif x\dif y=d_s\,\Q_s(f_+) .
\]

Split the double integral for $(f_+)'$ according to the positions of $x$ and $y$.
Where both points lie in the positive set $\{f>0\}$, the integrand is that of the double integral for $g$.
Where neither does, it vanishes.
So the part with both points in the positive set is at most the double integral for $g$,
\[
 \iint_{\{f>0\}\times\{f>0\}}\frac{|g(x)-g(y)|^2}{|x-y|^p}\dif x\dif y
 \le\iint\frac{|g(x)-g(y)|^2}{|x-y|^p}\dif x\dif y
 \by{\eqref{eq:space}}=\frac{2d_s}{c_s}\,\Q_s(f)<\infty .
\]

Let $x$ lie in a component $I=(a,b)$ of the positive set and $y$ outside the set.
Then $y\le a$ or $y\ge b$, and the integrand is $|g(x)|^2|x-y|^{-p}$ with $p=1+2s$.
Since $p-1=2s$, the integral of $|x-y|^{-p}$ over these $y$ is at most
\[
 \int_{\R\setminus I}\frac{\dif y}{|x-y|^{p}}
 \by{integration}=\frac{(x-a)^{-2s}+(b-x)^{-2s}}{2s} .
\]

Each pair with $x$ in the positive set and $y$ outside the set occurs in both orientations.
The pairs $(x,y)$ with exactly one point in the positive set therefore contribute at most $1/s$ times
\[
 \sum_{I=(a,b)}\int_I |g(x)|^2
            \big[(x-a)^{-2s}+(b-x)^{-2s}\big]\dif x
 \by{Rolle}\le \frac{2\|f''\|_\infty^2}{1-2s}\sum_I |I|^{3-2s}.
\]
Each component $I$ is a bounded interval whose ends are zeros of $f$.
So $g$ vanishes somewhere in each component $I$ by Rolle's theorem,
and $|g|\le |I|\|f''\|_\infty$ on $I$.
The integral of the bracket over $I$ is $2|I|^{1-2s}/(1-2s)$, which is finite because $2s<1$.

The intervals have finite
total length: they are disjoint and lie in a bounded interval that contains the support of $f$.
Since $3-2s>1$, the sum of the powers $|I|^{3-2s}$ is at most the power $3-2s$ of the total length.
So the double integral for $(f_+)'$ is finite, and $f_+\in H^{1+s}(\R)$. The same argument works for $f_-$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. The two bounds on the line.} The pair inequality~\eqref{eq:pair} for $f_+$ and $f_-$ gives
\[
 2\Q_s(f_+,f_-)\by{\eqref{eq:pair}}\le 2\sigma\,\Q_s(f_+)^{1/2}\Q_s(f_-)^{1/2}
 \by{AM--GM}\le\sigma\bigl(\Q_s(f_+)+\Q_s(f_-)\bigr).
\]
Thus
\begin{align*}
 \Q_s(f)&\by{expansion}=\Q_s(f_+)+\Q_s(f_-)-2\Q_s(f_+,f_-)
          \by{AM--GM}\ge(1-\sigma)\bigl(\Q_s(f_+)+\Q_s(f_-)\bigr),\\
 \Q_s(|f|)&\by{expansion}=\Q_s(f_+)+\Q_s(f_-)+2\Q_s(f_+,f_-)
          \by{AM--GM}\le(1+\sigma)\bigl(\Q_s(f_+)+\Q_s(f_-)\bigr),\\
 \Q_s(f)&\by{\eqref{eq:pair}}\ge \Q_s(f_+)+\Q_s(f_-)-2\sigma\,\Q_s(f_+)^{1/2}\Q_s(f_-)^{1/2}\\
        &\by{square}= \bigl(\Q_s(f_-)^{1/2}-\sigma\,\Q_s(f_+)^{1/2}\bigr)^2+(1-\sigma^2)\Q_s(f_+) .
\end{align*}
Since $1-\sigma>0$, the first two inequalities give the bound for $|f|$ on the line.
The last gives the one for $f_+$, because the square is nonnegative. So
\begin{align*}
 \Q_s(|f|)&\le(1+\sigma)\bigl(\Q_s(f_+)+\Q_s(f_-)\bigr)\le\frac{1+\sigma}{1-\sigma}\,\Q_s(f),\\
 \Q_s(f_+)&\le\frac{1}{1-\sigma^2}\,\Q_s(f).
\end{align*}

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. All dimensions.} For $f\in\smooth(\R^n)$ integrate
the bounds for $|f|$ and $f_+$ over lines and directions.
The slices of $f$ belong to $\smooth(\R)$, and the slices of $|f|$ and $f_+$ are the modulus and the positive part of the slices of $f$.
Use the slicing identity~\eqref{eq:slicing} for $f$, $|f|$ and $f_+$, and then the expectation over directions.
The slicing identity allows $\Q_s(|f|)$ and $\Q_s(f_+)$ to take
infinite~values.

Finally approximate $f$ in $H^{1+s}$ by functions $f_k\in\smooth(\R^n)$, as in Step~5 of the proof of Theorem~\ref{thm:gradient}. The modulus and the positive part are contractions in $L^2$, so $|f_k|\to|f|$ and $(f_k)_+\to f_+$ in $L^2$.

The energy $\Q_s$ is lower semicontinuous in $L^2$, because for each $R$ the integral of $|\xi|^{2+2s}|\widehat u(\xi)|^2$ over $|\xi|\le R$ is a continuous function of $u\in L^2$, and it increases to $\Q_s(u)$ as $R\to\infty$.
Since $\Q_s(f_k)\to\Q_s(f)$, the bounds~\eqref{eq:main} for the $f_k$ give
\begin{align*}
 \Q_s(|f|)&\by{semicontinuity}\le\liminf_{k\to\infty}\Q_s(|f_k|)
 \by{\eqref{eq:main}}\le\frac{1+\sigma}{1-\sigma}\lim_{k\to\infty}\Q_s(f_k)=\frac{1+\sigma}{1-\sigma}\,\Q_s(f),\\
 \Q_s(f_+)&\by{semicontinuity}\le\liminf_{k\to\infty}\Q_s((f_k)_+)
 \by{\eqref{eq:main}}\le\frac{1}{1-\sigma^2}\lim_{k\to\infty}\Q_s(f_k)=\frac{1}{1-\sigma^2}\,\Q_s(f). \qedhere
\end{align*}
\end{proof}

Steps~1 and~3 of the proof above are similar to steps of earlier proofs of boundedness of the modulus.
Bourdaud~\cite[pp.~35--36]{B92} outlines one and refers to~\cite{BM91} and~\cite{BK} for the details.
Hientzsch, Scandone and Wegner~\cite[Section~3.1]{HSW} give one for complex functions and say that it
proceeds as in the first of these two articles.

Both earlier proofs reduce to the line, as Step~3 does.
Hientzsch, Scandone and Wegner use a slicing result~\cite[Proposition~3.1]{HSW} as a substitute
for the Fubini result that is used in~\cite[Lemme~3]{BM91}.
Step~3 uses the slicing identity~\eqref{eq:slicing} in place of the Fubini result.

On the line both earlier proofs apply a Hardy inequality to the derivative on each interval between zeros.
Hientzsch, Scandone and Wegner~\cite[proof of Proposition~3.3, pp.~28--29]{HSW} first divide the pairs of points
by the sign of the function at each point; the Hardy inequality then bounds the pairs that join the positive and the negative set.

Step~1 divides the pairs in a similar way.
It shows only that the integral over the pairs leaving the positive set is finite, and Rolle's theorem suffices for that.

The constants come from Theorem~\ref{thm:pieces}, which takes the place of the Hardy inequality for the derivative.
The Hardy inequality in the proof of that theorem, Lemma~\ref{lem:hardy}, is for the function itself
on the components of its positive set.

\subsection{Corollaries for convex functions and for complex and Hilbert-space values}\label{sec:corollaries}

\begin{corollary}\label{cor:convex}
Let $0<s<1/2$, $\sigma=\sin(\pi s)$. For real $f\in H^{1+s}(\R^n)$, every convex
$1$-Lipschitz $\phi\colon\R\to\R$ with $\phi(0)=0$ satisfies
\[
 \Q_s(\phi(f))\le\frac{1+\sigma}{1-\sigma}\Q_s(f).
\]
\end{corollary}

Bourdaud and Meyer~\cite[Th\'eor\`eme~4(ii)]{BM} give boundedness in the
homogeneous Besov scale for a class of functions that contains the primitives of the functions of bounded variation on the line, and with them the functions $\phi$ of Corollary~\ref{cor:convex}.
Each $\phi$ of the corollary is the primitive of its right derivative, which is bounded and nondecreasing and so has bounded variation.

The proof below represents $\phi$ by translated moduli, as in the outline
of Bourdaud~\cite[p.~35]{B92}; here these are the functions $z\mapsto|z-t|-|t|$ with $t$ real.

\begin{proof}
\emph{Step 1. A representation by translated moduli.} Let $\phi'(-\infty)$ and $\phi'(+\infty)$ be the limits of the right derivative of $\phi$ at $-\infty$ and $+\infty$.
The measure $\mu=\phi''/2$ in distributions has mass $(\phi'(+\infty)-\phi'(-\infty))/2$.
With $m_\phi=(\phi'(-\infty)+\phi'(+\infty))/2$,
\[
 \phi(z)=m_\phi z+\int_{\R}(|z-t|-|t|)\dif\mu(t),\qquad
 |m_\phi|+\mu(\R)=\max\bigl(|\phi'(-\infty)|,|\phi'(+\infty)|\bigr)\le1 .
\]

In the first identity the integrand is at most $|z|$ in absolute value. So the right side is finite, and it vanishes at $z=0$.
Its right derivative at $z$ is $m_\phi+\mu((-\infty,z])-\mu((z,\infty))$, by dominated convergence with difference quotients bounded by one.
Since $m_\phi-\mu(\R)=\phi'(-\infty)$, this equals $\phi'(-\infty)+2\mu((-\infty,z])$, the right derivative of $\phi$ at $z$.

Both sides of the first identity are Lipschitz, have the same right derivative and vanish at zero. So they are equal.

For the second identity, $|m_\phi|+\mu(\R)$ equals $\phi'(+\infty)$ when $\phi'(-\infty)+\phi'(+\infty)\ge0$, and otherwise it equals~$-\phi'(-\infty)$.
Since $\phi'(-\infty)\le\phi'(+\infty)$, this is the larger of the two absolute values.
It is at most one because $\phi$ is $1$-Lipschitz.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. One translated modulus on the line.} We next prove the corollary for the translated moduli $\phi(z)=|z-t|-|t|$ with $t$ real, first for $f\in\smooth(\R)$.
We use a dilated cutoff, similar to the fixed cutoff of Musina and Nazarov~\cite[Lemma~1]{MN}.

Take $\eta\in\smooth(\R)$ nonnegative and
equal to one near zero, and subtract $|t|\eta(\cdot/R)$ from
${|f-t\eta(\cdot/R)|}$. Once $\eta(\cdot/R)=1$ on the support of $f$,
\[
 |f-t\eta(\cdot/R)|-|t|\,\eta(\cdot/R)=|f-t|-|t|\qquad\text{on the line.}
\]
On the support of $f$ the two sides agree because $\eta(\cdot/R)=1$ there.
Off the support $f=0$, and both sides vanish, the left side because $\eta\ge0$.

By the change of variable $\xi\mapsto\xi/R$ in the Fourier integral, $\Q_s(\eta(\cdot/R))=R^{1-q}\Q_s(\eta)$, which tends to zero as $R\to\infty$.
In $\R^n$ the power is $R^{n-q}$, which does not tend to zero for $n\ge3$; this is why the argument starts on the line.

Write $[f]_s=\Q_s(f)^{1/2}$, $\Lambda=\sqrt{(1+\sigma)/(1-\sigma)}$
and $\eta_R=\eta(\cdot/R)$. For large $R$,
\begin{align*}
 [\,|f-t|-|t|\,]_s&\by{triangle, \eqref{eq:main}}\le \Lambda [f-t\eta_R]_s+|t|[\eta_R]_s\\
 &\by{triangle}\le \Lambda [f]_s+(1+\Lambda)|t|[\eta_R]_s.
\end{align*}
Let $R\to\infty$. This limit gives $[\,|f-t|-|t|\,]_s\le\Lambda[f]_s$ on the line.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. All dimensions.} Integrate the squared bound over lines and use
density as in the proof of Theorem~\ref{thm:main}.
The density step applies because the map $z\mapsto|z-t|-|t|$ is $1$-Lipschitz and vanishes at zero, so it is a contraction in $L^2$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. Approximation by finite sums.} For a general $\phi$, divide $[-k,k]$ into intervals of length
at most $1/k$ and concentrate the mass that $\mu$ gives to each at its midpoint.
Let $\mu_k$ be the resulting finite sum of point masses, and put
$\phi_k(z)=m_\phi z+\int_{\R}(|z-t|-|t|)\dif\mu_k(t)$.

The integrand is $2$-Lipschitz in $t$ and bounded by $|z|$.
So moving the mass of an interval to its midpoint changes the integral by at most $1/k$ times that mass.
The part of $\mu$ outside $[-k,k]$, which $\mu_k$ leaves out, contributes at most $|z|\,\mu(\R\setminus[-k,k])$.

Hence $\phi_k\to\phi$ pointwise as $k\to\infty$.
Also $|\phi_k(z)-\phi(z)|\le2|z|$, since $\mu_k(\R)\le\mu(\R)\le1$.
So $\phi_k(f)\to\phi(f)$ in $L^2$ by dominated convergence: the squared difference is at most $4f^2$, which is~integrable.

Let $t_j$ be the midpoints. Then $\phi_k(f)=m_\phi f+\sum_j\mu_k(\{t_j\})\bigl(|f-t_j|-|t_j|\bigr)$, a finite sum, and $\sum_j\mu_k(\{t_j\})=\mu([-k,k])$.
By the triangle inequality and the bound for translated moduli,
\begin{align*}
 [\phi_k(f)]_s&\by{triangle}\le|m_\phi|[f]_s+\sum_j\mu_k(\{t_j\})\,[\,|f-t_j|-|t_j|\,]_s\\
 &\by{Step 3}\le\bigl(|m_\phi|+\Lambda\mu([-k,k])\bigr)[f]_s\by{$\Lambda\ge1$}\le \Lambda [f]_s.
\end{align*}
The last inequality holds because $|m_\phi|+\Lambda\mu([-k,k])\le\Lambda\bigl(|m_\phi|+\mu(\R)\bigr)\le\Lambda$, by the second identity of Step~1.
Pass to the limit by lower semicontinuity.
Without the last inequality the same limit gives
$\Q_s(\phi(f))\le(|m_\phi|+\Lambda\mu(\R))^2\,\Q_s(f)$, a smaller factor when $m_\phi\ne0$.
\end{proof}

\begin{corollary}\label{cor:vector}
Let $0<s<1/2$ and $\sigma=\sin(\pi s)$, let $u_1,\ldots,u_m\in H^{1+s}(\R^n)$ be disjoint pieces, and let
$v_1,\ldots,v_m$ be unit vectors in a real or complex Hilbert space $H$.
Then $F=\sum_i v_i u_i$ satisfies, with $\Q_s(F)=\int_{\R^n}|\xi|^{2+2s}\|\widehat F(\xi)\|^2\dif\xi$,
\[
 \Q_s(\|F\|)\le \frac{1+\sigma}{1-\sigma}\Q_s(F).
\]
\end{corollary}

\begin{proof}
By disjointness at almost every point at most one $u_i$ is nonzero, and each $v_i$ is a unit vector.
So $\|F\|=\sum_i u_i$. Write $S=\sum_i\Q_s(u_i)$ and
$S_{\times}=\sum_{i\ne j}\Q_s(u_i,u_j)$.

The transform of $F$ is $\sum_iv_i\widehat u_i$, so $\|\widehat F\|^2=\sum_{i,j}\la v_i,v_j\ra\,\widehat u_i\,\overline{\widehat u_j}$.
The functions $u_i$ and $u_j$ are real, so the imaginary part of $\widehat u_i\,\overline{\widehat u_j}$ is odd in $\xi$.
Hence the integral of $|\xi|^{2+2s}\,\widehat u_i\,\overline{\widehat u_j}$ is real for $i\ne j$, and it equals $\Q_s(u_i,u_j)$.
The pairs $(i,j)$ and $(j,i)$ carry conjugate coefficients, so only the real parts of the coefficients remain.

The interactions are nonnegative by the pair inequality~\eqref{eq:pair}. Since
$\operatorname{Re}\la v_i,v_j\ra\ge-1$ for unit vectors, we have
\begin{align*}
 \Q_s(F)&\by{expansion}=S+\sum_{i\ne j}
       \operatorname{Re}\la v_i,v_j\ra\,\Q_s(u_i,u_j)\\
 &\by{\eqref{eq:pair}}\ge S-S_{\times}\by{\eqref{eq:many}}\ge(1-\sigma)S,\\
 \Q_s(\|F\|)&\by{expansion}=S+S_{\times}\by{\eqref{eq:many}}\le(1+\sigma)S.
\end{align*}
The two chains give $\Q_s(\|F\|)\le(1+\sigma)S\le\frac{1+\sigma}{1-\sigma}\Q_s(F)$.
\end{proof}

For instance, let $F$ be continuous with finitely many components of
$\{F\ne0\}$ and constant direction on each. Corollary~\ref{cor:vector}
applies if the restriction of $F$ to each component, extended by zero, belongs to $H^{1+s}$.
Projecting each restriction onto the direction of $F$ on
that component gives the scalar piece.

The proof of Corollary~\ref{cor:complex} below treats a complex Hilbert space as a real one, with the inner product $\operatorname{Re}\la\cdot,\cdot\ra$ and the same norm.

The energy is the same for both structures. To see this equality, write $\widehat F$ for the transform in $H$ and
$\widehat F_{\R}$ for the transform in the complexification of the real space.

Let $A(\xi)$ and $B(\xi)$ be the cosine and sine transforms of $F$, with values in $H$.
Then $\widehat F(\pm\xi)=A(\xi)\mp iB(\xi)$, and in the complexification $\widehat F_{\R}(\xi)$ has the real part $A(\xi)$ and the imaginary part~$-B(\xi)$.
Since $\|iB(\xi)\|=\|B(\xi)\|$, the parallelogram identity in $H$ gives
\begin{align*}
 \|\widehat F_{\R}(\xi)\|^2&=\|A(\xi)\|^2+\|B(\xi)\|^2
 \by{parallelogram}=\tfrac12\big(\|A(\xi)-iB(\xi)\|^2+\|A(\xi)+iB(\xi)\|^2\big)\\
 &=\tfrac12\big(\|\widehat F(\xi)\|^2+\|\widehat F(-\xi)\|^2\big).
\end{align*}
The weight $|\xi|^{2+2s}$ is even, so the two energies agree.

\begin{corollary}\label{cor:complex}
Let $n\ge1$, $0<s<1/2$ and $\sigma=\sin(\pi s)$. Let $H$ be a real Hilbert space of finite dimension $d\ge1$.
For every $F\in H^{1+s}(\R^n;H)$,
\begin{equation}\label{eq:complex}
 \Q_s(\|F\|)\le\Theta_d\,\frac{1+\sigma}{1-\sigma}\,\Q_s(F),\qquad
 \Theta_d=\frac{\pi\,\Gamma((d+1)/2)^2}{d\,\Gamma(d/2)^2}.
\end{equation}
In particular, for every complex-valued $f\in H^{1+s}(\R^n)$,
\begin{equation}\label{eq:complexmodulus}
 \Q_s(|f|)\le\frac{\pi^2}{8}\,\frac{1+\sigma}{1-\sigma}\,\Q_s(f)
 \le\frac{2}{(1-2s)^2}\,\Q_s(f).
\end{equation}
For every real or complex Hilbert space $H$ and every $F\in H^{1+s}(\R^n;H)$,
\begin{equation}\label{eq:hilbertmodulus}
 \Q_s(\|F\|)\le\frac\pi2\,\frac{1+\sigma}{1-\sigma}\,\Q_s(F).
\end{equation}
\end{corollary}

The first values are $\Theta_1=1$, $\Theta_2=\pi^2/8$ and $\Theta_3=4/3$. For $d=1$ the bound~\eqref{eq:complex}
is the first bound of Theorem~\ref{thm:main}. For every $d$,
\begin{equation}\label{eq:thetabounds}
 \frac\pi2\,\frac{d}{d+1}\le\Theta_d\le\frac\pi2 .
\end{equation}

For the modulus of a complex-valued function $f\in H^{1+s}(\R^n)$, the bound of Hientzsch, Scandone and Wegner~\cite[Theorem~1.8(i)]{HSW} gives the factor
$8(1-2s)^{-2}$ in place of $2(1-2s)^{-2}$.

The factor $8(1-2s)^{-2}$ is read from the inequality~\cite[(1.12)]{HSW} of that theorem as follows.
That inequality is written with the seminorm~\cite[(1.10)]{HSW} of Hientzsch, Scandone and Wegner, applied to gradients.
It bounds $(1-2s)^2$ times the squared seminorm of $\nabla|f|$, plus a nonnegative phase term,
by $8$ times the squared seminorm of $\nabla f$.

The squared seminorm of $\nabla f$ is a fixed multiple of $\Q_s(f)$.
For smooth compactly supported fields this identity is the formula~\cite[(1.11)]{HSW} of Hientzsch, Scandone and Wegner in the case of a gradient field,
whose projection onto gradient fields leaves it unchanged.
Plancherel's theorem gives the same multiple for every $f\in H^1(\R^n)$, with both sides possibly infinite.
Dropping the phase term and dividing by the multiple and by $(1-2s)^2$ gives $\Q_s(|f|)\le8(1-2s)^{-2}\Q_s(f)$.

The proof of Corollary~\ref{cor:complex} averages the scalar bound over real projections of $F$.
For $H=\C$ the average is the formula
\[
 |z|=\frac14\int_0^{2\pi}\big|\operatorname{Re}z\,\cos r+\operatorname{Im}z\,\sin r\big|\dif r\qquad(z\in\C).
\]
Hientzsch, Scandone and Wegner~\cite[(3.4)]{HSW} use the derivative of this formula to reduce another
bound of theirs for the modulus of a complex function, which has an unspecified constant~\cite[Proposition~3.3]{HSW},
to real functions.

\begin{proof}
Write $[u]_s=\Q_s(u)^{1/2}$ and $\Lambda=\sqrt{(1+\sigma)/(1-\sigma)}$, as in the proof of Corollary~\ref{cor:convex}.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 1. The norm as an average.} Let $H=\R^d$ and let $\theta$ be uniformly distributed on the unit
sphere of $H$. By rotation invariance, for every $v\in H$,
\[
 \E|\la v,\theta\ra|=\|v\|\,\E|\theta_1|,\qquad \E\la v,\theta\ra^2=\frac{\|v\|^2}{d} .
\]

To compute $\E|\theta_1|$, let $Z$ be a standard Gaussian vector in $\R^d$. Its length and its direction are
independent, and the direction is uniform. Hence $\E|Z_1|=\E\|Z\|\,\E|\theta_1|$.
Here $\E|Z_1|=\sqrt{2/\pi}$, and $\E\|Z\|=\sqrt2\,\Gamma((d+1)/2)/\Gamma(d/2)$ because $\|Z\|^2/2$ has the gamma law with shape $d/2$. So
\[
 \sqrt{\frac2\pi}=\frac{\sqrt2\,\Gamma((d+1)/2)}{\Gamma(d/2)}\,\E|\theta_1|,
 \qquad\text{so}\qquad \frac1{d\,(\E|\theta_1|)^2}=\Theta_d .
\]

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. Real projections.} For a vector $\theta\in H$ put $F_\theta=\la F,\theta\ra$, a real function in $L^2(\R^n)$.
By Step~1, when $\theta$ is uniform on the unit sphere,
\[
 \|F(x)\|=\frac{\E|F_\theta(x)|}{\E|\theta_1|}\qquad\text{at every point }x .
\]

The transform of $F_\theta$ is $\la\widehat F,\theta\ra$, and $|\la\widehat F(\xi),\theta\ra|\le\|\theta\|\|\widehat F(\xi)\|$.
So $[F_\theta]_s\le\|\theta\|[F]_s$, and each $F_\theta$ belongs to $H^{1+s}(\R^n)$.

Since $F_\theta$ is linear in $\theta$, the triangle inequality gives
$\big|[F_\theta]_s-[F_{\theta'}]_s\big|\le\|\theta-\theta'\|[F]_s$.
In particular $[F_\theta]_s$ is a continuous function of $\theta$.

The second formula of Step~1, applied to the real and imaginary parts of $\widehat F(\xi)$, gives
$\E|\widehat{F_\theta}(\xi)|^2=\|\widehat F(\xi)\|^2/d$. By Tonelli's theorem,
\[
 \E\,\Q_s(F_\theta)=\frac1d\,\Q_s(F).
\]

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. Duality.} Let $w\in L^2(\R^n)$ have a bounded transform with compact support, and let
\[
 \int_{\R^n}|\xi|^{-2-2s}|\widehat w(\xi)|^2\dif\xi\le1 .
\]
For $u\in L^2(\R^n)$, Plancherel's theorem and the Cauchy--Schwarz inequality give
\[
 \Big|\int_{\R^n}u\,\overline w\dif x\Big|
 =\Big|\int_{\R^n}\widehat u(\xi)\overline{\widehat w(\xi)}\dif\xi\Big|\le[u]_s ,
\]
where $[u]_s$ may be infinite.

The supremum of the left side over all such $w$ equals $[u]_s$. For $u\ne0$ and $R$ large take $\widehat w$ proportional to
$|\xi|^{2+2s}\widehat u$ on the set where $|\xi|\le R$ and $|\widehat u|\le R$, and zero elsewhere.
Choose the factor so that the weighted integral of $|\widehat w|^2$ above equals one.

The left side is then the square root of the integral of $|\xi|^{2+2s}|\widehat u|^2$ over the set where $|\xi|\le R$ and $|\widehat u|\le R$.
It increases to $[u]_s$ as $R\to\infty$, by monotone convergence.

By the first formula of Step~2 and Fubini's theorem,
\[
 \int_{\R^n}\|F\|\,\overline w\dif x
 =\frac1{\E|\theta_1|}\,\E\int_{\R^n}|F_\theta|\,\overline w\dif x .
\]
Fubini's theorem applies because $|F_\theta(x)|\le\|F(x)\|$ and $\|F\|\,|w|$ is integrable.

By Theorem~\ref{thm:main} each $|F_\theta|$ belongs to $H^{1+s}(\R^n)$, with $[|F_\theta|]_s\le\Lambda[F_\theta]_s$.
With $u=|F_\theta|$, the bound for $\int_{\R^n}u\,\overline w\dif x$ above then gives, for the inner integral on the right,
\[
 \Big|\int_{\R^n}|F_\theta|\,\overline w\dif x\Big|\le[|F_\theta|]_s\by{\eqref{eq:main}}\le\Lambda[F_\theta]_s .
\]
Under the expectation this bound gives
\begin{align*}
 \Big|\int_{\R^n}\|F\|\,\overline w\dif x\Big|
 &\le\frac{\Lambda}{\E|\theta_1|}\,\E[F_\theta]_s
 \by{Cauchy--Schwarz}\le\frac{\Lambda}{\E|\theta_1|}\big(\E\,\Q_s(F_\theta)\big)^{1/2}\\
 &\by{Step 2}=\frac{\Lambda}{\E|\theta_1|\sqrt d}\,[F]_s .
\end{align*}

The supremum of the left side over $w$ equals $[u]_s$ with $u=\|F\|$, as shown above. So
\[
 [\|F\|]_s\le\frac{\Lambda}{\E|\theta_1|\sqrt d}\,[F]_s\by{Step 1}=\Lambda\,\Theta_d^{1/2}[F]_s .
\]
Squaring gives~\eqref{eq:complex}.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. Complex functions.} A complex-valued function is a function with values in $\R^2$, with the same energy,
and $\Theta_2=\pi^2/8$. The bound~\eqref{eq:complex} for values in $\R^2$ is the first inequality of~\eqref{eq:complexmodulus}.
The second follows from the inequality~\eqref{eq:growth} for $(1+\sigma)/(1-\sigma)$, which Section~\ref{sec:threehalves} below proves from $\tan y\ge y$,
\[
 \frac{\pi^2}{8}\,\frac{1+\sigma}{1-\sigma}\by{\eqref{eq:growth}}\le\frac{\pi^2}{8}\cdot\frac{16}{\pi^2(1-2s)^2}=\frac{2}{(1-2s)^2} .
\]

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 5. The bounds for $\Theta_d$.} The logarithm of the gamma function is convex. Hence
\[
 \Gamma\Big(\frac{d+1}2\Big)^2\le\Gamma\Big(\frac d2\Big)\Gamma\Big(\frac d2+1\Big)=\frac d2\,\Gamma\Big(\frac d2\Big)^2,
\]
and $\Theta_d\le\pi/2$.

The definition of $\Theta_d$ gives $\Theta_d\Theta_{d+1}=\pi^2d/(4(d+1))$. With $\Theta_{d+1}\le\pi/2$ this identity gives the
lower bound in~\eqref{eq:thetabounds}.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 6. Every Hilbert space.} By~\eqref{eq:complex} and Step~5, the bound~\eqref{eq:hilbertmodulus} holds when $H$ is real of
finite dimension $d\ge1$,
\[
 \Q_s(\|F\|)\by{\eqref{eq:complex}}\le\Theta_d\,\Lambda^2\,\Q_s(F)\by{Step 5}\le\frac\pi2\,\Lambda^2\,\Q_s(F) .
\]
For $H=\{0\}$ both sides vanish. A complex space of finite dimension is a real space of twice the dimension, with the same energy.

For a general $H$, the function $F$ is strongly measurable, as is every element of $L^2(\R^n;H)$.
So it takes almost all its values in a closed separable subspace.

Take finite-dimensional subspaces that increase, with union dense in this subspace, and let $F^{(k)}(x)$ be the
orthogonal projection of $F(x)$ onto the $k$th of them.
Then $\|F^{(k)}(x)\|$ increases to $\|F(x)\|$ for almost every $x$.
So $\|F^{(k)}\|\to\|F\|$ in $L^2(\R^n)$ by dominated convergence, with the dominating function $\|F\|^2$.

An orthogonal projection commutes with the Fourier transform. So $\|\widehat{F^{(k)}}(\xi)\|\le\|\widehat F(\xi)\|$ and
$\Q_s(F^{(k)})\le\Q_s(F)$.

The energy $\Q_s$ is lower semicontinuous under convergence in $L^2$, as in Step~3 of the proof of Theorem~\ref{thm:main}.
Therefore
\[
 \Q_s(\|F\|)\le\liminf_{k\to\infty}\Q_s(\|F^{(k)}\|)\le\frac\pi2\,\Lambda^2\,\Q_s(F). \qedhere
\]
\end{proof}

\section{One change of sign: the constants and their sharpness}\label{sec:powers}

Sections~\ref{sec:weighted} and~\ref{sec:inversion} give a second proof of the bounds~\eqref{eq:main} for functions on the line with at most two changes of sign, and for functions on $\R^n$ whose two signs are separated by a hyperplane or a sphere.
In place of Theorems~\ref{thm:gradient} and~\ref{thm:pieces} this proof uses weighted norm inequalities for the Hilbert transform and the Riesz projection.

Section~\ref{sec:sharp} proves that the constants of Theorems~\ref{thm:main}, \ref{thm:pieces} and~\ref{thm:gradient} are best possible.
The tests are built from $u_\beta(x)=x_+^\beta e^{-x}$ and its reflection $v_\beta(x)=u_\beta(-x)$, with $\beta$ decreasing to $\nu=1/2+s$.
The two functions have equal energies.
The test for the modulus is $u_\beta-v_\beta$, and the test for the positive part is $u_\beta-\sigma v_\beta$.

\subsection{Weighted norms of the Hilbert transform and the Riesz projection}\label{sec:weighted}
Let $0<s<1/2$ and $\sigma=\sin(\pi s)$. Suppose $f\in H^{1+s}(\R)$
is real with $f\le0$ on the left of zero and $f\ge0$ on the right; we call this the ordered case.
This subsection proves the two bounds of~\eqref{eq:main} in the ordered case.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 1. The energies as weighted norms.} In the ordered case $f(0)=0$, so $|f|$ and $f_+$ belong to $H^1(\R)$, and their derivatives are $f'$ times the spatial multipliers
$\sgn(x)$ and $\ind_{\{x>0\}}$. With $\HH$ the Hilbert
transform in the frequency variable, given by convolution with
$\operatorname{pv}1/(\pi\xi)$, the two multipliers become
$-i\HH$ and the Riesz projection $(1-i\HH)/2$.
The two operators arise because the Fourier transform in $\xi$ takes $\widehat{f'}$
to $f'(-\,\cdot)$ and the symbol of $\HH$ is $-i\sgn$.
The identities for the two multipliers hold in $L^2(\R)$ with Lebesgue measure, which we call ordinary $L^2$.

Write $\|\cdot\|$ for the
norm in $L^2(\R,|\xi|^{2s}\dif\xi)$, so $\Q_s(f)=\|\widehat{f'}\|^2$.
The Hilbert transform is bounded in this norm (Step~2 below).
The continuous extension of the Hilbert transform from the smooth compactly supported functions to the weighted space is the weighted extension of $\HH$.

The weighted extension of $\HH$ agrees with the ordinary one on the
intersection, by approximation with smooth compactly supported
functions in the sum of the two norms.

The transform $\widehat{f'}$ lies in both spaces, because $f\in H^1(\R)$ and $\Q_s(f)$ is finite. Hence
\[
 \Q_s(|f|)=\|\HH\widehat{f'}\|^2,\qquad
 \Q_s(f_+)=\bigl\|\tfrac12(1-i\HH)\widehat{f'}\bigr\|^2 .
\]
So the two bounds of~\eqref{eq:main} in the ordered case follow from the weighted norms of $\HH$ and of~$(1-i\HH)/2$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. The weighted norm of the Hilbert transform.} Let $F$ be real, smooth and compactly supported.
Then $\HH F$ is bounded and $O(1/|\xi|)$ at infinity, so $\|\HH F\|$ is finite, because $2s<1$.

For such $F$ the identity of
Carro, Naibo and Soria-Carro~\cite[Theorem~4.1]{CNSC} with weight exponent
$2s$ and Cauchy--Schwarz give
\[
 \begin{aligned}
 \|\HH F\|^2-\|F\|^2
 &\by{\cite[Thm.~4.1]{CNSC}}=2\tan(\pi s)\int F(\xi)\HH F(\xi)\sgn(\xi)|\xi|^{2s}\dif\xi\\
 &\by{Cauchy--Schwarz}\le 2\tan(\pi s)\|F\|\|\HH F\|.
 \end{aligned}
\]
For $F\ne0$ put $X=\|\HH F\|/\|F\|$ and divide by $\|F\|^2$ to get $X^2-2\tan(\pi s)X-1\le0$. Solving the quadratic gives, for real $F$,
\[
 \|\HH F\|\by{larger root}\le\bigl(\tan(\pi s)+\sqrt{\tan^2(\pi s)+1}\,\bigr)\|F\|
 =(\sec(\pi s)+\tan(\pi s))\|F\| .
\]
Applied separately to the real
and imaginary parts of a smooth compactly supported complex function, this bound gives the factor
$\sec(\pi s)+\tan(\pi s)=\sqrt{(1+\sigma)/(1-\sigma)}$ in norm.
The two expressions agree because $\sec(\pi s)+\tan(\pi s)=(1+\sigma)/\cos(\pi s)$ and $\cos^2(\pi s)=(1+\sigma)(1-\sigma)$.

Smooth compactly supported functions are dense in the weighted space, so the weighted extension of $\HH$ exists and has the same bound.
With $\Q_s(|f|)=\|\HH\widehat{f'}\|^2$, the square of the factor $\sqrt{(1+\sigma)/(1-\sigma)}$ gives the bound for $|f|$ in~\eqref{eq:main} in the ordered case.

The bound $\|\HH F\|\le(\sec(\pi s)+\tan(\pi s))\|F\|$ for real $F$ is the case of~\cite[Theorem~3.3, (3.8)]{CNSC} in which the conformal map of that theorem is the map~\cite[(4.1)]{CNSC} with exponent $1-2s$.
The weight of that theorem is the real part of the reciprocal of the derivative of its conformal map.

For real $\xi\ne0$ the derivative of the map with exponent $1-2s$ is $(1-2s)|\xi|^{-2s}e^{\pm i\pi s}$, with one sign on each half-line, so the weight is $\cos(\pi s)|\xi|^{2s}/(1-2s)$, a multiple of $|\xi|^{2s}$.
The proof given there takes the same Cauchy--Schwarz step, with a parameter and an infimum in place of the~quadratic.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. The weighted norm of the Riesz projection.} The bound for $f_+$ is transferred from the unit circle, whose points we write $e^{i\theta}$ with $-\pi<\theta<\pi$.
Kalton and Le Merdy~\cite[(2.2)--(2.3)]{KLM} give the Riesz projection
norm $\sec(\pi s)$ on the circle with density $\lvert\tan(\theta/2)\rvert^{2s}$,
and refer to Krupnik and Verbitsky~\cite{KV84} for the upper bound.

To transfer the projection norm to the line, set $\xi=\tan(\theta/2)$.
The map
\[
 F\longmapsto \frac1{\sqrt\pi(1-i\xi)}
      F\left(\frac{1+i\xi}{1-i\xi}\right)
\]
is unitary from the weighted circle with normalized arc length to the
weighted line, because $\dif\theta/(2\pi)=\dif\xi/(\pi(1+\xi^2))$, $|1-i\xi|^2=1+\xi^2$ and $(1+i\xi)/(1-i\xi)=e^{i\theta}$.

The image of the $k$th Fourier mode is
$(1+i\xi)^k/(\sqrt\pi(1-i\xi)^{k+1})$. Its pole lies in
the lower half-plane for $k\ge0$ and in the upper half-plane for $k<0$.

Each image is bounded and $O(1/|\xi|)$ at infinity.
So it lies in ordinary $L^2$ and, because $2s<1$, in the weighted space.
On each image the weighted extension of $\HH$ is the ordinary Hilbert transform, because the two agree on the intersection (Step~1).

For $k\ge0$ the image is analytic and $O(1/|\xi|)$ in the upper half-plane, so its Fourier transform in $\xi$ vanishes on the negative half-line.
On the positive half-line the symbol of $\HH$ is $-i$. Hence $\HH$ multiplies the image by $-i$.

For $k<0$ the two half-planes and the two half-lines change places, and $\HH$ multiplies the image by $i$.

So $(1+i\HH)/2$ fixes the image of each mode with $k\ge0$ and annihilates the image of each mode with $k<0$.
Thus the projection onto nonnegative modes corresponds to
$(1+i\HH)/2$, first on trigonometric polynomials and then by density.
The trigonometric polynomials are dense in the weighted space of the circle because the weight is integrable, and both operators are~bounded.

Reflection takes this line projection to $(1-i\HH)/2$.
The norm $\sec(\pi s)$ of the reflected projection gives the bound for $f_+$ in
\eqref{eq:main} in the ordered case.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. The bound for $|f|$ from the Cauchy singular integral.} The bound for $|f|$ also follows from the norm of the Cauchy singular integral operator on the unit circle with a power weight. Verbitsky and Krupnik~\cite{VK80} found this norm earlier than the bound of Carro, Naibo and Soria-Carro; see Rodman and Spitkovsky~\cite[Section~3.2.3]{RS}. For the circle projection $P_+$ onto nonnegative modes,
the Cauchy singular integral in~\cite[(3.2)]{RS} is $2P_+-\mathrm{Id}$
by its action on Fourier modes. Under the unitary map the singular integral corresponds to $i\HH$.

The weight in the circle norm is the square of
$(|e^{i\theta}-1|/|e^{i\theta}+1|)^s=\lvert\tan(\theta/2)\rvert^s$, that is, of $|e^{i\theta}-1|^s|e^{i\theta}+1|^{-s}$, so in the terms of Rodman and Spitkovsky the nodes are $1,-1$ and the exponents $s,-s$.
For opposite exponents $s,-s$, the singular integral norm equals the essential norm
\cite[Section~3.2.3, (3.9)]{RS}, namely $\cot(\pi(1-2s)/4)$.
This equals $\sec(\pi s)+\tan(\pi s)$, by $\cot y=(1+\cos2y)/\sin2y$ at $y=\pi(1-2s)/4$, where $\cos2y=\sin(\pi s)$ and $\sin2y=\cos(\pi s)$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 5. The relation between the two norms.} Each of $\|P_+\|$ and $\|2P_+-\mathrm{Id}\|$ determines the other; Rodman and
Spitkovsky~\cite[Remark after Theorem~2.1]{RS} state the relation as $\|P\|=\frac12(\|S\|+\|S\|^{-1})$ for a
projection $P$ and $S=2P-\mathrm{Id}$.

Let $\omega$ be the supremum
of $|\la u,v\ra|$ over unit vectors $u$ in the range of $P_+$ and $v$ in its kernel,
for the inner product and the norm of the weighted space of the circle. Then
\[
 \|P_+\|=(1-\omega^2)^{-1/2},\qquad
 \|2P_+-\mathrm{Id}\|=\sqrt{(1+\omega)/(1-\omega)} .
\]

The first formula is the angle criterion in Kalton and Le Merdy
\cite[Lemma~2.1]{KLM}. Every $x$ with $P_+x\ne0$ is $\alpha(u+zv)$ with unit vectors $u$ in the range of $P_+$ and $v$ in its kernel, a scalar $\alpha\ne0$ and a complex $z$.
Then $P_+x=\alpha u$ and $(2P_+-\mathrm{Id})x=\alpha(u-zv)$, so
\[
 \frac{\|P_+x\|}{\|x\|}=\frac1{\|u+zv\|},\qquad
 \frac{\|(2P_+-\mathrm{Id})x\|}{\|x\|}=\frac{\|u-zv\|}{\|u+zv\|} .
\]
The other $x\ne0$ give the ratios $0$ and $1$.

To obtain the projection norm, minimize $\|u+zv\|$ over
complex $z$. With $t=|\la u,v\ra|$ and $r=|z|$, we obtain
\begin{align*}
 \|u+zv\|^2&\by{expansion}=1+r^2+2\operatorname{Re}\la u,zv\ra,\\
 \min_{|z|=r}\|u+zv\|^2
 &\by{phase}=1+r^2-2rt\by{square}=(r-t)^2+1-t^2.
\end{align*}
The minimum over $r$ occurs at $r=t$.

For the second norm the same
phase of $z$ maximizes the numerator while minimizing the denominator, so
\[
 \max_{|z|=r}\frac{\|u-zv\|^2}{\|u+zv\|^2}
 \by{phase}=\frac{1+r^2+2rt}{1+r^2-2rt}
 \by{$2r\le1+r^2$}\le\frac{1+t}{1-t}.
\]
Equality holds at $r=1$.

Taking the supremum of each norm ratio over $u,v$ proves the two
formulas. Substituting the projection and singular integral norms
in turn, we find $\omega=\sigma$ in each case.

\subsection{Two changes of sign by inversion}\label{sec:inversion}
Let $0<s<1/2$.
For $\ell>0$ suppose that a real $f\in H^{1+s}(\R)$ is nonnegative
on $(0,\ell)$ and nonpositive outside it, or that both signs are reversed. By continuity $f(0)=f(\ell)=0$.
This subsection proves the two bounds of~\eqref{eq:main} for such $f$ from the ordered case.

\begin{lemma}\label{lem:cut}
Let $0<s<1/2$ and let $c$ be a zero of a real $u\in H^{1+s}(\R)$.
Then $u\ind_{\{x>c\}}$ and $u\ind_{\{x<c\}}$ belong to $H^{1+s}(\R)$.
\end{lemma}

\begin{proof}
The derivative of $u\ind_{\{x>c\}}$ is $u'\ind_{\{x>c\}}$, because $u(c)=0$.
By the last equality in~\eqref{eq:space}, which holds for every function of $H^1(\R)$ (Step~4 of the proof of Theorem~\ref{thm:gradient}), it is enough
to show that the double integral there is finite for $u'\ind_{\{x>c\}}$.

Where $x$ and $y$ lie on the same side of $c$, the integrand for $u'\ind_{\{x>c\}}$ is at most that for $u'$.
The pairs $(x,y)$ with $c$ between them contribute
\[
 2\int_c^\infty|u'(x)|^2\int_{-\infty}^c(x-y)^{-1-2s}\dif y\dif x
 \by{integration}=\frac1s\int_c^\infty |u'(x)|^2(x-c)^{-2s}\dif x .
\]
The two orders of each pair give the factor $2$.

The integral over $(c,\infty)$ is finite. Since $2s<1$, Pitt's inequality~\cite[(3) and Theorem~1]{Beckner}, translated by $c$, gives a constant $C$ with
\[
 \int_\R|g(x)|^2|x-c|^{-2s}\dif x\le C\int_\R|\xi|^{2s}|\widehat g(\xi)|^2\dif\xi
\]
for every Schwartz function $g$.
The inequality extends to $g=u'$, which belongs to $H^s(\R)$, by density in $H^s$ and Fatou's lemma.

Reflection gives the same statement for $u\ind_{\{x<c\}}$.
\end{proof}

By Lemma~\ref{lem:cut}, applied at $0$ and then at $\ell$, the three functions $f\ind_{\{x<0\}}$, $f\ind_{\{0<x<\ell\}}$ and $f\ind_{\{x>\ell\}}$ belong to $H^{1+s}(\R)$.
We approximate each of them in $H^{1+s}$ by a smooth function of the same sign with compact support inside its interval.

For small $\eps>0$ dilate the middle function about $\ell/2$ by the factor $1-\eps$, and translate the other two by $\eps$ away from $(0,\ell)$.
Dilations and translations act continuously on $H^{1+s}$, and the three supports now lie at a positive distance from $0$ and $\ell$.
Then mollify with a nonnegative kernel of radius less than that distance, and cut off at infinity with a nonnegative cutoff.

Nonnegative mollifiers and cutoffs preserve the signs.
So the modulus and the positive part of the sum of the three approximations are sums of the same approximations with signs or with zeros.
Hence they converge in $H^{1+s}$ to $|f|$ and $f_+$ as the sum converges to $f$.

Each approximating sum $u$ and its truncations $|u|$ and $u_+$ are
smooth and supported away from zero. The inversion
$u^\sharp(t)=|t|^{1+2s}u(1/t)$ preserves $\Q_s$ on $u$, $|u|$ and $u_+$.
Indeed, Dipierro and Grunau
\cite[Lemma~3, (11)]{DG} give
\[
 (-\Delta)^{1+s}u^\sharp(t)=|t|^{-3-2s}
                  ((-\Delta)^{1+s}u)(1/t).
\]
Here $(-\Delta)^{1+s}$ is the Fourier multiplier $|\xi|^{2+2s}$.
Pairing with $u^\sharp$ gives
\begin{align*}
 \Q_s(u^\sharp)&\by{Plancherel}=\int_\R u^\sharp(t)\,(-\Delta)^{1+s}u^\sharp(t)\dif t
 \by{\cite[(11)]{DG}}=
 \int_\R u(1/t)((-\Delta)^{1+s}u)(1/t)\,\frac{\dif t}{t^2}\\
 &\by{$x=1/t$}=\int_\R u(x)\,(-\Delta)^{1+s}u(x)\dif x\by{Plancherel}=\Q_s(u).
\end{align*}

The inversion commutes with the modulus
and the positive part, because the factor $|t|^{1+2s}$ is positive.

The map $t\mapsto1/t$ takes $(1/\ell,\infty)$ onto $(0,\ell)$ and every other $t\ne0$ to a point outside $(0,\ell)$.
So $u^\sharp$ has its signs separated at $1/\ell$.
On the right of $1/\ell$ it has the sign that $u$ has on $(0,\ell)$, and on the left it has the other sign.

A translation moves the point that separates the signs to zero, and a reflection exchanges the two sides.
Both operations preserve $\Q_s$ and commute with the two truncations.
So the bounds of the ordered case hold when the signs are separated at any point, with either sign on the right.

Hence the bounds of the ordered
case apply to $u^\sharp$. With $\sigma=\sin(\pi s)$,
\[
 \Q_s(|u|)\by{inversion}=\Q_s(|u|^\sharp)\by{$|t|^{1+2s}>0$}=\Q_s(|u^\sharp|)
 \by{ordered case}\le\frac{1+\sigma}{1-\sigma}\,\Q_s(u^\sharp)\by{inversion}=\frac{1+\sigma}{1-\sigma}\,\Q_s(u) .
\]
The same chain with $u_+$ and the constant $1/(1-\sigma^2)$ gives the second bound.

Pass to the limit in the original variable.
The sums $u$ and their truncations converge in $H^{1+s}$ to $f$, $|f|$ and $f_+$, so the energies converge.
This convergence proves the two bounds for $f$.

Let a hyperplane or sphere in $\R^n$ separate the signs of a real $f\in H^{1+s}(\R^n)$, that is, let $f$ be nonnegative on one side of it and nonpositive on the other. Almost every
line meets the hyperplane or sphere in at most two points.
As in the proof of Theorem~\ref{thm:pieces}, the slicing identity~\eqref{eq:slicing} shows that almost every slice of $f$ belongs to $H^{1+s}(\R)$.

Such a slice has one sign, or one change of sign, or the two changes of sign of this subsection.
So the bounds on the line hold for it. Integrating the line inequalities
as in Step~3 of the proof of Theorem~\ref{thm:main} gives both bounds.

\subsection{Sharpness of the truncation, interaction and gradient constants}\label{sec:sharp}
Take $0<s\le1$, $\nu=1/2+s$, $q=2+2s$. For $\beta>\nu$ put $u_\beta(x)=x_+^\beta e^{-x}$, $v_\beta(x)=u_\beta(-x)$.
With the principal branch the gamma integral gives
\[
 \widehat u_\beta(\xi)=\frac{\Gamma(\beta+1)}{\sqrt{2\pi}}(1+i\xi)^{-\beta-1}.
\]

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 1. The energy of $u_\beta$.} Both $u_\beta$ and $v_\beta$ belong to $H^{1+s}(\R)$, by the following computation.
Substitute $r=\xi^2$ in the even Fourier integral to get
\begin{align*}
 \Q_s(u_\beta)&\by{$|1+i\xi|^2=1+\xi^2$}=\frac{\Gamma(\beta+1)^2}{2\pi}
                 \int_\R|\xi|^q(1+\xi^2)^{-\beta-1}\dif\xi\\
 &\by{$r=\xi^2$}=\frac{\Gamma(\beta+1)^2}{2\pi}
                 \int_0^\infty r^\nu(1+r)^{-\beta-1}\dif r .
\end{align*}
The exponent of $r$ is $(q-1)/2=\nu$.
The integral is $\B(1+\nu,\beta-\nu)$, which is finite because $\beta>\nu$.
Thus
\begin{equation}\label{eq:power}
 \Q_s(u_\beta)=\frac{\Gamma(\beta+1)^2}{2\pi}\B(1+\nu,\beta-\nu)
 \sim\frac{\Gamma(1+\nu)^2}{2\pi(\beta-\nu)}
 \qquad(\beta\downarrow\nu).
\end{equation}
Here $\B(1+\nu,\beta-\nu)=\Gamma(1+\nu)\Gamma(\beta-\nu)/\Gamma(\beta+1)$ and $(\beta-\nu)\Gamma(\beta-\nu)\to1$. The function $v_\beta$ is the reflection of $u_\beta$, so $\Q_s(v_\beta)=\Q_s(u_\beta)$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. The interaction of $u_\beta$ and $v_\beta$.} The functions $u_\beta$ and $v_\beta$ are nonnegative, and their supports meet only at the origin. For $0<s<1$,
Lemma~\ref{lem:kernel} on the line, the change of $y$ into~$-y$ and the substitution $x=rz$, $y=r(1-z)$ give
\begin{align*}
 \Q_s(u_\beta,v_\beta)&\by{\eqref{eq:kernel}}=C_s\int_0^\infty\!\!\int_0^\infty\frac{x^\beta y^\beta e^{-x-y}}{(x+y)^{3+2s}}\dif x\dif y\\
 &\by{substitution}=C_s\int_0^1z^\beta(1-z)^\beta\dif z\int_0^\infty r^{2(\beta-\nu)-1}e^{-r}\dif r\\
 &=C_s\,\B(\beta+1,\beta+1)\,\Gamma(2(\beta-\nu)).
\end{align*}

Put $\omega_\beta=\Q_s(u_\beta,v_\beta)/\Q_s(u_\beta)$. With~\eqref{eq:power} and the gamma form of the two beta functions,
\[
 \omega_\beta=\frac{2\pi C_s\,\Gamma(2(\beta-\nu))\,\Gamma(\beta+1)}{\Gamma(2\beta+2)\,\Gamma(1+\nu)\,\Gamma(\beta-\nu)} .
\]

As $\beta\downarrow\nu$ the quotient $\Gamma(2(\beta-\nu))/\Gamma(\beta-\nu)$ tends to $1/2$, because $(\beta-\nu)\Gamma(\beta-\nu)\to1$ and $2(\beta-\nu)\Gamma(2(\beta-\nu))\to1$.
Since $2\nu+2=3+2s$,
\begin{align*}
 \omega_\beta\longrightarrow\frac{\pi C_s}{\Gamma(3+2s)}
 &\by{\eqref{eq:kernel}}=\frac{4^{1+s}\sqrt\pi\,s(1+s)\,\Gamma(3/2+s)}{\Gamma(1-s)\,\Gamma(3+2s)}\\
 &\by{duplication}=\frac{\pi s(1+s)}{\Gamma(1-s)\Gamma(2+s)}
 =\frac{\pi}{\Gamma(1-s)\Gamma(s)}
 \by{reflection}=\sin(\pi s).
\end{align*}
The duplication formula at $3/2+s$ is $\Gamma(3+2s)=4^{1+s}\Gamma(3/2+s)\Gamma(2+s)/\sqrt\pi$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. The pair inequality and the interaction bound.} For $0<s<1/2$ write $\sigma=\sin(\pi s)$. The pair proves sharpness in~\eqref{eq:pair} and~\eqref{eq:many}.
Indeed $u_\beta$ and $v_\beta$ are disjoint pieces of equal energy.

In the pair inequality~\eqref{eq:pair} the quotient of the interaction by the right side is $\omega_\beta/\sigma$.
In the interaction bound~\eqref{eq:many} with $u_1=u_\beta$, $u_2=v_\beta$ and all other functions zero, the left side is $2\omega_\beta\Q_s(u_\beta)$ and the right side is $2\sigma\Q_s(u_\beta)$.
Both quotients tend to one as $\beta\downarrow\nu$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. The truncation constants.} For the two constants of Theorem~\ref{thm:main} we take tests of the form $u_\beta-tv_\beta$. When $t\ge0$ the two supports give $(u_\beta-tv_\beta)_+=u_\beta$ and
$|u_\beta-tv_\beta|=u_\beta+tv_\beta$. By polarization,
\[
 \Q_s(u_\beta\pm tv_\beta)
 \by{expansion}=(1+t^2)\Q_s(u_\beta)\pm2t\Q_s(u_\beta,v_\beta)
 \by{definition}=(1+t^2\pm2t\omega_\beta)\,\Q_s(u_\beta).
\]

Taking $t=1$ and $t=\sigma$, respectively, gives
\[
 \frac{\Q_s(|u_\beta-v_\beta|)}{\Q_s(u_\beta-v_\beta)}
   \by{$t=1$}=\frac{1+\omega_\beta}{1-\omega_\beta},\qquad
 \frac{\Q_s((u_\beta-\sigma v_\beta)_+)}{\Q_s(u_\beta-\sigma v_\beta)}
   \by{$t=\sigma$}=\frac{1}{1+\sigma^2-2\sigma\omega_\beta}.
\]
Both ratios tend to the constants of Theorem~\ref{thm:main}.
Since $\cos(\pi\nu)=-\sigma$, the modulus constant also equals $\tan^2(\pi\nu/2)$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 5. The coefficients $K_s^+$ and $K_s$.} Since $u_\beta'(x)=x^{\beta-1}(\beta-x)e^{-x}$ for $x>0$, the gradient integral in~\eqref{eq:positive} is, for $0<s\le1$,
\begin{align*}
 \int_0^\infty |u_\beta'|^q u_\beta^{-2s}\dif x
  &=\int_0^\infty x^{(\beta-1)q-2s\beta}|\beta-x|^q e^{-(q-2s)x}\dif x\\
  &\by{$q-2s=2$}=\int_0^\infty x^{2(\beta-\nu)-1}|\beta-x|^q e^{-2x}\dif x
  \sim\frac{\nu^q}{2(\beta-\nu)} .
\end{align*}
The asymptotic relation holds because on $(0,1)$ the last two factors equal $\beta^q+O(x)$ uniformly,
and the tail is bounded.

Dividing~\eqref{eq:power} by the gradient integral gives the limit
$\Gamma(1+\nu)^2/(\pi\nu^q)$, which is $K_s^+$ by the last line of the proof of Lemma~\ref{lem:hardy}.
For $u_\beta-v_\beta$ the gradient integral doubles and the energy is
$2(1-\omega_\beta)\Q_s(u_\beta)$, giving $K_s$ for $0<s<1/2$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 6. Smooth functions with compact support.} An improvement of a truncation bound or of a gradient inequality on smooth compactly supported inputs would extend to $H^{1+s}$ by density and lower semicontinuity.
So the tests above also prove sharpness on smooth compactly supported~inputs.

For a truncation bound, let smooth compactly supported $f_k$ converge to $f$ in $H^{1+s}$.
Then $|f_k|\to|f|$ and $(f_k)_+\to f_+$ in $L^2$.
The energy $\Q_s$ is lower semicontinuous under convergence in $L^2$, as in Step~3 of the proof of Theorem~\ref{thm:main}.

For a gradient inequality, use the approximants of Step~5 of the proof of Theorem~\ref{thm:gradient}, which are nonnegative when $f$ is.
For $s=1$ and $f\in H^2$ the same construction gives $f_k\to f$ in $H^2$, because the convolutions converge in $H^2$ by dominated convergence and each cutoff changes its convolution by at most $1/k$ in $H^2$.

Along a subsequence the approximants and their gradients converge almost everywhere.
The integrand is lower semicontinuous, as noted before Theorem~\ref{thm:gradient}.
So Fatou's lemma bounds the gradient integral of $f$ by the lower limit of the gradient integrals of the approximants.

The pair can also be smoothed directly.
This smoothing keeps the two pieces disjoint and keeps one change of sign, which is more than the general approximation provides.

For the disjoint pair translate $u_\beta$ to the right and $v_\beta$ to the
left by $\eps$. Convolve both translates with the same nonnegative
mollifier of mass one, dilated from a fixed profile to have support in
$(-\eps/2,\eps/2)$. The supports remain disjoint.
Cut off at infinity as in Step~5 of the proof of Theorem~\ref{thm:gradient}.

As the cutoff
radius tends to infinity and then $\eps$ decreases to zero, the smoothed
disjoint tests converge to $(u_\beta,v_\beta)$ in $H^{1+s}$, by strong continuity
of translations and because mollification converges in $H^{1+s}$ as its radius tends to zero.

For each $\eps$ choose the cutoff radius so large that the cutoff changes both convolutions by less than $\eps$ in $H^{1+s}$.
With this diagonal choice a sequence of $\eps$ decreasing to zero gives a sequence of smooth compactly supported disjoint pairs.

The interactions converge by Cauchy--Schwarz.
The smoothed versions of $u_\beta-v_\beta$ and $u_\beta-\sigma v_\beta$ keep
the prescribed signs on the two half-lines.
So the modulus of the smoothed version of $u_\beta-v_\beta$ is the sum of the two smoothed pieces, and the positive part of the smoothed version of $u_\beta-\sigma v_\beta$ is the smoothed piece on the right half-line. Hence, as $\eps$ decreases to zero, the two ratios above, taken for the smoothed disjoint tests, converge to the same two ratios for $(u_\beta,v_\beta)$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 7. Every dimension.} For $n>1$ write $x=(x_1,x')$ and take as test the product $u(x_1)\zeta(x'/T)$ with
$0\le\zeta\in\smooth(\R^{n-1})$ nonzero. Here $u\in H^{1+s}(\R)$ and $T\ge1$.
The transform of the product is $\widehat u(\xi_1)\,T^{n-1}\widehat\zeta(T\xi')$.
In the energy integral replace $T\xi'$ by $\xi'$.

After division by $T^{n-1}$
the energy becomes, as $T\to\infty$,
\[
 \iint(\xi_1^2+|\xi'|^2/T^2)^{1+s}
       |\widehat u(\xi_1)|^2|\widehat\zeta(\xi')|^2\dif\xi_1\dif\xi'
 \longrightarrow \|\zeta\|_2^2\Q_s(u)
\]
by dominated convergence.
For $T\ge1$ the integrand is at most $2^s(|\xi_1|^q+|\xi'|^q)\,|\widehat u(\xi_1)|^2|\widehat\zeta(\xi')|^2$, which is integrable.
The limit for interactions follows by polarization.

Multiplication by $\zeta(x'/T)$ preserves disjointness and commutes
with the modulus and the positive part, because $\zeta\ge0$.
So the quotients of energies of the product tests converge to the quotients on the line.

For the gradient integrals keeping
only $\partial_{x_1}$ gives at least $\|\zeta\|_2^2$ times the
line integral after division by $T^{n-1}$, because the integrand is at least $|u'(x_1)|^q|u(x_1)|^{-2s}\zeta(x'/T)^{q-2s}$ and $q-2s=2$.
A lower bound for the gradient integral is what is needed.
It makes the quotient of the energy by the gradient integral at most the quotient on the line, in the limit.

For the functions $u$ on the line take the smoothed tests above. Their products with $\zeta(x'/T)$ are smooth with compact support.
The product tests prove
sharpness in every dimension.

\subsection{Unboundedness at order three halves and the growth of the constants}\label{sec:threehalves}
At ${s=1/2}$ either truncation can take a function outside $H^{3/2}$.
See Oswald~\cite[Theorem~3(a)]{Oswald} for the modulus and Musina and Nazarov~\cite[Example~1]{MN} for
the positive part.

Take a smooth compactly supported function equal to $x$ near zero. The derivative of either truncation
has a jump there, and the squared $H^{1/2}$ seminorm of the derivative contains a
positive multiple of $\int_0^\eps\dif h/h$ for a small $\eps>0$.

To see this lower bound, let the function equal $x$ on $[-\eps,\eps]$ and let $u$ be either truncation.
Then $u\in H^1(\R)$, and $u'(y)-u'(x)\ge1$ for $-\eps<x<0<y<\eps$.

The last equality of~\eqref{eq:space} holds at $s=1/2$ for every function of $H^1(\R)$, with infinite values allowed.
Step~4 of the proof of Theorem~\ref{thm:gradient} proves it for every $0<s<1$.
This equality gives $\Q_{1/2}(u)$ as a positive multiple of the double integral of $|u'(x)-u'(y)|^2|x-y|^{-2}$.

For $0<h<\eps$ the pairs $x<0<y$ with $y-x=h$ have $-h<x<0$.
So they contribute at least $h^{-2}\cdot h$ to the integral in $h$, and $\int_0^\eps\dif h/h$ diverges.

The same jump of the derivative gives the rate $(1-2s)^{-2}$ for both truncations on the real tests
$g_k$ in Hientzsch, Scandone and Wegner~\cite[Lemma~6.1]{HSW}.
The functions $g_k$ equal $x$ on $[-2,2]$ and satisfy
$\Q_{1/2}(g_k)\le C/k$ and $\|g_k'\|_2^2\le Ce^k$, with one constant $C$ for all $k$.

For $k=\lceil(1-2s)^{-1}\rceil$, H\"older's inequality gives
\[
 \Q_s(g_k)\by{H\"older}\le\|g_k'\|_2^{2(1-2s)}\Q_{1/2}(g_k)^{2s}
 \by{\cite[Lemma~6.1]{HSW}}\le C e^{k(1-2s)} k^{-2s}
 \by{choice of $k$}\le C'/k .
\]
The first step applies H\"older's inequality with the exponents $1/(1-2s)$ and $1/(2s)$ to the factors of $|\xi|^{2+2s}=(\xi^2)^{1-2s}(|\xi|^3)^{2s}$.
Hientzsch, Scandone and Wegner interpolate in the same way for their complex examples~\cite[proof of Lemma~6.2]{HSW}.

In the last step $k(1-2s)$ and $(1-2s)\log k$ stay bounded.
The choice of $k$ gives $(1-2s)^{-1}\le k<(1-2s)^{-1}+1<2(1-2s)^{-1}$, so $k(1-2s)<2$.
Also $(1-2s)\log k\le k(1-2s)/e<2/e<1$, because $\log k\le k/e$.
Since $k^{-2s}=k^{-1}k^{1-2s}$, the two bounds give
\[
 e^{k(1-2s)}k^{-2s}=\frac1k\exp\bigl(k(1-2s)+(1-2s)\log k\bigr)<\frac{e^3}k ,
\]
and we may take $C'=Ce^3$.

The energies of $|g_k|$ and $(g_k)_+$ remain to be bounded from below. The functions $g_k$ are smooth with compact support~\cite[Lemma~6.1]{HSW}, so $|g_k|$ and $(g_k)_+$ belong to $H^1(\R)$.
So the last equality of~\eqref{eq:space} holds for them, with infinite values allowed.

The constants of~\eqref{eq:space} are $c_s=4^s\Gamma(\nu)/\sqrt\pi$ and $d_s=\Gamma(1-s)/s$.
For $|g_k|$ and $(g_k)_+$, divide the last equality of~\eqref{eq:space} by
$-d_s$ and restrict the resulting positive integral to the pairs of points $x<0<y$ on opposite sides of zero at distance $h=y-x$ less than one. Both points lie in $(-1,1)$, where $g_k(x)=x$.
For $u$ equal to either truncation the jump of $u'$ has size at least one,~so
\[
 \Q_s(u)\by{\eqref{eq:space}}\ge
 \frac{c_s}{2d_s}\int_0^1 h^{-1-2s}\int_{-h}^0\dif x\dif h
 \by{integration}=\frac{c_s}{2d_s(1-2s)} .
\]

The quotient $c_s/d_s$ stays bounded away from zero near $s=1/2$.
Since $k\ge(1-2s)^{-1}$, the bound $\Q_s(g_k)\le C'/k$ above gives $\Q_s(g_k)\le C'(1-2s)$.
So each of the ratios $\Q_s(|g_k|)/\Q_s(g_k)$ and $\Q_s((g_k)_+)/\Q_s(g_k)$ is at least $c_s/(2d_sC')$ times $(1-2s)^{-2}$. Thus both ratios grow at least as fast as $(1-2s)^{-2}$.

The sharp constants of Theorem~\ref{thm:main} grow at this rate.
Put $y=\pi(1-2s)/4$, so that $\sigma=\cos2y$. The half-angle formulas give
$(1+\sigma)/(1-\sigma)=\cot^2y$ and $1/(1-\sigma^2)=1/\sin^22y=\sec^2(\pi s)$.

Since $\tan y\ge y$ for $0\le y<\pi/2$,
\begin{equation}\label{eq:growth}
 \frac{1+\sigma}{1-\sigma}\le\frac{16}{\pi^2(1-2s)^2}\qquad(0<s<1/2),
\end{equation}
and the quotient of the two sides tends to one as $s\uparrow1/2$.
In the same limit $1/(1-\sigma^2)$ is asymptotic to $4/(\pi^2(1-2s)^2)$, a quarter of the constant for the modulus.

\section{The same constants in Gauss space}\label{sec:gauss}

To transfer the bounds of Theorems~\ref{thm:main} and~\ref{thm:pieces}, the sign of the interaction (Lemma~\ref{lem:kernel}) and the inequalities of Theorem~\ref{thm:gradient} from the line to Gaussian measure we apply them to
functions of a stationary Gaussian process. This method is a transference argument.
Pisier~\cite[p.~490]{Pisier} used one along rotations of $\R^n\times\R^n$ with Gaussian measure, with a reference
to Coifman and Weiss~\cite{CW}.

In one dimension let $X(t)$, $t\in\R$, be the centered stationary Gaussian process with covariance $\exp(-(t-t')^2/2)$ at the times $t,t'$.
Let $h_k$ be the Hermite polynomial of degree $k\ge1$, normalized as below.
Then $h_k(X(t))$ is a process with covariance $\exp(-k(t-t')^2/2)$. Its spectral measure is
therefore the centered normal law of variance $k$.

For a standard normal $Z$ the absolute moment of order $2+2s$ of the centered normal law of variance $k$ is $\E|\sqrt k\,Z|^{2+2s}=k^{1+s}\,\E|Z|^{2+2s}$.
In this way the expected energy $\Q_s$ of the paths of $h_k(X(t))$, cut off to a long time interval and divided by its length, is in the limit a constant times the eigenvalue $k^{1+s}$ of $N^{1+s}$ on $h_k$.

In $n$ dimensions, where Theorem~\ref{thm:gauss} below is stated, let $\gamma_n$ be standard Gaussian measure on $\R^n$. We call $\R^n$ with this measure Gauss space,
and the Gaussian line when $n=1$.

Let $h_k$, $k\ge0$, be the Hermite polynomials on the line, orthonormal in $L^2(\gamma_1)$. Their generating function is
\[
 e^{tx-t^2/2}=\sum_{k\ge0} h_k(x)t^k/\sqrt{k!}.
\]

For a multi-index $\alpha\in\{0,1,\ldots\}^n$ put $h_\alpha(x)=\prod_i h_{\alpha_i}(x_i)$ and $|\alpha|=\sum_i\alpha_i$.
The polynomials $h_\alpha$ form an orthonormal basis of $L^2(\gamma_n)$.
The number operator $N_i$ multiplies the coefficient of $h_\alpha$ by
$\alpha_i$.

For weights $a_i\ge0$ put
\[
 W=\sum_i a_i N_i,\qquad
 \lambda_\alpha=\sum_i a_i\alpha_i,\qquad
 \Q_s^W(f)=\sum_\alpha \lambda_\alpha^{1+s}|f_\alpha|^2,
 \qquad f_\alpha=\int f h_\alpha\dif\gamma_n .
\]
The form domain of $W^{1+s}$ consists of the $L^2(\gamma_n)$
functions with $\Q_s^W(f)<\infty$.

For real functions write $\Q_s^W(u,v)$
for the polarization of $\Q_s^W$.
As in the Introduction, we call $\Q_s^W(u,v)$ the interaction of $u$ and $v$ when both are nonnegative and $uv=0$ almost everywhere.

We call the coordinates with $a_i>0$ active.
We need weak derivatives only in these.

Every $f\in L^2(\gamma_n)$ is locally integrable on $\R^n$, because the density of $\gamma_n$ is bounded below on each ball.
The weak derivative $\partial_if$ is the derivative of $f$ in the sense of distributions on $\R^n$.

\enlargethispage{0.5\baselineskip}%
Let $f\in L^2(\gamma_n)$ with $\Q_0^W(f)<\infty$. Every function in the form domain of $W^{1+s}$ satisfies this condition, since $\lambda\le1+\lambda^{1+s}$ for $\lambda\ge0$. For such $f$ the weak derivative $\partial_i f$ lies in $L^2(\gamma_n)$ for $a_i>0$. Put
\[
 G=\sum_{i:a_i>0} a_i|\partial_i f|^2 .
\]
Then $\int G\dif\gamma_n=\Q_0^W(f)$.

First let $f$ be a polynomial, that is, a finite sum of terms $f_\alpha h_\alpha$.
Since $h_k'=\sqrt k\,h_{k-1}$ for $k\ge1$ and $h_0'=0$, the derivative $\partial_ih_\alpha$ is $\sqrt{\alpha_i}$ times
the Hermite polynomial whose index is $\alpha$ with $\alpha_i$ lowered by one, and it vanishes when $\alpha_i=0$.
These Hermite polynomials are orthonormal for distinct $\alpha$, so
\[
 \|\partial_if\|_{L^2(\gamma_n)}^2=\sum_\alpha\alpha_i|f_\alpha|^2 .
\]

For general $f$ take the partial sums of the Hermite series over the indices with $|\alpha|$ below a bound, and let the bound tend to infinity.
The partial sums converge to $f$ in $L^2(\gamma_n)$.

Let $a_i>0$. By the identity just displayed, applied to the difference of two partial sums, the squared norm of the difference of their derivatives in the coordinate $i$
is part of a tail of the series $\sum_\alpha\alpha_i|f_\alpha|^2$.
This series converges because $a_i\alpha_i\le\lambda_\alpha$.
So the derivatives of the partial sums in the coordinate $i$ form a Cauchy sequence in $L^2(\gamma_n)$.

Convergence in $L^2(\gamma_n)$ implies convergence in $L^1$ on each ball.
So the partial sums and their derivatives in the coordinate $i$ converge in the sense of distributions, and the limit of the derivatives is $\partial_if$.
Hence $\partial_if\in L^2(\gamma_n)$, and the identity for $\|\partial_if\|_{L^2(\gamma_n)}^2$ holds for $f$.

Multiplying the identity for $\|\partial_if\|_{L^2(\gamma_n)}^2$ by $a_i$ and summing over the active coordinates gives
\[
 \int G\dif\gamma_n=\sum_\alpha\Big(\sum_ia_i\alpha_i\Big)|f_\alpha|^2=\sum_\alpha\lambda_\alpha|f_\alpha|^2=\Q_0^W(f) .
\]
The inactive coordinates contribute nothing to $\lambda_\alpha$.

For unit weights we write $N=\sum_i N_i$. The projection $\Pi_k$
onto the $k$th Gaussian chaos collects the terms with $|\alpha|=k$,
so $\Q_s^N(f)=\sum_{k\ge1}k^{1+s}\|\Pi_k f\|_{L^2(\gamma_n)}^2$.

\begin{theorem}\label{thm:gauss}
Let $n\ge1$, let $a_1,\ldots,a_n\ge0$ and $W=\sum_i a_iN_i$, and let $0<s<1/2$ and $\sigma=\sin(\pi s)$.
The functions $f$ and $u_i$ below belong to the form domain of $W^{1+s}$: they lie in $L^2(\gamma_n)$ and have finite energy $\Q_s^W$.
The functions on the left sides of \textup{(i)}, \textup{(iii)} and \textup{(iv)} then belong to the form domain as well.
\begin{enumerate}
\item[\textup{(i)}] For every real $f$,
\[
 \Q_s^W(|f|)\le\frac{1+\sigma}{1-\sigma}\,\Q_s^W(f),\qquad
 \Q_s^W(f_+)\le\frac1{1-\sigma^2}\,\Q_s^W(f).
\]
\item[\textup{(ii)}] If $u_1,\ldots,u_m$ are nonnegative and $u_iu_j=0$ almost everywhere for $i\ne j$, then
\[
 \sum_{i\ne j}\Q_s^W(u_i,u_j)\le\sigma\sum_i\Q_s^W(u_i).
\]
For two such functions $u_1$ and $u_2$,
\[
 0\le\Q_s^W(u_1,u_2)\le\sigma\sqrt{\Q_s^W(u_1)\,\Q_s^W(u_2)} .
\]
\item[\textup{(iii)}] For every real $f$ and every convex $1$-Lipschitz $\phi\colon\R\to\R$ with $\phi(0)=0$,
\[
 \Q_s^W(\phi(f))\le\frac{1+\sigma}{1-\sigma}\,\Q_s^W(f).
\]
\item[\textup{(iv)}] Let $u_1,\ldots,u_m$ be as in \textup{(ii)} and let $v_1,\ldots,v_m$ be unit vectors in a real or
complex Hilbert space. Then $F=\sum_i v_iu_i$ satisfies, with $F_\alpha=\int Fh_\alpha\dif\gamma_n$ and
$\Q_s^W(F)=\sum_\alpha\lambda_\alpha^{1+s}\|F_\alpha\|^2$,
\[
 \Q_s^W(\|F\|)\le\frac{1+\sigma}{1-\sigma}\,\Q_s^W(F).
\]
\item[\textup{(v)}] For every real $f$, with $G=\sum_{i:a_i>0}a_i|\partial_if|^2$,
\begin{equation}\label{eq:gauss}
 K_s\int G^{1+s}|f|^{-2s}\dif\gamma_n\le \Q_s^W(f),
 \qquad K_s=(1-\sigma)\frac{\Gamma(1/2+s)^2}{\pi(1/2+s)^{2s}} .
\end{equation}
\end{enumerate}
For $0<s\le1$ and nonnegative $f$ in the form domain of $W^{1+s}$, the inequality~\eqref{eq:gauss} holds with
$K_s^+=\Gamma(1/2+s)^2/(\pi(1/2+s)^{2s})$ in place of $K_s$.
In both cases the integrand is $0$ where $G=0$ and $+\infty$ where $G>0=f$, as in Theorem~\ref{thm:gradient}.

The constants in \textup{(i)}, \textup{(ii)} and \textup{(v)}, and the constant $K_s^+$, are best possible whenever
some $a_i>0$, with $m\ge2$ in \textup{(ii)}. If all weights vanish, all the energies and gradient integrals are zero.
\end{theorem}

The proof that follows gives the inequalities.
Section~\ref{sec:gausssharp} computes, for the number operator $N$ on the Gaussian line and with powers as tests, the limits that show that the constants are best possible. The end of Section~\ref{sec:logsharp} completes this proof of sharpness by showing that the powers belong to the form domain and that one active coordinate is enough for a general $W$.

\begin{proof}[Proof of the inequalities in Theorem~\ref{thm:gauss}]
\emph{Step 1. The Gaussian process.} Use independent standard normals $Z_{ij}$, $1\le i\le n$, $j\ge0$, and put
\[
 X_i(t)=e^{-a_it^2/2}\sum_{j=0}^\infty Z_{ij}
                         (\sqrt{a_i}t)^j/\sqrt{j!}.
\]
When $a_i=0$ the path $X_i$ is the constant $Z_{i0}$.
The series are almost surely entire since eventually $|Z_{ij}|\le2^j$
by Borel--Cantelli.
The covariance in coordinate $i$ is
$e^{-a_i(t-t')^2/2}$ at times $t,t'$.

The pair $(X_i(t),X_i'(t))$ is centered and jointly Gaussian.
Indeed the series for $X_i(t)$ and the series of the derivatives of its terms converge in mean square.
The second sums almost surely to $X_i'(t)$, because a power series is differentiated term by term.
So the pair is a limit in mean square of centered jointly Gaussian pairs.

Covariances pass to limits in mean square, and the series $e^{-a_i(t^2+t'^2)/2}\sum_{j\ge0}(a_itt')^j/j!$ for the covariance of $X_i(t)$ and $X_i(t')$ may be differentiated term by term in $t'$ and then in $t$.
So the covariance of $X_i(t)$ and $X_i'(t')$ is the derivative of $e^{-a_i(t-t')^2/2}$ in $t'$.
This derivative is $a_i(t-t')e^{-a_i(t-t')^2/2}$, which vanishes at $t'=t$.
The variance of $X_i'(t)$ is the mixed second derivative at $t'=t$, which equals $a_i$.

Uncorrelated jointly Gaussian variables are independent, and the coordinates are independent of each other.
So $X(t)$ and $X'(t)$ are independent
at each time, with respective laws $\gamma_n$
and that of $(\sqrt{a_i}Y_i)_i$ for $Y\sim\gamma_n$.

The second moment of $F(X(t))$ at two times $t,t'$ comes from a Hermite identity. For jointly Gaussian standard normals $Z,Z'$ with correlation $r$, multiplication
of generating functions and expectation give
$\E h_j(Z)h_k(Z')=\ind_{\{j=k\}}r^k$.

In coordinate $i$ the variables $X_i(t)$ and $X_i(t')$ are such a pair, with correlation $e^{-a_i(t-t')^2/2}$, and the coordinates are independent. Consequently for each real $F\in L^2(\gamma_n)$,
\begin{equation}\label{eq:mixture}
 \E F(X(t))F(X(t'))
 \by{Hermite}=\sum_\alpha |F_\alpha|^2 e^{-\lambda_\alpha(t-t')^2/2}
 \by{normal law}=\int e^{i(t-t')z}\dif\mu_F(z),
\end{equation}
where $\mu_F$ is the spectral measure of the second moment function. The Hermite identity gives the formula~\eqref{eq:mixture} for polynomials, and the formula passes from polynomials to $L^2$ by the \mbox{Cauchy--Schwarz} inequality.

For a standard normal $Z$, each index $\alpha$ contributes to $\mu_F$ the mass
$|F_\alpha|^2$ times the law of $\sqrt{\lambda_\alpha}Z$. For $\lambda_\alpha=0$ the mass $|F_\alpha|^2$ lies at the origin.
Summing these contributions, for $q=2+2s$ and $\mathfrak m_q=\E|Z|^q$ we have
$\int |z|^q\dif\mu_F=\mathfrak m_q\Q_s^W(F)$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. A cutoff on the line.} Fix $0\le\zeta\in\smooth(\R)$ nonzero and set
$U_T(F)(t)=\zeta(t/T)F(X(t))$ using Borel representatives.

As a function of the sample point and of $t$, the path $X(t)$ is measurable in the first and continuous in the second,
hence jointly measurable.
So is $F(X(t))$ for a Borel function $F$.

Two Borel representatives of $F$ agree $\gamma_n$-almost everywhere.
Since $X(t)\sim\gamma_n$ for each $t$, they agree at $X(t)$ almost surely.
By Fubini's theorem the two paths then agree for almost every $t$, almost surely.
So $U_T(F)$ does not depend on the representative as an element of $L^2(\R)$.

By Fubini $U_T(F)\in L^2(\R)$ almost surely, since
$\E\int_\R\zeta(t/T)^2F(X(t))^2\dif t=T\|\zeta\|_2^2\|F\|_{L^2(\gamma_n)}^2$. For every $T>0$,
\begin{equation}\label{eq:transfer}
 \frac1T\E\Q_s(U_T(F))=
 \iint |z+\xi/T|^q|\widehat\zeta(\xi)|^2\dif\xi\dif\mu_F(z).
\end{equation}

Inserting~\eqref{eq:mixture} into the expected squared absolute value
of the Fourier transform, written as a double integral over the times $t,t'$, gives
\[
 \begin{aligned}
 \E|\widehat{U_T(F)}(\xi')|^2
 &\by{Fubini}=\frac1{2\pi}\iint\zeta(t/T)\zeta(t'/T)e^{-i(t-t')\xi'}\,\E F(X(t))F(X(t'))\dif t\dif t'\\
 &\by{\eqref{eq:mixture}}=\int
 \left|\int\zeta(t/T)e^{-it(\xi'-z)}\frac{\dif t}{\sqrt{2\pi}}\right|^2\dif\mu_F(z)\\
 &\by{$t=Tt'$}=T^2\int |\widehat\zeta(T(\xi'-z))|^2\dif\mu_F(z).
 \end{aligned}
\]
Fubini at each frequency follows from compact
support of the cutoff and the uniform second moment.
Tonelli and the substitution $\xi=T(\xi'-z)$ give~\eqref{eq:transfer}.

Now let $T\to\infty$. For $T\ge1$ the multiplier $|z+\xi/T|^q$ is at most $2^{q-1}(|z|^q+|\xi|^q)$,
by the convexity of $x\mapsto|x|^q$ and because $|\xi/T|\le|\xi|$.
The measure $\mu_F$ has total mass $\|F\|_{L^2(\gamma_n)}^2$,
and $\int|\xi|^q|\widehat\zeta(\xi)|^2\dif\xi$ is finite because $\zeta$ is smooth with compact support.
If $\Q_s^W(F)<\infty$, then $\int|z|^q\dif\mu_F$ is finite by Step~1, so the bound on the multiplier is integrable against the measure $|\widehat\zeta(\xi)|^2\dif\xi\dif\mu_F(z)$.

If $\Q_s^W(F)<\infty$, then by dominated convergence the right side of~\eqref{eq:transfer} tends to
$\|\zeta\|_2^2\mathfrak m_q\Q_s^W(F)$, the integral of $|z|^q|\widehat\zeta(\xi)|^2$. In general the lower limit is at least this value by Fatou's lemma.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. Truncations and disjoint functions.} By~\eqref{eq:transfer}, $U_T(f)$ lies almost surely in $H^{1+s}(\R)$ when $f$ has
finite energy $\Q_s^W$. Since $\zeta\ge0$, the map $U_T$ commutes with both truncations:
$U_T(|f|)=|U_T(f)|$ and $U_T(f_+)=U_T(f)_+$.

For the modulus, with $\sigma=\sin(\pi s)$,
\begin{align*}
 \|\zeta\|_2^2\mathfrak m_q\,\Q_s^W(|f|)&\by{Fatou}\le
 \liminf_{T\to\infty} T^{-1}\E\Q_s(|U_T(f)|)\\
 &\by{\eqref{eq:main}}\le
 \frac{1+\sigma}{1-\sigma}\lim_{T\to\infty} T^{-1}\E\Q_s(U_T(f))
 \by{\eqref{eq:transfer}}=\frac{1+\sigma}{1-\sigma}\,\|\zeta\|_2^2\mathfrak m_q\,\Q_s^W(f).
\end{align*}
The first step is the lower bound that Fatou's lemma gives in Step~2, for $F=|f|$, together with $U_T(|f|)=|U_T(f)|$.
This lower bound holds for every $F\in L^2(\gamma_n)$, so the energy $\Q_s^W(|f|)$ may be infinite at this point.
The second step applies~\eqref{eq:main} to each path and takes the expectation.

The same three steps as for the modulus, with $f_+$ and the factor $1/(1-\sigma^2)$, give the bound for the positive part.
Dividing by $\|\zeta\|_2^2\mathfrak m_q$ gives \textup{(i)}.

For a disjoint nonnegative family $(u_i)$ put $g_i=U_T(u_i)$.
By Fubini, $g_i g_j=0$ in $L^1(\R)$ almost surely for $i\ne j$.
Applying~\eqref{eq:many} to $(g_i)$, we obtain
\[
 \Q_s\Big(\sum_i g_i\Big)\by{expansion}=\sum_i\Q_s(g_i)+\sum_{i\ne j}\Q_s(g_i,g_j)
 \by{\eqref{eq:many}}\le(1+\sigma)\sum_i\Q_s(g_i).
\]
The sum $\sum_ig_i$ is $U_T\bigl(\sum_iu_i\bigr)$, and $\sum_iu_i$ has finite energy $\Q_s^W$ because the form domain is a linear space.
Take expectations, divide by $T$ and let $T\to\infty$
using~\eqref{eq:transfer} on each side. Expand the square to obtain the first inequality of \textup{(ii)}.

For a disjoint nonnegative pair $u_1,u_2$ in the form domain, apply
the first inequality of \textup{(ii)} to $u_1,\lambda u_2$ and minimize in $\lambda>0$
as for~\eqref{eq:pair} to obtain the upper bound for a pair in \textup{(ii)}.

For the lower bound, the interaction $\Q_s(g_1,g_2)$ is nonnegative by
Lemma~\ref{lem:kernel}, so
$\Q_s(g_1+g_2)\ge\Q_s(g_1)+\Q_s(g_2)$,
with $g_1=U_T(u_1)$ and $g_2=U_T(u_2)$. Since $u_1,u_2,u_1+u_2$ have
finite energy $\Q_s^W$, all three normalized expectations converge
by~\eqref{eq:transfer}. This convergence gives the lower bound in~\textup{(ii)}.

Ignatev, Nazarov, Nichitenko and Tursunbaev~\cite[Remark~11]{INNT} state that their
argument for the sign of the interaction applies to spectral powers of nonnegative self-adjoint differential
operators whose parabolic operators obey the strong maximum principle.
When every $a_i$ is positive, the lower bound in \textup{(ii)} is the corresponding statement for $W$, with $\ge$ in place of
their strict inequality.

With the inequalities of \textup{(ii)}, expanding the square as in the proof of Corollary~\ref{cor:vector} gives \textup{(iv)}.

For \textup{(iii)}, as in the proof of Corollary~\ref{cor:convex}, apply the modulus
bound of \textup{(i)} to $f-t$ for each real $t$ and integrate $|f-t|-|t|$ against the measure $\mu$ of that proof.
The shifts belong to Gaussian $L^2$ and have the same energy as $f$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. The gradient inequality \textup{(v)}.} Steps~1 and~2 hold for every $s\ge0$.
For $0<s<1/2$ and real $f$ we use the signed inequality~\eqref{eq:signed}, with $K_s$.
For $0<s\le1$ and $f\ge0$ the paths $U_T(f)$ are nonnegative, because $\zeta\ge0$, and we use~\eqref{eq:positive}, with $K_s^+$.

Let $f$ be continuously differentiable on $\R^n$ and in the form domain.
Then $t\mapsto f(X(t))$ is continuously differentiable, because $X$ is entire.
So $U_T(f)$ is continuously differentiable with compact support, and its derivative at $t$ is
\[
 \zeta(t/T)\sum_{i:a_i>0}X_i'(t)\,\partial_if(X(t))+T^{-1}\zeta'(t/T)f(X(t)) .
\]
The inactive coordinates do not appear, because their paths are constant.

By~\eqref{eq:transfer} the path $U_T(f)$ lies in $H^{1+s}(\R)$ almost surely, as in Step~3.
Theorem~\ref{thm:gradient} holds for every real function of $H^{1+s}(\R)$ when $0<s<1/2$, and for every nonnegative one when $0<s\le1$.
So it applies to the paths $U_T(f)$, whatever the growth of $f$.

Take the expectation of the gradient integral of $U_T(f)$.
By Tonelli's theorem this expectation is the integral over $t$ of an expectation at the time $t$, where $(X(t),X'(t))$ has the joint law of Step~1.
After division by $T$ and the substitution $t=Tt'$, the expected
gradient integral is
\[
 \int_\R \E\frac{\big|\zeta(t')\sum_{i:a_i>0}\sqrt{a_i}Y_i\partial_i f(X)
             +T^{-1}\zeta'(t')f(X)\big|^q}
                 {|\zeta(t')f(X)|^{2s}}\dif t'
\]
for independent $X,Y\sim\gamma_n$, with the quotient set to zero
when numerator and denominator both vanish, and to $+\infty$ when only the denominator vanishes.

Fatou's lemma is applied to the integral over $(t',X,Y)$.
It needs that, at each point, the lower limit of the integrand as $T\to\infty$ is at least the displayed quotient with $T^{-1}$ replaced by~zero.

Where $\zeta(t')f(X)\ne0$ the integrand converges to the quotient with $T^{-1}$ replaced by zero.
Where $\zeta(t')=0$ that quotient is zero by the convention, and the integrand is nonnegative.
Where $\zeta(t')>0$ and $f(X)=0$ the term with $T^{-1}$ vanishes, so the integrand equals that quotient for every $T$.
Both are then $+\infty$ or zero, according as the sum over $i$ is nonzero or zero.

Given $X$, the sum in $Y$ is centered
normal of variance $G(X)$, and the powers of the cutoff combine to $\zeta(t')^{q-2s}=\zeta(t')^2$. Denote the rescaled expected integral
by $P_T$. Then
\begin{align*}
 \liminf_{T\to\infty} P_T
 &\by{Fatou}\ge \int_\R\zeta(t')^2\dif t'
   \int\frac{\E|\sqrt{G(x)}Z|^q}{|f(x)|^{2s}}\dif\gamma_n(x)\\
 &\by{$q=2+2s$}=\|\zeta\|_2^2\mathfrak m_q\int G^{1+s}|f|^{-2s}\dif\gamma_n .
\end{align*}

Where $f(x)=0<G(x)$ the sum in $Y$ is nonzero almost surely.
The integrand in $x$ is then $+\infty$ on both sides of the last equality,
in agreement with the convention of Theorem~\ref{thm:gradient}.

Theorem~\ref{thm:gradient}, applied to each path, gives after expectation and division by $T$ that $P_T$ times the coefficient, $K_s$ or $K_s^+$, is at most $T^{-1}\E\Q_s(U_T(f))$. Let $T\to\infty$. With the coefficient $K_s$,
\begin{align*}
 K_s\,\|\zeta\|_2^2\mathfrak m_q\int G^{1+s}|f|^{-2s}\dif\gamma_n
 &\le K_s\liminf_{T\to\infty}P_T\\
 &\by{\eqref{eq:signed}}\le\lim_{T\to\infty}T^{-1}\E\Q_s(U_T(f))
 \by{\eqref{eq:transfer}}=\|\zeta\|_2^2\mathfrak m_q\,\Q_s^W(f).
\end{align*}
The first step is the lower bound for $\liminf_{T\to\infty}P_T$ displayed above, multiplied by $K_s$.
Dividing by $\|\zeta\|_2^2\mathfrak m_q$ proves~\eqref{eq:gauss} for the continuously differentiable $f$ of this step.
When $f\ge0$, the same chain with~\eqref{eq:positive} and $K_s^+$ proves~\eqref{eq:gauss} with $K_s^+$ in place of $K_s$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 5. Approximation.} For general $f$ use the smoothing operator $e^{-\eps N}$ in all coordinates, which commutes
with $W$ and is given by the integral formula
\[
 e^{-\eps N}f(x)=\int f(e^{-\eps}x+\sqrt{1-e^{-2\eps}}\,y)\dif\gamma_n(y).
\]
The integral formula holds because the integral takes the generating function to itself with its parameter multiplied by $e^{-\eps}$, in each coordinate, so the integral multiplies $h_\alpha$ by $e^{-\eps|\alpha|}$.

For $\eps>0$ the law of $e^{-\eps}x+\sqrt{1-e^{-2\eps}}\,Y$ has
a density relative to $\gamma_n$. By completing the square, the
$L^2(\gamma_n)$ norms of this density and each of its $x$-derivatives
are locally bounded in $x$. Thus $e^{-\eps N}f$ is smooth, and the
integral formula preserves nonnegativity.

Let $f$ belong to the form domain of $W^{1+s}$. Dominated convergence
in the sums of the squares of the Hermite coefficients, with and without the weights $\lambda_\alpha^{1+s}$, gives
$e^{-\eps N}f\to f$ in $L^2(\gamma_n)$ and $\Q_s^W(e^{-\eps N}f-f)\to0$ as
$\eps\downarrow0$. Since $\lambda\le1+\lambda^{1+s}$ for
$\lambda\ge0$, the derivatives in coordinates with $a_i>0$ converge
in $L^2$ as well. Along a subsequence the functions and all these derivatives converge almost everywhere.

With the convention of Theorem~\ref{thm:gradient}, the integrand $G^{1+s}|f|^{-2s}$ is a lower semicontinuous function of $(G,f^2)$,
as in Step~5 of the proof of Theorem~\ref{thm:gradient}.
So the integrand for $f$ is at most the lower limit of the integrands for $e^{-\eps N}f$ along the subsequence, almost everywhere.
Fatou's lemma and the convergence of the energies give~\eqref{eq:gauss} for $f$, with $K_s^+$ in place of $K_s$ when $f\ge0$.
\end{proof}

\section{Logarithmic inequalities, and sharpness in Gauss space}\label{sec:logs}

At $s=0$ the formulas for $K_s^+$ and $K_s$ give $K_0^+=K_0=1$, and the two sides of each gradient inequality of Theorems~\ref{thm:gradient} and~\ref{thm:gauss} are equal.
The right derivative of $K_s$ at zero is smaller than that of $K_s^+$ by $\pi$.

Differentiating the gradient inequalities in $s$ at $s=0$ gives the logarithmic inequalities of Theorem~\ref{thm:log} below.
Beckner~\cite[Section~2, (10)]{Beckner} describes this method, the differentiation of a parameter-dependent inequality
at the value of the parameter where it becomes an equality, and obtains the logarithmic uncertainty inequality
from Pitt's inequality by this method, with a reference to~\cite{Beckner95}.

\subsection{The logarithmic inequality}
In the Euclidean setting $\mu$ is Lebesgue measure on $\R^n$ and $G=|\nabla f|^2$.
In the Gaussian setting $\mu=\gamma_n$ and $G=\sum_{i:a_i>0} a_i|\partial_i f|^2$,
with weights $a_i\ge0$ and $W=\sum_ia_iN_i$ as in Section~\ref{sec:gauss}.
We interpret each derivative in $G$ in the weak sense.

Write $\rho_f$ for the spectral measure of $f$, given by the image
of $|\widehat f|^2\dif\xi$ under $\xi\mapsto|\xi|^2$ or by masses
$|f_\alpha|^2$ at $\lambda_\alpha$, respectively.

Set $B=f^2$ and $0\log0=0$. We take $G\log(G/B)$ to be zero for $G=0$ and
$+\infty$ for $G>0=B$.

\begin{theorem}\label{thm:log}
In either setting, let $f\in L^2(\mu)$ be real with $\int\lambda^{1+\delta}\dif\rho_f<\infty$
for some $\delta>0$. With $\ga$ denoting Euler's constant,
\begin{equation}\label{eq:log}
 \int G\log(G/f^2)\dif\mu
 \le \int\lambda\log\lambda\dif\rho_f(\lambda)+L\int G\dif\mu,\qquad
 L=\pi+2\ga+2\log2.
\end{equation}
For $f\ge0$ one may replace $L$ by $L_+=2\ga+2\log2$.
Each constant is sharp in every dimension, in the Gaussian setting provided some
$a_i>0$.
\end{theorem}

The proof that follows gives the inequalities.
Sharpness is proved in Section~\ref{sec:logsharp} in the Gaussian setting and in Section~\ref{sec:eucllogsharp} in the Euclidean one.

\begin{proof}[Proof of the inequalities in Theorem~\ref{thm:log}]
At $s=0$ both sides of the two gradient inequalities, for signed and for nonnegative functions, equal $\int G\dif\mu=\int\lambda\dif\rho_f$.
This equality is Plancherel's theorem in the Euclidean setting, and the identity $\int G\dif\gamma_n=\Q_0^W(f)$
of Section~\ref{sec:gauss} in the \mbox{Gaussian}~setting.

Fix $s'$ with $0<s'<\min(\delta,1/2)$, and let $0<s\le s'$.
Since $\rho_f$ is a finite measure and $\lambda^{1+s}\le1+\lambda^{1+\delta}$, the integral $\int\lambda^{1+s}\dif\rho_f$ is finite.
So $f$ belongs to $H^{1+s}(\R^n)$, or to the form domain of $W^{1+s}$, and
Theorem~\ref{thm:gradient} or Theorem~\ref{thm:gauss} applies to $f$ at each such $s$.

To take right derivatives restrict first to $G>0$ and $f\ne0$.
The integrands on the left vanish almost everywhere on the complement.
Indeed they are zero where $G=0$. The set where $G>0=f$ has measure zero, because there the integrand of the gradient inequality at $s'$ is $+\infty$ while its integral is finite.

With $t=G/f^2$ the integrand on the left is $Gt^s$, and its difference quotient in $s$ at zero is $G(t^s-1)/s$. For $t\ge1$ the quotient
$(t^s-1)/s$ is nonnegative and bounded above by $(t^{s'}-1)/s'$ for
$0<s<s'$, because $s\mapsto t^s$ is convex. After multiplication by $G$ this bound is at most $G^{1+s'}|f|^{-2s'}/s'$, which
is integrable by Theorem~\ref{thm:gradient} or
Theorem~\ref{thm:gauss} at $s=s'$.

For $0<t<1$ the quotient $(t^s-1)/s$ is negative, and by the same convexity it is at least its limit $\log t$ as $s\downarrow0$.
So the absolute value
after multiplication is at most $-G\log t=f^2\cdot(-t\log t)\le f^2/e$, since $-t\log t\le1/e$ on $(0,1)$, and $f^2$ is integrable.

The bounds of the last two paragraphs do not depend on $s$. By dominated convergence, as $s\downarrow0$,
\[
 \int G\,\frac{t^s-1}{s}\dif\mu\longrightarrow\int G\log(G/f^2)\dif\mu ,
\]
and the limit is finite.

For the spectral integral use the same bounds as for the gradient integral, with $G=\lambda$
and denominator one. For $\lambda\ge1$ the quotient $\lambda(\lambda^s-1)/s$ lies between zero and $\lambda^{1+s'}/s'$,
which is integrable for $\rho_f$.
For $0<\lambda<1$ its absolute value is at most $-\lambda\log\lambda\le1/e$, and $\rho_f$ is finite.
By dominated convergence $\int\lambda(\lambda^s-1)/s\dif\rho_f$ tends to $\int\lambda\log\lambda\dif\rho_f$ as $s\downarrow0$.

Now subtract the equality at $s=0$ from the gradient inequality at $s$ and divide by $s$. For $0<s<s'$ the division gives
\[
 K_s\int G\,\frac{t^s-1}{s}\dif\mu+\frac{K_s-1}{s}\int G\dif\mu
 \le\int\lambda\,\frac{\lambda^s-1}{s}\dif\rho_f .
\]

Let $s\downarrow0$. Then $K_s\to1$, and $(K_s-1)/s$ tends to the right derivative $K'_0$, computed below.
With the two limits given by dominated convergence we obtain
\[
 K'_0\int G\dif\mu+\int G\log(G/f^2)\dif\mu
 \le \int\lambda\log\lambda\dif\rho_f ,
\]
with $(K^+)'_0$ in place of $K'_0$ for $f\ge0$.

Write $\psi=\Gamma'/\Gamma$. We have $K_0^+=1$ and
$\log K_s^+=2\log\Gamma(1/2+s)-\log\pi-2s\log(1/2+s)$.
With $\psi(1/2)=-\ga-2\log2$ these two equalities give $(K^+)'_0=2\psi(1/2)+2\log 2=-L_+$.
Since $K_s=(1-\sin(\pi s))K_s^+$, we get $K'_0=-L_+-\pi=-L$.

With $K'_0=-L$ the last display is~\eqref{eq:log}, after the term $L\int G\dif\mu$ is moved to the right side.
For $f\ge0$ it is~\eqref{eq:log} with $L_+$ in place of $L$, because $(K^+)'_0=-L_+$.
\end{proof}

\subsection{Hermite coefficients of powers}\label{sec:hermite}
For the number operator $N$ on the Gaussian line, powers give sharpness
in Theorems~\ref{thm:gauss} and~\ref{thm:log}.
For $1/2<\beta<2$ consider the odd, even and right half-line powers
\[
 f_o(x)=\sgn(x)|x|^\beta,\qquad f_e(x)=|x|^\beta,\qquad
 f_r(x)=x_+^\beta=(f_o(x)+f_e(x))/2.
\]
Their weak derivatives lie in $L^2(\gamma_1)$.

If a real $f$ and
its weak derivative belong to $L^2(\gamma_1)$, Gaussian
integration by parts gives
$\int f'h_k\dif\gamma_1=\sqrt{k+1}\int f h_{k+1}\dif\gamma_1$.
One may first cut off $h_k$ outside $[-R,R]$ with uniformly bounded
cutoff derivative and pass to the limit by Cauchy--Schwarz. Thus
\begin{equation}\label{eq:derivative}
 \Q_s^N(f)=\sum_{k\ge0}(k+1)^s
              \left|\int f'h_k\dif\gamma_1\right|^2 .
\end{equation}

Write $\mathfrak m_d=\E|Z|^d=2^{d/2}\Gamma((1+d)/2)/\sqrt\pi$ for $d>-1$,
and $(t)_m=t(t+1)\cdots(t+m-1)$ with $(t)_0=1$.
The value of $\mathfrak m_d$ is a gamma integral: take $x^2/2$ as the variable in $\E|Z|^d=\sqrt{2/\pi}\int_0^\infty x^de^{-x^2/2}\dif x$.

The derivative of $f_o$ has only even Hermite coefficients and that
of $f_e$ only odd ones. With $\iota$ indicating the parity of the
Hermite indices of $f'$, we have
\begin{equation}\label{eq:hermite}
 \left|\int f'h_{2m+\iota}\dif\gamma_1\right|^2
 =d_f\,\frac{(t)_m^2}{m!(b)_m},\qquad
 \begin{array}{c|cccc}
 f&\iota&b&t&d_f\\ \hline
 f_o&0&1/2&(1-\beta)/2&\beta^2\mathfrak m_{\beta-1}^2\\
 f_e&1&3/2&1-\beta/2&\beta^2\mathfrak m_\beta^2
 \end{array}
\end{equation}

To verify the first row of~\eqref{eq:hermite}, for $0<c<1/2$ expand
$\E |Z|^{-2c}\exp(yZ-y^2/2)$ using
$|Z|^{-2c}=\int_0^\infty r^{c-1}e^{-rZ^2}\dif r/\Gamma(c)$.
At fixed $r$, completing the square shows that the normal expectation of the exponential factors is
$(1+2r)^{-1/2}\exp(-y^2r/(1+2r))$. Under the probability measure
\[
 \frac{r^{c-1}(1+2r)^{-1/2}}{\Gamma(c)\mathfrak m_{-2c}}\dif r
\]
the variable $V=2r/(1+2r)$ has the beta law with parameters $c,1/2-c$. Since $y^2r/(1+2r)=y^2V/2$, we obtain
\begin{align*}
 \E|Z|^{-2c}\exp(yZ-y^2/2)
 &=\frac1{\Gamma(c)}\int_0^\infty r^{c-1}(1+2r)^{-1/2}\exp(-y^2r/(1+2r))\dif r
 =\mathfrak m_{-2c}\,\E e^{-y^2V/2},\\
 \E e^{-y^2 V/2}
 &\by{series}=\sum_{m\ge0}\frac{(-y^2/2)^m}{m!}\E V^m
 \by{beta}=\sum_{m\ge0}\frac{(-y^2/2)^m(c)_m}{m!(1/2)_m}.
\end{align*}
The factor $\mathfrak m_{-2c}$ is the total mass of $r^{c-1}(1+2r)^{-1/2}\dif r/\Gamma(c)$, the value of the first line at $y=0$.

On bounded $y$-intervals the generating
function and any fixed derivative in $y$ have an integrable majorant after
multiplication by $|x|^{-2c}$, of the form
$C|x|^{-2c}(1+|x|)^C e^{C|x|}$ relative to $\gamma_1$.
So the derivatives in $y$ at $y=0$ may be taken under the expectation.

By the generating function, the $k$th derivative of $e^{yx-y^2/2}$ in $y$ at $y=0$ is $\sqrt{k!}\,h_k(x)$.
Compare coefficients of $y^{2m}$ and use $(2m)!=4^m m!(1/2)_m$ to get
\[
 \int |x|^{-2c}h_{2m}(x)\dif\gamma_1(x)
 =(-1)^m \mathfrak m_{-2c}(c)_m/\sqrt{m!(1/2)_m}.
\]

Both sides of the identity just displayed are analytic in $c$ on the half-line $c<1/2$:
the left side is a finite combination of the moments $\mathfrak m_{2j-2c}$ with $0\le j\le m$.
They agree for $0<c<1/2$, so they agree for every $c<1/2$.

Apply the identity at $c=(1-\beta)/2$, where $|x|^{-2c}=|x|^{\beta-1}=f_o'(x)/\beta$. Squaring, we obtain
\[
 \left|\int f_o'h_{2m}\dif\gamma_1\right|^2
 =\beta^2\mathfrak m_{\beta-1}^2\,\frac{((1-\beta)/2)_m^2}{m!(1/2)_m},
\]
which is the first row of~\eqref{eq:hermite}.

For the second row apply the identity at $c=-\beta/2$, where $|x|^{-2c}=f_e(x)$, to the $h_{2m+2}$ coefficient of $f_e$.
By Gaussian integration by parts with $k=2m+1$, the $h_{2m+1}$ coefficient of $f_e'$ is $\sqrt{2m+2}$ times this coefficient. Squaring, we obtain
\begin{align*}
 \left|\int f_e'h_{2m+1}\dif\gamma_1\right|^2
 &\by{parts}=(2m+2)\left|\int f_eh_{2m+2}\dif\gamma_1\right|^2
 \by{identity}=(2m+2)\mathfrak m_\beta^2\frac{(-\beta/2)_{m+1}^2}{(m+1)!(1/2)_{m+1}}\\
 &\by{first factors}=\beta^2\mathfrak m_\beta^2\frac{(1-\beta/2)_m^2}{m!(3/2)_m},
\end{align*}
as in the second row of~\eqref{eq:hermite}.

\subsection{Sharpness of the truncation, interaction and gradient constants in Gauss space}\label{sec:gausssharp}
Fix $0<s\le1$, $\nu=1/2+s$. For $\nu<\beta<2$ the gradient integral
of the odd and of the even power is
\[
 P_\beta=\beta^{2+2s}\mathfrak m_{2\beta-2-2s}\sim
       \frac{\nu^{2+2s}}{\sqrt{2\pi}(\beta-\nu)}
       \qquad(\beta\downarrow\nu).
\]
The equality holds because $|f'|^{2+2s}|f|^{-2s}=\beta^{2+2s}|x|^{2\beta-2-2s}$ for either parity.
The asymptotic equality holds because
$\mathfrak m_{2\beta-2-2s}=2^{\beta-1-s}\Gamma(\beta-\nu)/\sqrt\pi$, with $(\beta-\nu)\Gamma(\beta-\nu)\to1$ and ${2^{\nu-1-s}=2^{-1/2}}$.

By~\eqref{eq:hermite}, for $m\ge1$ the term of~\eqref{eq:derivative} with $k=2m+\iota$ is
\begin{align*}
 (2m+\iota+1)^s\,d_f\,\frac{(t)_m^2}{m!(b)_m}
 &=\frac{d_f\,\Gamma(b)}{\Gamma(t)^2}\,(2m+\iota+1)^s\,
      \frac{\Gamma(m+t)^2}{\Gamma(m+1)\Gamma(m+b)}\\
 &\by{Stirling}=\frac{d_f\,2^s\Gamma(b)}{\Gamma(t)^2}
      m^{-1-(\beta-\nu)}\big(1+O_s(1/m)\big).
\end{align*}
The first equality uses $(t)_m=\Gamma(m+t)/\Gamma(t)$, $(b)_m=\Gamma(m+b)/\Gamma(b)$ and $m!=\Gamma(m+1)$.
For the second, $(2m+\iota+1)^s=2^sm^s(1+O_s(1/m))$, and, uniformly near $\beta=\nu$, Stirling's ratio estimate gives
${\Gamma(m+t)^2}/{[\Gamma(m+1)\Gamma(m+b)]}=m^{2t-b-1}{(1+O_s(1/m))}$.
The exponents add to $s+2t-b-1=-1-(\beta-\nu)$, because $2t-b=1/2-\beta$.
The term $m=0$ stays bounded.

In the first row of~\eqref{eq:hermite}, $t=(1-\beta)/2$ tends to zero as $\beta\downarrow\nu$ when $\nu=1$. The entire reciprocal gamma function
vanishes at $t=0$, so the estimate for $m\ge1$ includes $\nu=1$.
In the second row $t=1-\beta/2$ stays positive.

Since $\sum_{m\ge1}m^{-1-\eps}=1/\eps+O(1)$ as $\eps\downarrow0$,
we obtain, for either row of~\eqref{eq:hermite},
\[
 \lim_{\beta\downarrow\nu}\frac{\Q_s^N(f)}{P_\beta}
 \by{limits}=\frac{\sqrt{2\pi}\,2^s\Gamma(b)}{\nu^{2+2s}}
   \left.\frac{d_f}{\Gamma(t)^2}\right|_{\beta=\nu}.
\]
Substitute the normal moments $\mathfrak m_{\nu-1}^2=2^{\nu-1}\Gamma(\nu/2)^2/\pi$ and
$\mathfrak m_\nu^2=2^\nu\Gamma((1+\nu)/2)^2/\pi$, and the values $\Gamma(1/2)=\sqrt\pi$ and $\Gamma(3/2)=\sqrt\pi/2$ of $\Gamma(b)$.
In each row the powers of $2$ combine to $4^s$.
The substitution gives the first equality in each of~\eqref{eq:odd} and~\eqref{eq:even} below, where $\sigma=\sin(\pi s)$.

For the second equalities, the reflection formula gives
\[
 \frac1{\Gamma((1-\nu)/2)}=\frac{\Gamma((1+\nu)/2)\cos(\pi\nu/2)}{\pi},\qquad
 \frac1{\Gamma(1-\nu/2)}=\frac{\Gamma(\nu/2)\sin(\pi\nu/2)}{\pi}.
\]
The duplication formula gives $\Gamma(\nu/2)\Gamma((1+\nu)/2)=2^{1-\nu}\sqrt\pi\,\Gamma(\nu)$.
Finally $2\cos^2(\pi\nu/2)=1-\sigma$ and $2\sin^2(\pi\nu/2)=1+\sigma$, since $\cos(\pi\nu)=-\sigma$, and the powers of $2$ combine to $2^{2s}\cdot2^{2-2\nu}=2$. Thus
\begin{align}
 \lim_{\beta\downarrow\nu}\Q_s^N(f_o)/P_\beta
 &\by{\eqref{eq:hermite}}=\left(\frac2\nu\right)^{2s}
   \frac{\Gamma(\nu/2)^2}{\Gamma((1-\nu)/2)^2}
    \by{gamma}=(1-\sigma)K_s^+,\label{eq:odd}\\
 \lim_{\beta\downarrow\nu}\Q_s^N(f_e)/P_\beta
 &\by{\eqref{eq:hermite}}=\left(\frac2\nu\right)^{2s}
   \frac{\Gamma((1+\nu)/2)^2}{\Gamma(1-\nu/2)^2}
    \by{gamma}=(1+\sigma)K_s^+.\label{eq:even}
\end{align}
At $\nu=1$ the right side of~\eqref{eq:odd} is zero, because $1/\Gamma$ vanishes at $0$.

By orthogonality the energy of $f_r$ is a quarter of
the sum of the odd and even energies. The gradient integral is $P_\beta/2$.
Thus $\Q_s^N(f_r)/(P_\beta/2)$ tends to
$K_s^+$, also at $s=1/2$ and $s=1$.

For $0<s<1/2$ the odd power proves sharpness for the signed gradient
and the modulus.
By~\eqref{eq:odd} the quotient $\Q_s^N(f_o)/P_\beta$ tends to $(1-\sigma)K_s^+=K_s$, the coefficient of~\eqref{eq:gauss}.
Since $|f_o|=f_e$, by~\eqref{eq:odd} and~\eqref{eq:even} the quotient $\Q_s^N(|f_o|)/\Q_s^N(f_o)$ tends to $(1+\sigma)/(1-\sigma)$, the constant for the modulus in Theorem~\ref{thm:gauss}.

The reflection of $f_r$ is $(f_e-f_o)/2$, so $f_r(x)+f_r(-x)=f_e(x)$ and $f_r(x)-f_r(-x)=f_o(x)$.
By polarization, the interaction of $f_r$ and its reflection is a quarter of $\Q_s^N(f_e)-\Q_s^N(f_o)$.
Normalized by the common energy, it equals
\[
 \frac{\Q_s^N(f_e)-\Q_s^N(f_o)}{\Q_s^N(f_e)+\Q_s^N(f_o)} .
\]
The ratio tends to $\sigma=\sin(\pi s)$, giving the sharp constants
for pairs and for families of disjoint pieces. The function $f_r(x)-\sigma f_r(-x)$ gives the positive-part constant,
as $u_\beta-\sigma v_\beta$ does in Section~\ref{sec:sharp}.

At $s=1/2$, $x$ has finite energy and $|x|$ has infinite energy
by the second row of~\eqref{eq:hermite} at $\beta=1$, where the terms
of~\eqref{eq:derivative} with $k=2m+1$ are of order $1/m$. By parity $x_+$ also has infinite energy.
Thus $|x|$ and $x_+$ give Gaussian analogues of the examples at $s=1/2$ in Section~\ref{sec:threehalves}.

\subsection{Sharpness of the logarithmic constants in Gauss space}\label{sec:logsharp}
In this subsection and the next, $\|\cdot\|_2$ is the norm of $L^2(\gamma_1)$ for a function on the Gaussian line,
and the norm of $L^2(\R)$ for the cutoff $\zeta$ and for the paths $U_T(f)$.

Let $f$ be the odd or the even power of Section~\ref{sec:hermite}, with $\beta=1/2+\eps$. We compute the spectral integral of~\eqref{eq:log} and then the logarithmic integral on its gradient side, each divided by $\|f'\|_2^2$, and let $\eps\downarrow0$. Let $M$ have the probability distribution on $m$
obtained by dividing the squares in~\eqref{eq:hermite} by $\|f'\|_2^2$.

For either row of~\eqref{eq:hermite}, $b-2t=\eps$. Let $0<\eps<1/2$.
Then $t>0$ and $b-t>0$ in both rows, so the beta law with parameters $t,b-t$ exists.
Let $V$ have this law. Since $b-2t=\eps>0$, the expectation of $(1-V)^{-t}$ is finite.

The expectation
of $(1-V)^{-t}$ gives
\[
 \sum_{m\ge0}\frac{(t)_m^2}{m!(b)_m}
 =\frac{\Gamma(b)\Gamma(b-2t)}{\Gamma(b-t)^2}.
\]
On the left $(1-V)^{-t}=\sum_{m\ge0}(t)_mV^m/m!$ and $\E V^m=(t)_m/(b)_m$, and on the right the expectation is $\B(t,b-2t)/\B(t,b-t)$.

Logarithmic differentiation in $t$ at fixed $b$, followed by the
substitution $b-2t=\eps$, gives
\begin{align*}
 2\E[\psi(M+t)-\psi(t)]
 &\by{law of $M$}=\partial_t\log\sum_{m\ge0}\frac{(t)_m^2}{m!(b)_m}
 =\partial_t\log\frac{\Gamma(b)\Gamma(b-2t)}{\Gamma(b-t)^2}\\
 &\by{derivative}=-2\psi(b-2t)+2\psi(b-t)
 =-2\psi(\eps)+2\psi(b-t).
\end{align*}
In the first equality $\partial_t\log(t)_m=\psi(m+t)-\psi(t)$, and $M$ takes the value $m$ with probability proportional to $(t)_m^2/(m!(b)_m)$.
The differentiated sum converges locally uniformly for $0<t<b/2$
by Stirling's ratio estimate with one extra logarithm.

The normalizing sum diverges as $\eps\downarrow0$ and every fixed
term stays bounded. Hence $M\to\infty$ in probability. The difference
$\log(2m+\iota+1)-\log2-\psi(m+t)$ tends uniformly to zero for $t$
near $b/2$ as $m\to\infty$ and is bounded for all $m\ge0$ there.
Thus by~\eqref{eq:derivative},
\[
 \frac{\int\lambda\log\lambda\dif\rho_f}{\|f'\|_2^2}
 \by{\eqref{eq:derivative}}=\E\log(2M+\iota+1)
 \by{limit}=\log2+\psi(t)-\psi(\eps)+\psi(b-t)+o(1).
\]

For $X\sim\gamma_1$ weight the law of $X$ by $|f'(X)|^2/\|f'\|_2^2$.
Then $X^2/2$ has gamma law with shape $\eps$ and rate one, and the logarithm of a variable with this law has mean $\psi(\eps)$.
Since $|f'(X)|^2/f(X)^2=\beta^2/X^2$, we obtain
\[
 \frac{\int |f'|^2\log(|f'|^2/f^2)\dif\gamma_1}{\|f'\|_2^2}
 =2\log \beta-\log2-\psi(\eps).
\]

In the quotient on the gradient side minus the quotient on the spectral side the two terms $\psi(\eps)$ cancel, and the difference is
\[
 2\log\beta-2\log2-\psi(t)-\psi(b-t)+o(1).
\]
As $\eps\downarrow0$ we have $\beta\to1/2$, and $t\to b/2$ and $b-t\to b/2$ because $b-2t=\eps$.
So the difference tends to
$-4\log2-2\psi(b/2)$.
The reflection and duplication formulas for $\psi$, together with $\psi(1/2)=-\ga-2\log2$, give
\[
 \psi(1/4)=-\ga-\frac\pi2-3\log2,\qquad\psi(3/4)=-\ga+\frac\pi2-3\log2 .
\]
For $f_o$, where $b=1/2$, the limit is therefore $-4\log2-2\psi(1/4)=L$.

By reflection,
\[
 \|f_o'\|_2^2=\|f_e'\|_2^2=2\|f_r'\|_2^2.
\]
The logarithmic integral on the gradient side for $f_r$ is half that for either
parity. By orthogonality the spectral integral for $f_r$ is a quarter
of the sum of those for $f_e$ and $f_o$.
The limits for the odd and even powers therefore enter with
equal weights, giving
$-4\log2-\psi(1/4)-\psi(3/4)=L_+$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Completion of the sharpness proofs of Sections~\ref{sec:gausssharp} and~\ref{sec:logsharp}.}
For $0<s\le1$ the powers with $\nu<\beta<2$ have finite energy. For the logarithmic inequality
$\beta=1/2+\eps$ allows any $0<\delta<\eps$ in the moment hypothesis.
So the powers belong to the classes of functions of Theorems~\ref{thm:gauss} and~\ref{thm:log} on the Gaussian line,
and the limits computed above prove sharpness in these classes.

The constants are also sharp on smaller classes of inputs, namely polynomials for the inequalities for signed functions
and smooth nonnegative functions for the inequalities for nonnegative~functions.

Suppose that one of the inequalities of Theorems~\ref{thm:gauss} and~\ref{thm:log} held on the smaller class with a better constant.
Approximate an arbitrary input of its theorem by inputs of the smaller class, and pass to the limit on both sides.
The inequality with the better constant then holds for every input of that theorem, in particular for the powers, which contradicts the limits computed above.

For the signed inequalities take the partial sums of
the Hermite series of the input; they are polynomials. For the
nonnegative inequalities use the smoothing operator of Step~5 of the proof of
Theorem~\ref{thm:gauss}, which preserves nonnegativity; the functions it produces are the positive smoothings of the input.

The right side converges for the partial sums and
for the positive smoothings, the spectral integral $\int\lambda\log\lambda\dif\rho_f$ of~\eqref{eq:log} included.
Indeed each right side is a sum over the Hermite indices that converges absolutely for the input,
the logarithmic one by the moment hypothesis.

The right side for a partial sum of the Hermite series consists of finitely many terms of the sum for the input. The smoothing multiplies each term by a factor between zero and one that tends to one as the smoothing operator tends to the identity.

On the left use lower
semicontinuity for the modulus and the positive part, or Fatou along a subsequence for the
gradients. For logarithms add the square of each approximant divided
by~$e$. The integral of the added term converges by $L^2$ convergence.

The lower semicontinuity is that of the energy under convergence in $L^2(\gamma_1)$, and the modulus and the positive part
are contractions of $L^2(\gamma_1)$.
For the gradients the approximants and their derivatives converge in $L^2(\gamma_1)$, hence almost everywhere along a subsequence.
Fatou's lemma then applies as in Step~5 of the proof of Theorem~\ref{thm:gauss}.
With the added term the logarithmic integrand $G\log(G/B)+B/e$ is nonnegative and lower semicontinuous in $(G,B)$.

Thus polynomials suffice for sharpness in the gradient inequality for signed functions,
in the two truncation bounds and in the logarithmic inequality with the constant $L$. Smooth nonnegative functions suffice for the
gradient inequality with coefficient $K_s^+$ and the logarithmic inequality with constant $L_+$.

For the pair and family bounds of Theorem~\ref{thm:gauss} the tests are the powers themselves.
The power $f_r$ and its reflection are disjoint and belong to the form domain, which is the class of functions of these bounds.

A coordinate with $a_i>0$ suffices for general $W$. For functions of the coordinate $x_i$ alone, each side of an inequality of Theorem~\ref{thm:gauss}
is $a_i^{1+s}$ times the same side for the number operator $N$ on the Gaussian line. In the logarithmic inequality~\eqref{eq:log} each side is $a_i$ times the same side for $N$, plus the term
$a_i\log(a_i)\|f'\|_2^2$, and the two additional terms cancel.

\subsection{Sharpness of the logarithmic constants on Euclidean space}\label{sec:eucllogsharp}
Suppose that~\eqref{eq:log} holds in the Euclidean setting with a constant smaller than $L$ for smooth compactly supported tests on the
line, or with a constant smaller than $L_+$ for the nonnegative ones.

Apply the supposed inequality to $U_T(f)$ of Section~\ref{sec:gauss} with unit weight, where $f$ is one of the
smooth tests on the Gaussian line of Section~\ref{sec:logsharp}.
These tests are polynomials for the constant $L$, and positive smoothings of the powers $f_r$ for the constant $L_+$.
The paths $U_T(f)$ are smooth with compact support, and nonnegative when $f$ is. Take expectations
and divide by $T$.

On the spectral side use~\eqref{eq:transfer}
with multiplier $|z+\xi/T|^2\log|z+\xi/T|^2$.
This form of~\eqref{eq:transfer} comes from the display for $\E|\widehat{U_T(F)}(\xi')|^2$ in Step~2 of the proof of
Theorem~\ref{thm:gauss}, which holds at every frequency $\xi'$.
Integrate that display against $\xi'^2\log\xi'^2$ and substitute $\xi=T(\xi'-z)$.

The multiplier takes both signs, so the exchange of the integrals rests on Fubini's theorem and an integrable bound.
For $T\ge1$ the absolute value of the multiplier is bounded by $C(1+|z|^3+|\xi|^3)$, integrable
against $|\widehat\zeta(\xi)|^2\dif\xi\dif\mu_f(z)$
since the tests have finite or exponentially damped Hermite expansions.
Here $\mu_f$ is the measure $\mu_F$ of~\eqref{eq:mixture} for $F=f$.
By dominated convergence the cubic bound gives the limit $\|\zeta\|_2^2\int z^2\log z^2\dif\mu_f(z)$ as $T\to\infty$.

At $t=Tt'$ the function $U_T(f)$ and its derivative have the joint law of
\[
 \zeta(t')f(X),\qquad \zeta(t')f'(X)Z+T^{-1}\zeta'(t')f(X)
\]
for independent standard normals $X,Z$, as in Step~4 of the proof of Theorem~\ref{thm:gauss}, where the second variable is called $Y$.

Add $\zeta(t')^2f(X)^2/e$ to make the integrand on the gradient side nonnegative.
Apply Fatou's lemma with $t',X,Z$ fixed in the limit.

Fatou's lemma needs that, at each fixed $(t',X,Z)$, the lower limit of the integrand is at least its value with $T^{-1}$ replaced by zero.
Where $\zeta(t')f(X)\ne0$ the integrand converges, because $G\log(G/B)+B/e$ is continuous in $(G,B)$ where $B>0$.
Where $\zeta(t')=0$ the value at the limit is zero and the integrand is nonnegative.
Where $\zeta(t')>0$ and $f(X)=0$ the integrand does not depend on $T$.

The added term integrates to $\|\zeta\|_2^2\|f\|_2^2/e$ for every
$T$, so it cancels.

After division by $\|\zeta\|_2^2$ the spectral limit and the lower
bound from Fatou both contain the summand
\[
 \kappa\|f'\|_2^2,\qquad
 \kappa=\E[Z^2\log Z^2]=2-\ga-\log2 .
\]
Indeed, as noted after~\eqref{eq:mixture}, each index $k$ contributes to $\mu_f$ the mass $|f_k|^2$ times the law of $\sqrt k\, Z$, because $\lambda_k=k$ for unit weight.
In the joint law above the term with $\zeta'$ tends to zero,
leaving $\zeta(t')f'(X)Z$. The two contributions from $\log Z^2$ agree,
\[
 \sum_{k\ge1}k|f_k|^2\,\E[Z^2\log Z^2]
 \by{\eqref{eq:derivative}}=\kappa\|f'\|_2^2
 \by{independence}=\E[|f'(X)|^2 Z^2\log Z^2].
\]

The value of $\kappa$ is the derivative of $\mathfrak m_{2+2s}=2^{1+s}\Gamma(3/2+s)/\sqrt\pi$ at $s=0$.
Since $\mathfrak m_2=1$, this derivative is $\log2+\psi(3/2)$, and $\psi(3/2)=\psi(1/2)+2=2-\ga-2\log2$.

For the term $\int G\dif\mu$ of~\eqref{eq:log} we have
\[
 T^{-1}\E\|(U_T(f))'\|_2^2
 \by{\eqref{eq:transfer} at $s=0$}\longrightarrow
 \|\zeta\|_2^2\|f'\|_2^2 .
\]
As $T\to\infty$ the supposed inequality, divided by $\|\zeta\|_2^2$, gives
\[
 \int|f'|^2\log(|f'|^2/f^2)\dif\gamma_1+\kappa\|f'\|_2^2
 \le\int\lambda\log\lambda\dif\rho_f+\kappa\|f'\|_2^2+L\|f'\|_2^2 ,
\]
with the smaller constant in place of $L$.
The left side is the lower bound from Fatou, in which $\log(|f'(X)|^2Z^2/f(X)^2)$ is the sum of $\log(|f'(X)|^2/f(X)^2)$ and $\log Z^2$, and $\E Z^2=1$.
The first two terms on the right are the spectral limit, in which $\log(kZ^2)$ is the sum of $\log k$ and $\log Z^2$.
The last term comes from the term $\int G\dif\mu$.

The summand $\kappa\|f'\|_2^2$ cancels, and what is left is~\eqref{eq:log} for $f$ on the Gaussian line with the smaller constant. Thus the smaller constant would hold for the smooth tests on the
Gaussian line, contradicting the sharpness proved there.

In dimension $n>1$ suppose in the same way that~\eqref{eq:log} holds with a smaller constant for the smooth compactly supported tests on $\R^n$. Apply the supposed inequality to the product tests $u(x_1)\zeta(x'/T)$ of Section~\ref{sec:sharp}, in which the function $u$ on the line is a smooth test with compact~support.

Put $x'=Ty$, so that the test on $\R^n$ is $u(x_1)\zeta(y)$.
The transverse derivatives then tend to zero. The spectral integral is computed in the same way as the energy of the product tests was in Section~\ref{sec:sharp}: after division by $T^{n-1}$ it is the integral of the multiplier $\lambda\log\lambda$ at $\lambda=\xi_1^2+|\xi'|^2/T^2$ against $|\widehat u(\xi_1)|^2|\widehat\zeta(\xi')|^2\dif\xi_1\dif\xi'$. Use the cubic bound
for this multiplier, with $\xi_1$ in place of $z$ and $\xi'$ in place of $\xi$.

On the gradient side use Fatou after adding the squared input
divided by $e$.
The cases for Fatou's lemma are those above, with $\zeta(y)$ in place of $\zeta(t')$ and $u(x_1)$ in place of $f(X)$.

In the limit the smaller constant would hold for every smooth compactly supported test $u$ on the line, which was excluded above.
The product tests give sharpness in every dimension.

\section{The gradient and logarithmic inequalities for Hilbert-space valued functions}\label{sec:vectors}

This section extends the signed inequality~\eqref{eq:signed}, its Gaussian form~\eqref{eq:gauss} and the logarithmic inequality~\eqref{eq:log}
to functions with values in a Hilbert space $H$, with the same constants $K_s$~and~$L$.

When $H$ has finite dimension, the proof regards $H$ as a real space, applies the scalar inequalities to $\la Z,f\ra$ for the real inner product and a standard Gaussian vector $Z$ in this space, and averages over $Z$.
The general case follows by projection onto subspaces of finite dimension.

The average of $\la Z,v\ra^2$ is $\|v\|^2$ for every vector $v$, and by convexity the integrand for $f$ is at each point at most the average of those for $\la Z,f\ra$.

\begin{corollary}\label{cor:hilbert}
Let $H$ be a real or complex Hilbert space.
Let $\mu$ be Lebesgue measure on $\R^n$, with $a_i=1$ for every $i$, or let $\mu=\gamma_n$ with weights $a_i\ge0$ and $W=\sum_ia_iN_i$.
For $f\in L^2(\mu;H)$ let $\rho_f$ be the image of $\|\widehat f(\xi)\|^2\dif\xi$ under $\xi\mapsto|\xi|^2$,
or the measure with the masses $\|f_\alpha\|^2$ at $\lambda_\alpha$, respectively.
Here $f_\alpha=\int fh_\alpha\dif\gamma_n$ is the Hermite coefficient of $f$, a vector of $H$.
Set $B=\|f\|^2$ and $G=\sum_{i:a_i>0}a_i\|\partial_if\|^2$.
The integrands $G^{1+s}B^{-s}$ and $G\log(G/B)$ are taken to be $0$ where $G=0$ and $+\infty$ where $G>0=B$.
For $0<s<1/2$ and
$\int\lambda^{1+s}\dif\rho_f<\infty$,
\begin{equation}\label{eq:hilbert}
 K_s\int G^{1+s}B^{-s}\dif\mu\le\int\lambda^{1+s}\dif\rho_f,\qquad
 K_s=\frac{(1-\sin(\pi s))\Gamma(1/2+s)^2}{\pi(1/2+s)^{2s}}.
\end{equation}
Under the moment hypothesis of
Theorem~\ref{thm:log}, the inequality~\eqref{eq:log} holds with $B$ in place of $f^2$.
\end{corollary}

\begin{proof}
\emph{Step 1. The average over $Z$.} Regard $H$ as a real space. In finite dimension apply the scalar
inequalities to $f_Z=\la Z,f\ra$ using the real inner product and
a standard Gaussian vector $Z$ in this space.

Averaging over $Z$ recovers $B$, $G$ and the right sides.
The average of $f_Z^2$ is $B$, and the average of $\sum_{i:a_i>0}a_i|\partial_if_Z|^2$ is $G$.
The average of $\int\lambda^{1+s}\dif\rho_{f_Z}$ is $\int\lambda^{1+s}\dif\rho_f$, and the same identity holds with $\lambda\log\lambda$ in place of $\lambda^{1+s}$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. The spectral measures of the real coordinates.} In the Euclidean setting the identities for $\rho_f$ follow by
Plancherel with a real even multiplier. Take the multiplier bounded first and then pass to the limit
through cut-off multipliers, with the positive and the negative part of $\lambda\log\lambda$ treated separately.

The multiplier is a function of $|\xi|^2$, hence real and even. A real even multiplier is needed when $H$ is complex.
The reason is that the average of $|\widehat{f_Z}(\xi)|^2$ over $Z$ is the sum of $|\widehat u(\xi)|^2$ over the real coordinates $u$ of $f$. For complex $H$ the function $\|\widehat f(\xi)\|^2$ in the definition of $\rho_f$ is this sum plus one more term for each complex coordinate.

For a complex coordinate with real part $u$ and imaginary part $v$,
\[
 |\widehat u+i\widehat v|^2=|\widehat u|^2+|\widehat v|^2+2\operatorname{Im}\bigl(\widehat u\,\overline{\widehat v}\bigr) .
\]
The last term is an odd function of $\xi$, because $u$ and $v$ are real. Its integral against an even multiplier vanishes.

So $\rho_f$ is the sum of the spectral measures of the real coordinates of $f$.
Integrated against $|\xi|^{2+2s}$, this identity is the equality of the two energies noted before Corollary~\ref{cor:complex}.
In the Gaussian setting this identity holds at each index $\alpha$, because the Hermite polynomials are real.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. The hypotheses for $f_Z$.} For each value of $Z$ the function $f_Z$ is a real linear combination of the real coordinates.
It lies in $L^2(\mu)$, and it satisfies the spectral hypothesis of the scalar inequality applied to it,
because $g\mapsto(\int\lambda^{1+s}\dif\rho_g)^{1/2}$ is a seminorm. The same argument holds with $1+\delta$ for the moment hypothesis of Theorem~\ref{thm:log}.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. The two inequalities in finite dimension.} At a fixed point apply Jensen's inequality to
$(G_Z,B_Z)\mapsto B_Z\,\phi(G_Z/B_Z)$, with
$(G_Z,B_Z)=(\sum_i a_i|\partial_i f_Z|^2,f_Z^2)$
over the active coordinates and $\phi(t)=t^{1+s}$ or $t\log t$.
These functions of $(G_Z,B_Z)$ extend lower semicontinuously at $B_Z=0$.
Write $\E_Z$ for the average over $Z$. Then $(\E_Z G_Z,\E_Z B_Z)=(G,B)$ by Step~1.

Where $B>0$ the variable $f_Z$ is centered normal of variance $B$, so $B_Z>0$ for almost every~$Z$.
The weights $B_Z/B$ have average one, and Jensen's inequality for the convex function $\phi$ with these weights gives
\begin{align*}
 B\,\phi(G/B)
 &\by{$\E_ZG_Z=G$}=B\,\phi\Bigl(\E_Z\Bigl[\frac{B_Z}{B}\cdot\frac{G_Z}{B_Z}\Bigr]\Bigr)\\
 &\by{Jensen}\le B\,\E_Z\Bigl[\frac{B_Z}{B}\,\phi\Bigl(\frac{G_Z}{B_Z}\Bigr)\Bigr]
 =\E_Z\bigl[B_Z\,\phi(G_Z/B_Z)\bigr] .
\end{align*}
Where $B=0$ every $B_Z$ is zero. By the extension, $B\,\phi(G/B)$ and $\E_Z[B_Z\,\phi(G_Z/B_Z)]$ are then both $0$ if $G=0$ and both $+\infty$ if $G>0$.

Integrate over $\mu$. For $\phi(t)=t^{1+s}$ the integrands are nonnegative, and
\begin{align*}
 K_s\int G^{1+s}B^{-s}\dif\mu
 &\by{Jensen}\le K_s\int\E_Z\bigl[G_Z^{1+s}B_Z^{-s}\bigr]\dif\mu
 \by{Tonelli}=K_s\,\E_Z\int G_Z^{1+s}B_Z^{-s}\dif\mu\\
 &\by{\eqref{eq:signed} or \eqref{eq:gauss}}\le\E_Z\int\lambda^{1+s}\dif\rho_{f_Z}
 \by{Step 1}=\int\lambda^{1+s}\dif\rho_f .
\end{align*}

For the logarithm add $B_Z/e$ before integrating.
The sum $G_Z\log(G_Z/B_Z)+B_Z/e$ is nonnegative, because $t\log t\ge-1/e$, so Tonelli's theorem exchanges $\E_Z$ and the integral over $\mu$ for this sum.
The added term has the same finite integral on both sides of the exchange,
\[
 \E_Z\int B_Z\dif\mu=\int B\dif\mu<\infty ,
\]
and is subtracted. So
\begin{align*}
 \int G\log(G/B)\dif\mu
 &\by{Jensen}\le\int\E_Z\bigl[G_Z\log(G_Z/B_Z)\bigr]\dif\mu
 \by{Tonelli}=\E_Z\int G_Z\log(G_Z/B_Z)\dif\mu\\
 &\by{\eqref{eq:log}}\le\E_Z\Bigl[\int\lambda\log\lambda\dif\rho_{f_Z}+L\int G_Z\dif\mu\Bigr]
 \by{Step 1}=\int\lambda\log\lambda\dif\rho_f+L\int G\dif\mu .
\end{align*}

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 5. General $H$.} For general $H$
project onto increasing finite dimensional subspaces with dense
union in the separable span of the essential range.
When $H$ is complex, take complex subspaces.
The projections then commute with the Fourier transform and with the Hermite coefficients, so the squared coefficient norms of the projected functions increase to those of $f$.

So the right sides for the projected functions converge to those for $f$.
On the left sides use Fatou's lemma, as in the paragraphs at the end of Section~\ref{sec:logsharp}.
\end{proof}

The first instance of Corollary~\ref{cor:hilbert} replaces the weights by a positive semidefinite matrix.
Let $Q^\top\operatorname{diag}(a_i)Q$ be a positive semidefinite real matrix, with $Q$ orthogonal.
The change of variables $y=Qx$ preserves $\gamma_n$.
So Corollary~\ref{cor:hilbert}, applied in the variables $y$, gives its two inequalities for the operator that is $W$ in these variables.

If $e_i$ are the rows of $Q$, the function $G$ in the original variables is
$\sum_{i:a_i>0}a_i\|\partial_{e_i}f\|^2$. This formula uses only
derivatives along the positive eigenspaces of the matrix.

The second instance is a holomorphic polynomial $f$, with coefficients in a complex $H$, in independent circular
normals $z_j=(x_j+iy_j)/\sqrt2$, where all $x_j$ and $y_j$ are independent standard normals. Give the weight $a_j$ to both $x_j$ and $y_j$.
Since $\partial_{x_j}f=\partial_{z_j}f/\sqrt2$ and
$\partial_{y_j}f=i\partial_{z_j}f/\sqrt2$,
$G=\sum_j a_j\|\partial_{z_j}f\|^2$.

By the Hermite generating function the number operator on the pair is
$-(\partial_{x_j}^2+\partial_{y_j}^2)+x_j\partial_{x_j}+y_j\partial_{y_j}$.
The Laplacian annihilates $z^\alpha$ and the first-order part
multiplies it by $\alpha_j$. Thus $Wz^\alpha=\lambda_\alpha z^\alpha$,
with $\alpha$ indexing the complex variables.

The monomials $z^\alpha$ are orthogonal in $L^2$ of the Gaussian measure, because the law of each $z_j$ is invariant under
rotations of the complex plane.
The squared norm of $z^\alpha$ is $\prod_j\alpha_j!$, because $|z_j|^2$ has the exponential law of mean one, whose $k$th moment is $k!$.

For $f=\sum_\alpha c_\alpha z^\alpha$ with coefficients $c_\alpha\in H$, the spectral measure therefore has the mass
$\|c_\alpha\|^2\prod_j\alpha_j!$ at $\lambda_\alpha$ for each $\alpha$.
With this $G$ and this $\rho_f$ Corollary~\ref{cor:hilbert} gives its two inequalities for $f$.

\subsection{A second bound from sums of independent signs}
Pisier~\cite[(2.3)]{Pisier} used a rotation of two independent Gaussian
vectors to study Riesz transforms. The same paper notes that with the Hilbert transform along
this rotation the gradient of a function is bounded in norm by a constant times the image of the function under an operator. This bound holds in the norm of $L^r(\gamma_n)$ for every $1<r<\infty$, with a constant that depends on $r$. The operator multiplies the projection of the function onto the $m$th Gaussian chaos, $m\ge1$, by $m/\E|\tau_1+\cdots+\tau_m|$,
for independent signs $\tau_i$~\cite[first~Remark, p.~498]{Pisier}.

A rotation with one speed for each weight $a_i$ gives a second bound.
Let
$\tau_{ij}$ be independent signs taking values $\pm1$ with
equal probability and put
\[
 R_\alpha=\sum_i\sqrt{a_i}\sum_{j=1}^{\alpha_i}\tau_{ij} .
\]

For instance, in one coordinate of unit weight, $R_2$ takes the values
$-2,0,2$ with probabilities $1/4,1/2,1/4$. Its variance equals that of the normal law in~\eqref{eq:mixture} for degree two.

Proposition~\ref{prop:signs} below pairs each $R_\alpha$ with the Hermite coefficient $f_\alpha$ of the same index; these coefficients are those of Corollary~\ref{cor:hilbert}, taken in the variables $x_1,\ldots,x_n$ of $\R^n$.

\Needspace{13\baselineskip}
\begin{proposition}\label{prop:signs}
In the Gaussian setting of Corollary~\ref{cor:hilbert}, with the
respective hypotheses of its two inequalities,
\begin{align}
 K_s \mathfrak m_{2+2s}\int G^{1+s}B^{-s}\dif\gamma_n
    &\le\sum_\alpha \|f_\alpha\|^2\E |R_\alpha|^{2+2s},\label{eq:signs}\\
 \int G\log(G/B)\dif\gamma_n
    &\le\sum_\alpha \|f_\alpha\|^2\E[R_\alpha^2\log R_\alpha^2]
                   +(L-\kappa)\int G\dif\gamma_n .\label{eq:signlog}
\end{align}
Here $\mathfrak m_{2+2s}=\E|Z|^{2+2s}$ for a standard normal $Z$,
$L=\pi+2\ga+2\log2$ and $\kappa=2-\ga-\log2$.
\end{proposition}

The inequality~\eqref{eq:signs} implies the Gaussian case of~\eqref{eq:hilbert}.
Indeed $R_\alpha$ is a sum of independent signs with coefficients whose squares add up to $\lambda_\alpha$.
For exponents between $2$ and $3$ the best constant in Khintchine's inequality is the Gaussian one, by Haagerup~\cite[Theorem~B]{Haagerup}. So
\[
 \E|R_\alpha|^{2+2s}\le\mathfrak m_{2+2s}\,\lambda_\alpha^{1+s} .
\]
Hence the right side of~\eqref{eq:signs} is at most $\mathfrak m_{2+2s}\int\lambda^{1+s}\dif\rho_f$, and dividing by $\mathfrak m_{2+2s}$ gives~\eqref{eq:hilbert}.

The two sides of the last display are equal at $s=0$.
Both sides are differentiable in $s$: the left side is a finite sum, because $R_\alpha$ takes finitely many values.
Comparing their right derivatives in $s$ at $s=0$ gives
\begin{align*}
 \E[R_\alpha^2\log R_\alpha^2]
 &=\left.\partial_s\,\E|R_\alpha|^{2+2s}\right|_{s=0}
 \le\left.\partial_s\bigl(\mathfrak m_{2+2s}\lambda_\alpha^{1+s}\bigr)\right|_{s=0}\\
 &=\mathfrak m_2\,\lambda_\alpha\log\lambda_\alpha+\lambda_\alpha\left.\partial_s\mathfrak m_{2+2s}\right|_{s=0}
 =\lambda_\alpha\log\lambda_\alpha+\kappa\lambda_\alpha .
\end{align*}
Here $\mathfrak m_2=1$, and $\left.\partial_s\mathfrak m_{2+2s}\right|_{s=0}=\kappa$ by the computation of $\kappa$ in Section~\ref{sec:eucllogsharp}.
Since $\int G\dif\gamma_n=\sum_\alpha\lambda_\alpha\|f_\alpha\|^2$, the inequality~\eqref{eq:signlog} implies in the same way as~\eqref{eq:signs} the Gaussian case of the logarithmic inequality of Corollary~\ref{cor:hilbert}.

\begin{proof}[Proof of Proposition~\ref{prop:signs}]
\emph{Step 1. The rotation.} For real scalar polynomials use independent $X,Y\sim\gamma_n$
and replace the process in Section~\ref{sec:gauss} by the rotation
\[
 X_i\cos(\sqrt{a_i}t)+Y_i\sin(\sqrt{a_i}t)
 \qquad(1\le i\le n).
\]
At each time the position and velocity have the same joint law
as in Section~\ref{sec:gauss}.

The covariance in coordinate $i$ at the times $t,t'$ is
\[
 \cos(\sqrt{a_i}t)\cos(\sqrt{a_i}t')+\sin(\sqrt{a_i}t)\sin(\sqrt{a_i}t')=\cos(\sqrt{a_i}(t-t')) .
\]
A sign $\tau$ has $\E e^{ix\tau}=\cos x$ for real $x$. So in~\eqref{eq:mixture} the covariance
factor at the times $t,t'$ becomes
\[
 \prod_k\cos(\sqrt{a_k}(t-t'))^{\alpha_k}
 =\prod_k\prod_{j=1}^{\alpha_k}\E e^{i(t-t')\sqrt{a_k}\tau_{kj}}
 \by{independence}=\E e^{i(t-t')R_\alpha} .
\]
The Hermite identity of Step~1 of the proof of Theorem~\ref{thm:gauss} holds for every correlation in $[-1,1]$,
so the negative values of the cosines are covered.

Thus~\eqref{eq:mixture} holds for the rotation with a new measure $\mu_f$,
which puts the mass $\|f_\alpha\|^2$ times the law of $R_\alpha$ for each $\alpha$.
Step~2 of the proof of Theorem~\ref{thm:gauss} uses the process only through~\eqref{eq:mixture}, the law $\gamma_n$ of the position at each time
and the joint measurability of the path.
Hence~\eqref{eq:transfer} holds for the rotation with the new measure $\mu_f$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. The inequality~\eqref{eq:signs} for real polynomials.} For a polynomial $f$ the measure $\mu_f$ has bounded support, so the limit of Step~2 of the proof of Theorem~\ref{thm:gauss} applies.
For the resulting cutoff path $\widetilde U_T(f)$ and $q=2+2s$ we get
\[
 \lim_{T\to\infty} T^{-1}\E\Q_s(\widetilde U_T(f))
 \by{\eqref{eq:transfer}}=\|\zeta\|_2^2\sum_\alpha \|f_\alpha\|^2\E|R_\alpha|^q .
\]

On the gradient side let $P_T$ be the rescaled expected integral of Step~4 of the proof of Theorem~\ref{thm:gauss}, taken for the path $\widetilde U_T(f)$.
The unchanged joint law preserves the lower bound from Fatou of that step.
With~\eqref{eq:signed} applied to each path, as in that step,
\[
 K_s\|\zeta\|_2^2\mathfrak m_q\int G^{1+s}B^{-s}\dif\gamma_n
 \by{Fatou}\le K_s\liminf_{T\to\infty}P_T
 \by{\eqref{eq:signed}}\le\lim_{T\to\infty}T^{-1}\E\Q_s(\widetilde U_T(f)) .
\]
Cancelling $\|\zeta\|_2^2$ gives~\eqref{eq:signs}.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. The inequality~\eqref{eq:signlog} for real polynomials.} At zero $\E R_\alpha^2=\lambda_\alpha$, and
$\left.\partial_s \mathfrak m_{2+2s}\right|_{s=0}=\kappa$ by the computation of $\kappa$ in Section~\ref{sec:eucllogsharp}.
Here $K_0=\mathfrak m_2=1$, and the proof of Theorem~\ref{thm:log} gives $K'_0=-L$ and the dominated convergence for the second line below.
So the three functions of $s$ in~\eqref{eq:signs} have the right derivatives
\begin{align*}
 \left.\partial_s\bigl(K_s\mathfrak m_{2+2s}\bigr)\right|_{s=0}
   &=K'_0\,\mathfrak m_2+K_0\,\kappa=\kappa-L,\\
 \left.\partial_s\int G^{1+s}B^{-s}\dif\gamma_n\right|_{s=0}
   &\by{dominated convergence}=\int G\log(G/B)\dif\gamma_n,\\
 \left.\partial_s\,\E|R_\alpha|^{2+2s}\right|_{s=0}
   &\by{finite sum}=\E[R_\alpha^2\log R_\alpha^2] .
\end{align*}
As in the proof of Theorem~\ref{thm:log}, the right derivatives in~\eqref{eq:signs}
therefore satisfy
\[
 (\kappa-L)\int G\dif\gamma_n+\int G\log(G/B)\dif\gamma_n
 \by{right derivatives}\le\sum_\alpha \|f_\alpha\|^2\E[R_\alpha^2\log R_\alpha^2],
\]
which is equivalent to~\eqref{eq:signlog}.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. Coefficients in a Hilbert space.} The average over $Z$ in the proof of Corollary~\ref{cor:hilbert} extends
\eqref{eq:signs} and~\eqref{eq:signlog} to polynomials with Hilbert
space coefficients, whose values lie in a subspace of finite dimension. The right sides pass through the average, because the average of $G_Z$ is $G$ and, at each index $\alpha$, the squared Hermite coefficient of $f_Z=\la Z,f\ra$ has the average $\|f_\alpha\|^2$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 5. General $f$.} To pass from the partial sums of the Hermite series of $f$ to $f$ use
$\E e^{tR_\alpha}\le e^{t^2\lambda_\alpha/2}$, by
$\cosh x\le e^{x^2/2}$. Integrating the resulting Gaussian tail bound yields
$\E |R_\alpha|^d\le C_d\lambda_\alpha^{d/2}$ for $d>0$,
including the zero-variance case.
So the right side of~\eqref{eq:signs} for the partial sums converges to that for $f$.

Since
$|x^2\log x^2|\le C_\delta(1+|x|^{2+2\delta})$, the moment hypothesis of Theorem~\ref{thm:log}
gives the same convergence for the right side of~\eqref{eq:signlog}.
For the terms on the gradient side take a subsequence along which the functions
and their derivatives in the active coordinates converge almost everywhere and use Fatou,
adding $B/e$ for the logarithm.
\end{proof}

\appendix
\section{A direct proof on the Gaussian line}\label{sec:kernel}

This appendix proves two parts of Theorem~\ref{thm:gauss} for $n=1$ and $W=N$:
the inequality~\eqref{eq:gauss} for real $f$ (Section~\ref{sec:gausslinegradient}), and the first inequality of part~\textup{(i)} (Section~\ref{sec:gausslinemodulus}).

The proof stays on the Gaussian line.
It does not use the Gaussian process of Section~\ref{sec:gauss} or Theorems~\ref{thm:main}, \ref{thm:pieces} and~\ref{thm:gradient}.
From the proofs of Theorems~\ref{thm:gradient} and~\ref{thm:gauss} the direct proof takes single steps, each named where it is used, and it uses the identity~\eqref{eq:derivative}.

The proof repeats the level-crossing argument of Section~\ref{sec:levels}, with the kernel $J_s$ defined below in place of $c_s|x-y|^{-p}$,
and uses Lemma~\ref{lem:finite} and the proof of Lemma~\ref{lem:cross}.
For $x<y$ this kernel is a positive mixture of products increasing
in $x$ and decreasing in $y$.

Write $\gamma$ for the standard normal density, $N=-\partial_x^2+x\partial_x$
and $d\gamma_1=\gamma(x)\dif x$. In this appendix $\|\cdot\|_2$ is the norm of $L^2(\gamma_1)$, and $\la\cdot,\cdot\ra$, also written $\la\cdot,\cdot\ra_{\gamma_1}$, is its inner product. For $0<s<1/2$, set
$p=1+2s=2\nu$, $q=p+1$, $c_s=4^s\Gamma(\nu)/\sqrt\pi$ and
$d_s=\Gamma(1-s)/s$.

For $t>0$ consider a centered Gaussian pair with unit variances
and correlation $r=e^{-t}$. Its density $\varrho_t$ with respect to
$dx\dif y$ is
\[
 \varrho_t(x,y)=\frac{1}{2\pi\sqrt{1-r^2}}
       \exp\left(-\frac{x^2+y^2-2rxy}{2(1-r^2)}\right).
\]
Define
\[
 J_s(x,y)=\int_0^\infty t^{-1-s}e^{-t}\varrho_t(x,y)\dif t .
\]

\begin{lemma}\label{lem:mehler}
For $v\ge0$ put $A_v(x)=\int_0^\infty z^v\gamma(z-x)\dif z$. Each $A_v$ is positive and increasing, and for $x<y$
\[
 J_s(x,y)=\frac{1}{\Gamma(1+s)}\int_0^\infty A_v(x)A_v(-y)\,\frac{v^s\dif v}{\Gamma(1+v)} .
\]
Moreover
\begin{equation}\label{eq:mehler}
 J_s(x,y)\le c_s\left(\int_x^y\gamma(u)^{-1/p}\dif u\right)^{-p}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1. Factorization.} Represent $t^{-1-s}$ as $\int_0^\infty v^s e^{-vt}\dif v/\Gamma(1+s)$.
For smooth compactly supported $f_1,f_2$, the integral formula for $e^{-tN}$
in Step~5 of the proof of Theorem~\ref{thm:gauss} gives
\[
 \iint f_1(x)f_2(y)\varrho_t(x,y)\dif x\dif y
 =\la f_1,e^{-tN}f_2\ra_{\gamma_1}.
\]
The integral against $e^{-(1+v)t}\dif t$ is
$\la f_1,(1+v+N)^{-1}f_2\ra_{\gamma_1}$.

Put
\[
 F_v(x)=\int_0^\infty z^v e^{zx-z^2/2}\dif z .
\]
Differentiating under the integral and integrating by parts, we obtain
\begin{align*}
 F_v''(x)-xF_v'(x)
 &=\int_0^\infty z^{v+1}(z-x)e^{zx-z^2/2}\dif z
  =-\int_0^\infty z^{v+1}\,\partial_z e^{zx-z^2/2}\dif z\\
 &\by{parts}=(1+v)\int_0^\infty z^ve^{zx-z^2/2}\dif z=(1+v)F_v(x).
\end{align*}
The boundary term vanishes at $z=0$ because $v+1>0$, and at infinity because of the factor~$e^{-z^2/2}$.

The equation $F_v''-xF_v'=(1+v)F_v$ is unchanged when $x$ is replaced by $-x$, so $x\mapsto F_v(-x)$ solves it as well.
By the equation at the points $x$ and $-x$,
\begin{align*}
 \frac{d}{dx}\big[F_v'(x)F_v(-x)+F_v(x)F_v'(-x)\big]
 &=F_v''(x)F_v(-x)-F_v(x)F_v''(-x)\\
 &=x\big[F_v'(x)F_v(-x)+F_v(x)F_v'(-x)\big].
\end{align*}
Since $\gamma'(x)=-x\gamma(x)$, the product of $\gamma(x)$ and this bracket has derivative zero, so it does not depend on $x$.
Its value at $x=0$ is $2\gamma(0)F_v(0)F_v'(0)=\Gamma(1+v)$.
The duplication formula gives this value from
$F_v(0)=2^{(v-1)/2}\Gamma((v+1)/2)$ and $F_v'(0)=2^{v/2}\Gamma(v/2+1)$.

We have
\[
 \la f_1,(1+v+N)^{-1}f_2\ra_{\gamma_1}=
 \iint f_1(x)f_2(y)\gamma(x)\gamma(y)
 \frac{F_v(\min(x,y))F_v(-\max(x,y))}{\Gamma(1+v)}\dif x\dif y .
\]
For fixed $v$ this kernel is a constant multiple of the Green kernel of the Ornstein--Uhlenbeck
process, a product of two parabolic cylinder functions~\cite[p.~137]{BS}, as quoted by
Salminen, Vallois and Yor~\cite[Section~5.1]{SVY}.

To prove the formula of the last display, fix $y$.
As a function of $x$, the quotient in that display solves the homogeneous equation $w''-xw'=(1+v)w$ on each side of $y$ and is continuous at $y$.
Its derivative jump at $y$ is
\[
 -\frac{F_v'(y)F_v(-y)+F_v(y)F_v'(-y)}{\Gamma(1+v)}=-\frac1{\gamma(y)},
\]
because $\gamma(y)$ times the numerator is the constant $\Gamma(1+v)$ found above.
Integrating this function against $f_2(y)\dif\gamma_1(y)$
therefore gives a solution of the resolvent equation $(1+v)w+Nw=f_2$.

The solution given by the displayed kernel vanishes at both infinities by the decay of $F_v$
at~$-\infty$. To the right of the support of $f_2$ it is a multiple of $F_v(-x)$, and to the left a multiple of $F_v(x)$.

The integral $\int_0^\infty e^{-(1+v)t} e^{-tN}f_2\dif t$ solves the resolvent equation and
vanishes at both infinities, by integration in time and dominated convergence in
the integral formula for $e^{-tN}$ used above.
That formula gives $\partial_x^ke^{-tN}f_2=e^{-kt}e^{-tN}f_2^{(k)}$, so the derivatives in $x$ may be taken under the integral in $t$, and $\partial_te^{-tN}f_2=-Ne^{-tN}f_2$.

The solution is unique by the maximum principle.
The difference $w$ of two solutions solves the homogeneous equation $w''-xw'=(1+v)w$ and tends to zero at both infinities.
At a positive maximum $w'=0$ and $w''\le0$, so the equation gives $(1+v)w\le0$ there, which is impossible.
A negative minimum is excluded in the same way.
Hence the two solutions agree at every $x$, for every $f_2$.

So for each $x$ the displayed kernel and the one obtained by
integration in time agree for almost every $y$. Both kernels are continuous off the diagonal.
They therefore agree at every point with $x\ne y$, which is the form in which the kernel is used below.

Now $\gamma(x)F_v(x)=\int_0^\infty z^v\gamma(z-x)\dif z=A_v(x)$, and $\gamma$ is even.
Thus $\int_0^\infty e^{-(1+v)t}\varrho_t(x,y)\dif t=A_v(x)A_v(-y)/\Gamma(1+v)$ for $x<y$.
Integrating against $v^s\dif v/\Gamma(1+s)$ gives the formula for $J_s$.

The function $A_v$ is increasing by translation, so $y\mapsto A_v(-y)$ is decreasing.
At $v=0$, $A_0$ is the normal distribution function.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. The off-diagonal bound.} For the upper bound let $m=(x+y)/2$, $h=y-x$, $z=|m|h/2$,
$r=e^{-t}$ and $\theta=(1-r)/(1+r)\in(0,1)$. Then $r=(1-\theta)/(1+\theta)$, so
\[
 1+r=\frac2{1+\theta},\qquad 1-r=\frac{2\theta}{1+\theta},\qquad
 \frac{dr}{d\theta}=-\frac2{(1+\theta)^2},\qquad t=\log\frac{1+\theta}{1-\theta}\ge2\theta .
\]
The inequality holds because $\log((1+\theta)/(1-\theta))=2(\theta+\theta^3/3+\theta^5/5+\cdots)$.

Since $x=m-h/2$ and $y=m+h/2$, we have $x^2+y^2=2m^2+h^2/2$ and $xy=m^2-h^2/4$, so $x^2+y^2-2rxy=2m^2(1-r)+h^2(1+r)/2$. Hence
\begin{align*}
 \frac{-dr}{\sqrt{1-r^2}}
 &=\frac{2\dif\theta}{(1+\theta)^2}\cdot\frac{1+\theta}{2\sqrt\theta}
  =\frac{\dif \theta}{(1+\theta)\sqrt \theta},\\
 \frac{x^2+y^2-2rxy}{2(1-r^2)}
 &=\frac{m^2}{1+r}+\frac{h^2}{4(1-r)}
   =\frac{m^2}2+\frac{h^2}8+\frac{m^2\theta}2+\frac{h^2}{8\theta}.
\end{align*}

Write the integral for $J_s$ in the variable $\theta$, with $e^{-t}\dif t=-dr$ and $e^{-m^2/2-h^2/8}/(2\pi)=\sqrt{\gamma(x)\gamma(y)}/\sqrt{2\pi}$.
In this integral bound $1/(1+\theta)$ by one, extend to
$\theta>0$ and set $b=h^2/(8\theta)$. Then
\begin{align*}
 J_s(x,y)&\by{$r=e^{-t}$}=
 \frac{\sqrt{\gamma(x)\gamma(y)}}{\sqrt{2\pi}}
 \int_0^1 t^{-1-s}e^{-h^2/(8\theta)-m^2\theta/2}\frac{\dif \theta}{(1+\theta)\sqrt\theta}\\
 &\by{$t\ge2\theta$}\le
 \frac{\sqrt{\gamma(x)\gamma(y)}}{2^{1+s}\sqrt{2\pi}}
 \int_0^\infty \theta^{-1-\nu}e^{-h^2/(8\theta)-m^2\theta/2}\dif \theta\\
 &\by{$b=h^2/(8\theta)$}= c_s h^{-p}\sqrt{\gamma(x)\gamma(y)}\,\Phi_\nu(z),\\
 \Phi_\nu(z)&=\Gamma(\nu)^{-1}
      \int_0^\infty b^{\nu-1}e^{-b-z^2/(4b)}\dif b .
\end{align*}
In the second line $t^{-1-s}\le(2\theta)^{-1-s}$ and $\theta^{-1-s}\theta^{-1/2}=\theta^{-1-\nu}$.
The constant in the third line is $8^\nu\Gamma(\nu)/(2^{1+s}\sqrt{2\pi})=4^s\Gamma(\nu)/\sqrt\pi=c_s$, and $2\nu=p$.

In the exponent of $\gamma(u)^{-1/p}=(2\pi)^{1/(2p)}e^{u^2/(2p)}$ write
$u^2=m^2+2m(u-m)+(u-m)^2$ and bound $(u-m)^2$ by $h^2/4$.
Integrating the exponential of the resulting affine function gives
\begin{align*}
 \int_x^y\gamma(u)^{-1/p}\dif u
 &\le(2\pi)^{1/(2p)}e^{(m^2+h^2/4)/(2p)}\int_x^ye^{m(u-m)/p}\dif u\\
 &=h(\gamma(x)\gamma(y))^{-1/(2p)}\frac{\sinh(z/p)}{z/p},
\end{align*}
where the quotient at $z=0$ is one.
The equality uses $x^2+y^2=2m^2+h^2/2$ in $(\gamma(x)\gamma(y))^{-1/(2p)}=(2\pi)^{1/(2p)}e^{(x^2+y^2)/(4p)}$.
It suffices to show $\Phi_\nu(z)\le[(z/p)/\sinh(z/p)]^p$,
with equality at zero.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. Comparison of logarithmic derivatives.} For $z>0$ let
$M_\lambda(z)=\int_0^\infty e^{-z\cosh t}\cosh(\lambda t)\dif t$.
Substitute $b=(z/2)e^t$, with $t$ on the whole line, in $\Phi_\nu$ and in its derivative.
Then $b+z^2/(4b)=z\cosh t$ and $db=b\dif t$, and $\int_\R e^{\lambda t-z\cosh t}\dif t=2M_\lambda(z)$ because $\cosh$ is even. So
\begin{align*}
 \Phi_\nu(z)&=\frac{(z/2)^\nu}{\Gamma(\nu)}\int_\R e^{\nu t-z\cosh t}\dif t
  =\frac{2(z/2)^\nu}{\Gamma(\nu)}M_\nu(z),\\
 \Phi_\nu'(z)&=-\frac{z}{2\Gamma(\nu)}\int_0^\infty b^{\nu-2}e^{-b-z^2/(4b)}\dif b
  =-\frac{2(z/2)^\nu}{\Gamma(\nu)}M_{\nu-1}(z).
\end{align*}
Hence
\[
 -\frac{\Phi_\nu'}{\Phi_\nu}
 \by{substitution}=\frac{M_{\nu-1}}{M_\nu}
 \by{$\cosh$}\ge\frac{M_0}{M_1}\by{covariance}\ge\frac z{1+z}
 \by{exponential}\ge\coth(z/p)-p/z.
\]
The first inequality uses monotonicity of
$\cosh(\lambda t)$ in $|\lambda|$. This monotonicity gives $M_{\nu-1}\ge M_0$ for every $\nu$, and $M_\nu\le M_1$ because $0<\nu\le1$.

For the second inequality,
$M_1/M_0$ equals one plus the mean of $\xi=\cosh t-1$ under the
exponential law of rate $z$ reweighted by $[\xi(\xi+2)]^{-1/2}$.
The weight comes from $dt=d\xi/\sqrt{\xi(\xi+2)}$.
It decreases, so its covariance with $\xi$ is nonpositive,
as follows by taking differences of two independent copies.
With $\E$ the expectation under the exponential law, whose mean is $1/z$,
\[
 \frac{M_1}{M_0}
 =1+\frac{\E\bigl[\xi\,[\xi(\xi+2)]^{-1/2}\bigr]}{\E\bigl[[\xi(\xi+2)]^{-1/2}\bigr]}
 \by{covariance}\le1+\E\xi=\frac{1+z}z .
\]

For the last inequality, $p>1$ gives $z/(1+z)\ge(z/p)/(1+z/p)$, while
the inequality ${(z/p)/(1+z/p)}\ge\coth(z/p)-p/z$ is $e^{2z/p}\ge1+2z/p+2(z/p)^2$ rearranged.
Integrating the logarithmic derivative bound from zero to $z$
gives the required bound for $\Phi_\nu$.
\end{proof}

\subsection{The signed gradient inequality on the Gaussian line}\label{sec:gausslinegradient}

For a nonconstant real polynomial $f$ and $g=f'$ put
$\chi(z)=\min(z^2,1)$ and
\[
 L_\delta=\iint g(x)g(y)J_s(x,y)
        \chi((f(y)-f(x))/\delta)\dif x\dif y,\quad
 L_\delta^0=\frac{c_s\delta^{-2s}}{s(1-s)}\int |g|^q\dif\gamma_1.
\]

With $\Phi_\nu\le1$, Step~2 of the proof of Lemma~\ref{lem:mehler} gives the Gaussian bound
\[
 J_s(x,y)\le c_s|x-y|^{-p}\sqrt{\gamma(x)\gamma(y)}\qquad(x\ne y).
\]
By this bound, the absolute convergence of $L_\delta$ follows from the quadratic
cutoff near the diagonal and Gaussian decay at infinity.
Near the diagonal $\chi(z)\le z^2$ and $|f(y)-f(x)|\le|x-y|\max|g|$, with the maximum over the segment from $x$ to $y$.
So the cutoff is at most $|x-y|^2\max|g|^2/\delta^2$ there, and $|x-y|^{2-p}$ is integrable near the diagonal because $p<3$.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 1. The crossing bound.} The proof of Lemma~\ref{lem:cross} applies to the mixture in
Lemma~\ref{lem:mehler}, with $A_v(x)A_v(-y)$ in place of $e^{vx}e^{-vy}$. A nonconstant polynomial has finite level
sets, the level zero included. This finiteness takes the place of the opening step of the proof of Lemma~\ref{lem:cross},
where each preimage is finite because it is compact and discrete.

For each $v$ the two alternating sums of the proof of Lemma~\ref{lem:cross}, now of $\tau_xA_v(x)$ and of $\tau_yA_v(-y)$, are bounded by their endpoint
terms, because $A_v$ is positive and increasing. When the higher crossing is on the left, reflection exchanges
the roles of the increasing and decreasing factors.

Integrating the endpoint bounds over the mixture gives, for every pair of regular levels $a<b$,
\[
 \sum_{f(x)=a,\ f(y)=b}\tau_x\tau_y J_s(x,y)\le\sum_IJ_s(x_I,y_I),
\]
where $I=(x_I,y_I)$ runs over the selected intervals of the proof of Lemma~\ref{lem:cross}.

With $w(z)=|z|^{1/\nu-1}$ and $D(a,b)=\int_a^b w(z)\dif z$ as in Section~\ref{sec:levels},
on each selected interval $I$ we have
\[
 D(a,b)\by{chain rule}=\left|\int_I g\,w(f)\dif x\right|
 \by{H\"older}\le
 \left(\int_I\gamma^{-1/p}\right)^{p/q}
 \left(\int_I |g|^q w(f)^q\dif\gamma_1\right)^{1/q}.
\]
H\"older's inequality is applied to the factors $|g|w(f)\gamma^{1/q}$ and $\gamma^{-1/q}$, with the exponents $q$~and~$q/p$.

By~\eqref{eq:mehler} at the ends of $I$ and by the last display raised to the power $q$,
\[
 J_s(x_I,y_I)\by{\eqref{eq:mehler}}\le c_s\left(\int_I\gamma^{-1/p}\right)^{-p}
 \;\by{H\"older}\le\frac{c_s}{D(a,b)^q}\int_I|g|^qw(f)^q\dif\gamma_1 .
\]
The selected intervals have disjoint interiors and lie in $\{a<f<b\}$. Hence
\begin{align*}
 \sum_{f(x)=a,\ f(y)=b}\tau_x\tau_y J_s(x,y)
 &\le\sum_IJ_s(x_I,y_I)
 \le\frac{c_s}{D(a,b)^q}\sum_I\int_I|g|^qw(f)^q\dif\gamma_1\\
 &\le \frac{c_s}{D(a,b)^q}
       \int_{\{a<f<b\}} |g|^q w(f)^q\dif\gamma_1 .
\end{align*}
We call the inequality between the first member and the last the crossing bound.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. The integral over pairs of levels.} The crossing bound is applied to $L_\delta$ written as an integral over pairs of levels. In this subsection the change of variables $(a,b)=(f(x),f(y))$ runs over the pairs of intervals of monotonicity of the polynomial $f$.
These intervals are finitely many, and so are the critical values. This finiteness takes the place of Sard's theorem.

The two orders of each pair of levels contribute equally to $L_\delta$, because its integrand does not change when $x$ and $y$ are exchanged. The change of variables therefore gives
\[
 L_\delta=2\iint_{a<b}\chi((b-a)/\delta)\sum_{f(x)=a,\ f(y)=b}\tau_x\tau_yJ_s(x,y)\dif a\dif b .
\]

Write the cutoff as $\chi(z)=\int_0^1 2r\,\ind_{\{|z|>r\}}\dif r$, apply the crossing bound to the sum of the last display and use Tonelli's theorem. Then scale the levels by $|f|$, reflecting for $f<0$. In Section~\ref{sec:gradproof} the constant $c_s$ is a prefactor of $L_\delta$. In this appendix $L_\delta$ has no prefactor,
and $c_s$ comes from~\eqref{eq:mehler} through the crossing bound above.
With $T$ the level integral of Lemma~\ref{lem:finite} for levels of either sign, the bound is
\begin{align*}
 L_\delta
 &\by{crossing bound}\le 2c_s\int_{\{f\ne0\}} |g|^q w(f)^q
 \int_0^1 2r\iint_{\substack{a<f(x)<b\\b-a>\delta r}}
             D(a,b)^{-q}\dif a\dif b\dif r\dif\gamma_1\\
 &\by{scaling}=2c_s\int_{\{f\ne0\}}|g|^q|f|^{-2s}\int_0^1 2r\,T(\delta r/|f|)\dif r\dif\gamma_1 .
\end{align*}

The passage to the limit $\delta\downarrow0$ needs the gradient integral of~\eqref{eq:gauss} for the polynomial $f$ to be finite. At a root of multiplicity $k$ the integrand $|g|^q|f|^{-2s}$ is comparable to the power $2k-q>-1$ of the distance to the root, and the Gaussian density ensures integrability at infinity. So $\int|g|^q|f|^{-2s}\dif\gamma_1$ is finite.

As in the proof of~\eqref{eq:levelbound}, the leading term of the bound for $L_\delta$ is $L_\delta^0$. After its subtraction the bounded remainder in
Lemma~\ref{lem:finite} gives
\[
 \limsup_{\delta\downarrow0}(L_\delta-L_\delta^0)
 \by{Lemma~\ref{lem:finite}}\le 2c_s j\int |g|^q |f|^{-2s}\dif\gamma_1
\]
with $j$ from~\eqref{eq:signedfinite}.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 3. Integrals in time.} To compute the limit of $L_\delta-L_\delta^0$ from the definition of $L_\delta$ we write both terms as integrals in $t$ of expectations. For independent standard normals $X,Z$ put
$Y_t=e^{-t}X+\sqrt{1-e^{-2t}}Z$. We have
\[
 L_\delta^0=\int_0^\infty t^{-1-s}
       \E[g(X)^2\chi(\sqrt{2t}\,g(X)Z/\delta)]\dif t
\]
since $\int_0^\infty\min(\lambda t,1)t^{-1-s}\dif t=\lambda^s/(s(1-s))$
for $\lambda\ge0$ and $2^s \mathfrak m_{2s}=c_s$.

The pair $(X,Y_t)$ has the density $\varrho_t$. By the definition of $J_s$ and Fubini's theorem,
which applies because $L_\delta$ converges absolutely,
\[
 L_\delta=\int_0^\infty t^{-1-s}e^{-t}\,
       \E[g(X)g(Y_t)\chi((f(Y_t)-f(X))/\delta)]\dif t .
\]

For $t\le1$ replacing the prefactor $e^{-t}g(X)g(Y_t)$ by $g(X)^2$ costs $O_f(\sqrt t)$
in expectation. By Cauchy--Schwarz and the Hermite series of the polynomial $g$, which is a finite sum,
\begin{align*}
 \E\bigl|e^{-t}g(X)g(Y_t)-g(X)^2\bigr|
 &\by{Cauchy--Schwarz}\le\|g\|_2\bigl(\E|e^{-t}g(Y_t)-g(X)|^2\bigr)^{1/2},\\
 \E|e^{-t}g(Y_t)-g(X)|^2
 &\by{Hermite}=\sum_{k\ge0}\bigl[(1-e^{-t})^2+2e^{-t}(1-e^{-kt})\bigr]|\la g,h_k\ra|^2\\
 &\le t\sum_{k\ge0}(t+2k)|\la g,h_k\ra|^2 .
\end{align*}
The equality uses $\E g(Y_t)^2=\|g\|_2^2$ and $\E g(X)g(Y_t)=\la g,e^{-tN}g\ra$.
The cutoff that multiplies the prefactor lies between zero and one.

To replace the increment $f(Y_t)-f(X)$ by $\sqrt{2t}\,g(X)Z$ in the cutoff, for $2s<\vartheta<1$ use
\[
 |\chi(z'/\delta)-\chi(z/\delta)|\le4|z'-z|^\vartheta/|z|^\vartheta
 \qquad(z\ne0)
\]
by the bound $|\chi(z'/\delta)-\chi(z/\delta)|\le4|z'-z|/|z|$ of Step~3 of the proof of Theorem~\ref{thm:gradient} and $0\le\chi\le1$.

For $t\le1$ the error in
the increment from $\sqrt{2t}\,g(X)Z$ is bounded by
$C_f t(1+|X|+|Z|)^{C_f}$ by Taylor's formula.
Since $Y_t-X=(e^{-t}-1)X+\sqrt{1-e^{-2t}}\,Z$, the formula at $X$ gives
\begin{align*}
 \bigl|f(Y_t)-f(X)-\sqrt{2t}\,g(X)Z\bigr|
 &\le|g(X)|\,\bigl|(e^{-t}-1)X+(\sqrt{1-e^{-2t}}-\sqrt{2t})Z\bigr|\\
 &\quad+\tfrac12\max|f''|\,(Y_t-X)^2 ,
\end{align*}
with the maximum over the segment from $X$ to $Y_t$.
Here $|e^{-t}-1|\le t$, $|\sqrt{1-e^{-2t}}-\sqrt{2t}|\le\sqrt2\,t^{3/2}$ and $(Y_t-X)^2\le4t(X^2+Z^2)$, and $g$ and $f''$ are polynomials.

With the prefactor
$g(X)^2$ the expected error of the cutoffs is $O_{f,\vartheta}(t^{\vartheta/2})$,
since the only negative power needed is $|Z|^{-\vartheta}$.
By the bound for $\chi$ with $z=\sqrt{2t}\,g(X)Z$ and $z'=f(Y_t)-f(X)$, after multiplication by $g(X)^2$ the error of the cutoffs is bounded by
\[
 C_{f,\vartheta}t^{\vartheta/2}
 |g(X)|^{2-\vartheta}|Z|^{-\vartheta}(1+|X|+|Z|)^{C_{f,\vartheta}} .
\]

The difference $L_\delta-L_\delta^0$ is the integral against $t^{-1-s}\dif t$ of
\[
 e^{-t}\,\E[g(X)g(Y_t)\chi((f(Y_t)-f(X))/\delta)]-\E[g(X)^2\chi(\sqrt{2t}\,g(X)Z/\delta)] .
\]
For $t\le1$ the absolute value of the displayed difference is at most $C_{f,\vartheta}\,t^{\vartheta/2}$,
by the two error bounds and because $\sqrt t\le t^{\vartheta/2}$.
For $t>1$ it is at most $2\|g\|_2^2$, by Cauchy--Schwarz and $0\le\chi\le1$.

The function equal to $C_{f,\vartheta}\,t^{\vartheta/2-1-s}$ for $t\le1$ and to $2\|g\|_2^2\,t^{-1-s}$ for $t>1$
is integrable on $(0,\infty)$, because $\vartheta>2s$.
It does not depend on $\delta$, and it dominates the integrand in $t$.

The increments $f(Y_t)-f(X)$ and $\sqrt{2t}\,g(X)Z$ are nonzero almost surely
at fixed positive time since the polynomial is nonconstant and
the joint law has a density. So both cutoffs tend to one almost surely as $\delta\downarrow0$.
By dominated convergence under the expectation, the difference displayed above tends to
$e^{-t}\la g,e^{-tN}g\ra-\|g\|_2^2$ for each $t>0$.

Dominated convergence in $t$ and the integral
$\int_0^\infty t^{-1-s}(1-e^{-t\lambda})\dif t=d_s\lambda^s$ from Step~4 of the proof of Theorem~\ref{thm:gradient} therefore give
\[
 \begin{aligned}
 \lim_{\delta\downarrow0}(L_\delta-L_\delta^0)
 &\by{limit}=\int_0^\infty t^{-1-s}
  (e^{-t}\la g,e^{-tN}g\ra-\|g\|_2^2)\dif t\\
 &\by{Hermite}=-d_s\sum_{k\ge0}(1+k)^s|\la g,h_k\ra|^2
 \by{\eqref{eq:derivative}}=-d_s\Q_s^N(f).
 \end{aligned}
\]

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 4. Comparison and approximation.} Comparing the limit with the upper bound
for $\limsup_{\delta\downarrow0}(L_\delta-L_\delta^0)$ and using
$-2c_sj/d_s=K_s$, from Step~4 of the proof of Theorem~\ref{thm:gradient},
proves~\eqref{eq:gauss} for polynomials
on the line with unit weight.

For an input of finite energy take the partial sums of its Hermite series.
Their energies converge and a subsequence converges almost everywhere
together with the derivatives. The proof above is for nonconstant polynomials, and for a constant partial sum both sides of~\eqref{eq:gauss} vanish.
Fatou's lemma, with the lower semicontinuity of the integrand from Step~5 of the proof of Theorem~\ref{thm:gauss}, gives~\eqref{eq:gauss} throughout the form domain.

\subsection{The modulus bound on the Gaussian line}\label{sec:gausslinemodulus}
If a real $u$ and its weak derivative belong to $L^2(\gamma_1)$,
the identity~\eqref{eq:derivative} and Tonelli give, allowing infinite energies,
\[
 \Q_s^N(u)=\|u'\|_2^2+
     \frac{1}{2d_s}\iint(u'(x)-u'(y))^2J_s(x,y)\dif x\dif y .
\]
To prove this formula, split $1-e^{-(1+k)t}=(1-e^{-t})+e^{-t}(1-e^{-kt})$
for each Hermite index $k$ of the sum~\eqref{eq:derivative}.
By the integral $\int_0^\infty t^{-1-s}(1-e^{-t\lambda})\dif t=d_s\lambda^s$ used in Section~\ref{sec:gausslinegradient}, at $\lambda=1+k$ and at $\lambda=1$,
\begin{align*}
 d_s\Q_s^N(u)
 &\by{\eqref{eq:derivative}}=\sum_{k\ge0}|\la u',h_k\ra|^2\int_0^\infty t^{-1-s}\bigl(1-e^{-(1+k)t}\bigr)\dif t\\
 &\by{split}=d_s\|u'\|_2^2+\int_0^\infty t^{-1-s}e^{-t}\bigl(\|u'\|_2^2-\la u',e^{-tN}u'\ra\bigr)\dif t .
\end{align*}

The integral formula for $e^{-tN}$ gives $\la u',e^{-tN}u'\ra=\iint u'(x)u'(y)\varrho_t(x,y)\dif x\dif y$, and both marginals of $\varrho_t$ are $\gamma_1$. So
\[
 \|u'\|_2^2-\la u',e^{-tN}u'\ra=\frac12\iint(u'(x)-u'(y))^2\varrho_t(x,y)\dif x\dif y .
\]
Integrating this identity against $t^{-1-s}e^{-t}\dif t$ gives the double integral with $J_s$, by the definition of $J_s$.

For a real polynomial $f$ put $g=f'$.
When $f(x)$ and $f(y)$ have opposite signs, taking the modulus
changes the squared difference of the derivatives by $4g(x)g(y)$. Hence
\[
 \Q_s^N(|f|)-\Q_s^N(f)
 =\frac2{d_s}\iint_{\{f(x)f(y)<0\}}g(x)g(y)J_s(x,y)\dif x\dif y .
\]

The integral is absolutely convergent. For $x,y$ near a root
and on opposite sides of it, one integrates $|x-y|^{-p}$ with $p<2$, and elsewhere the
Gaussian bound for $J_s$ of Step~2 of the proof of Lemma~\ref{lem:mehler}, with $\Phi_\nu\le1$, suffices.

Repeat the argument of Section~\ref{sec:gausslinegradient} for the integral of the last display, without the cutoff~$\chi$, which the absolute convergence makes unnecessary.
The pairs of levels are now those with $a<0<b$, and the two orders of each pair contribute equally.

After scaling by $|f(x)|$ the integral over the levels with $a<0<b$ is the extra integral of Step~3 of the proof of Lemma~\ref{lem:finite}.
Its value $\nu^{1-p}\B(\nu,\nu+1)$ is the term added to $j_+$ in~\eqref{eq:signedfinite}.
The crossing bound thus gives
\begin{align*}
 \Q_s^N(|f|)-\Q_s^N(f)
 &\by{levels}=\frac4{d_s}\iint_{a<0<b}\sum_{f(x)=a,\ f(y)=b}\tau_x\tau_yJ_s(x,y)\dif a\dif b\\
 &\by{crossing bound}\le\frac{4c_s}{d_s}\int_{\{f\ne0\}}|g|^qw(f)^q
   \iint_{\substack{a<0<b\\a<f(x)<b}}D(a,b)^{-q}\dif a\dif b\dif\gamma_1\\
 &\by{scaling}=\frac{4c_s}{d_s}\nu^{1-p}\B(\nu,\nu+1)
    \int |g|^q|f|^{-2s}\dif\gamma_1\\
 &\by{\eqref{eq:gauss}}\le \frac{2\sin(\pi s)}{1-\sin(\pi s)}\Q_s^N(f).
\end{align*}
The last inequality uses the signed gradient inequality~\eqref{eq:gauss}
and~\eqref{eq:signedfinite}.
Here~$-\sin(\pi s)\,j_+=\nu^{1-p}\B(\nu,{\nu+1})$ by~\eqref{eq:signedfinite}, and $-2c_sj_+/d_s=K_s^+$ by Step~4 of the proof of Theorem~\ref{thm:gradient}.
So the constant of the third line is $2\sin(\pi s)K_s^+=2\sin(\pi s)K_s/(1-\sin(\pi s))$.

Adding $\Q_s^N(f)$ gives the modulus
bound on polynomials. The partial sums of the Hermite series extend it to the form domain,
because the energy is lower semicontinuous under convergence in $L^2(\gamma_1)$ and the modulus is a contraction of $L^2(\gamma_1)$.

\section{A second proof of the Hardy inequality}\label{sec:dyda}

The proof of Lemma~\ref{lem:hardy} given here does not use the inequalities of Theorem~\ref{thm:gradient}.

We keep the notation of Lemma~\ref{lem:hardy}: $0<s<1/2$, $\nu=1/2+s$, $q=2+2s$, and $V_I$ is the weight
defined before that lemma.

\begin{proof}[Second proof of Lemma~\ref{lem:hardy}]
\emph{Step 1. One interval.} First let $I=(a,b)$ be bounded, take a real $v\in\smooth(I)$, put $\ell=b-a$ and
$\delta_I=(x-a)(b-x)/\ell$.

Dyda's inequality~\cite[Corollary~1.3]{Dyda} holds for real continuous functions $w$ with compact support in an interval, extended by zero, and for exponents in $(0,2)$.

The corollary is stated on the interval $(-1,1)$.
At the exponent $2s$ it reads, for such a function $w_0$ with compact support in $(-1,1)$,
\[
 \frac12\iint_{\R\times\R}\frac{(w_0(r)-w_0(r'))^2}{|r-r'|^{1+2s}}\dif r\dif r'
 \ge\frac{\B(\nu,1-s)}{2s\cdot2^{2s}}\int_{-1}^1\Bigl(\frac1{1+r}+\frac1{1-r}\Bigr)^{2s}w_0(r)^2\dif r .
\]

Let $w$ be such a function with compact support in $I$, and put $w_0(r)=w(x)$ with $x=a+\ell(1+r)/2$.
Then $1/(1+r)+1/(1-r)=\ell/(2\delta_I)$ at the point $x$, and each side of the last display is $(\ell/2)^{2s-1}$ times the same side of the inequality on $I$,
\[
 \frac12\iint_{\R\times\R}\frac{(w(x)-w(y))^2}{|x-y|^{1+2s}}\dif x\dif y
 \ge\frac{\B(\nu,1-s)}{2s\cdot2^{2s}}\int_I\delta_I^{-2s}w^2\dif x .
\]

Applied to $w=v'$, the inequality on $I$ gives
\[
 \Q_s(v)\ge\frac{\Gamma(\nu)^2}{\pi}\int_I \delta_I^{-2s}|v'|^2 .
\]
Here the last equality in~\eqref{eq:space} gives $\Q_s(v)$ as $c_s/(2d_s)$ times the double integral of
$|v'(x)-v'(y)|^2|x-y|^{-1-2s}$, with $c_s=4^s\Gamma(\nu)/\sqrt\pi$ and $d_s=\Gamma(1-s)/s$,
and $(c_s/d_s)\B(\nu,1-s)/(2s\cdot2^{2s})=\Gamma(\nu)^2/\pi$, because $\B(\nu,1-s)=2\Gamma(\nu)\Gamma(1-s)/\sqrt\pi$.

Write $v=\delta_I^\nu\cdot(v/\delta_I^\nu)$. Expanding $|v'|^2$
and integrating the mixed term by parts gives, since $2\nu-2s=1$,
\begin{align*}
 \int_I \delta_I^{-2s}|v'|^2
 &\by{expansion}=\int_I \delta_I\,|(v/\delta_I^\nu)'|^2
   +\int_I\delta_I^{-2s}\big((\delta_I^\nu)'\big)^2(v/\delta_I^\nu)^2
   +\int_I\delta_I^{-2s}(\delta_I^\nu)'\,\delta_I^\nu\,\big((v/\delta_I^\nu)^2\big)'\\
 &\by{parts}=\int_I \delta_I\,|(v/\delta_I^\nu)'|^2
   +\int_I\Big[\delta_I^{-2s}\big((\delta_I^\nu)'\big)^2
        -\big(\delta_I^{-2s}(\delta_I^\nu)'\,\delta_I^\nu\big)'\Big](v/\delta_I^\nu)^2\\
 &\by{product rule}=\int_I \delta_I\,|(v/\delta_I^\nu)'|^2
       +\int_I\frac{-(\delta_I^{-2s}(\delta_I^\nu)')'}{\delta_I^\nu}\,v^2 .
\end{align*}

The first integral in the last line is nonnegative. The potential in the second satisfies
\[
 -\frac{(\delta_I^{-2s}(\delta_I^\nu)')'}{\delta_I^\nu}
 \by{derivatives}=\nu^2 \delta_I^{-q}\big[1-(4-2/\nu)\delta_I/\ell\big]\by{$2<q<3$}\ge \nu^2 V_I .
\]
For $t=(x-a)/\ell$ one has
$t^q+(1-t)^q\le t^2+(1-t)^2=1-2t(1-t)$ and
$4-2/\nu\le2$.
These two inequalities give the second step, because $\delta_I/\ell=t(1-t)$ and $\delta_I^qV_I=t^q+(1-t)^q$.
The first step uses $\delta_I''=-2/\ell$, $(\delta_I')^2=1-4\delta_I/\ell$ and $\nu-1-2s=-\nu$.

For $v\in\smooth(I)$ the last three displays give
\[
 \Q_s(v)\ge\frac{\nu^2\Gamma(\nu)^2}{\pi}\int_IV_I\,v^2
 =\frac{\Gamma(1+\nu)^2}{\pi}\int_IV_I\,v^2 ,
\]
since $\nu\Gamma(\nu)=\Gamma(1+\nu)$.

Affine compression towards the midpoint followed by convolution gives
the bound of the last display for real $H^{1+s}(\R)$ inputs vanishing outside $[a,b]$,
by strong continuity of dilations and Fatou's lemma.

Let a real $f\in H^{1+s}(\R)$ vanish outside $[a,b]$, and let $x_0$ be the midpoint of $I$.
For $0<\lambda<1$ the compressed function $f_\lambda(x)=f(x_0+(x-x_0)/\lambda)$ vanishes outside a compact subset of $I$.
By scaling, $\Q_s(f_\lambda)=\lambda^{-1-2s}\Q_s(f)$.

Convolution with a nonnegative mollifier of integral one multiplies the transform by a function bounded by one in absolute value.
So it does not increase $\Q_s$. For a small radius the convolution of $f_\lambda$ belongs to $\smooth(I)$.

Let $\lambda\uparrow1$ along a sequence, with radii tending to zero, and call the smoothed functions $f_k$.
Dilations are strongly continuous in $L^2$.
Convolution with a nonnegative mollifier of integral one does not increase the $L^2$ norm, and the convolutions of $f$ converge to $f$ in $L^2$ as the radius tends to zero.

So $f_k\to f$ in $L^2$ and, along a subsequence, almost everywhere. Then
\[
 \int_IV_I\,f^2\by{Fatou}\le\liminf_{k\to\infty}\int_IV_I\,f_k^2
 \by{$v=f_k$}\le\frac{\pi}{\Gamma(1+\nu)^2}\liminf_{k\to\infty}\Q_s(f_k)
 \le\frac{\pi}{\Gamma(1+\nu)^2}\,\Q_s(f) .
\]
The last step uses $\Q_s(f_k)\le\lambda^{-1-2s}\Q_s(f)$ and $\lambda\uparrow1$.

If $I$ is a half-line, translate the function inwards by $\eps$,
mollify with radius less than $\eps$ and cut off at infinity.
Translation preserves $\Q_s$, and a nonnegative mollifier of integral one does not increase it.
By Step~5 of the proof of Theorem~\ref{thm:gradient} the cutoff changes the mollified function by $o(1)$ in $H^2$, hence in $H^{1+s}$, as the cutoff radius tends to infinity.

The resulting function is smooth, with compact support in a bounded interval that has the same finite end as the half-line.
Apply the inequality for bounded intervals,
drop the weight at the distant end and pass to the limit as before.
The cutoff radius tends to infinity first and then $\eps\downarrow0$, with Fatou's lemma at each of the two limits.

On the whole line the weight vanishes.

\smallskip
\Needspace{4\baselineskip}
\noindent\emph{Step 2. Cutting at zeros.} For nonnegative $u$ separate any finite collection of
components $I$ as $u_I=u\ind_I$, leaving a nonnegative remainder
in $H^{1+s}$, by Lemma~\ref{lem:cut}.
Each finite end of a component is a zero of $u$, and Lemma~\ref{lem:cut} is applied at these zeros one after another.

The functions $u_I$ and the remainder are nonnegative, and the product of any two of them vanishes.
Two of their supports can touch at a common end, which Lemma~\ref{lem:kernel} allows. By Lemma~\ref{lem:kernel},
all interactions are nonnegative.

Expand $\Q_s(u)$ into the energies of the functions $u_I$ and the remainder and twice their interactions, and drop the interactions and the energy of the remainder. Hence $\Q_s(u)\ge\sum_I\Q_s(u_I)$
over the chosen components.

Apply the interval inequalities to $u_I$ and exhaust
the countable family of components.
All terms are nonnegative, so the inequality for every finite collection gives the inequality for the full sum.
\end{proof}

\section*{Data availability}
This paper has no associated data, and its proofs use no computer calculation.
A Python program accompanies the paper as ancillary files: \texttt{check.py}, the nine parts that it runs, and a README.
It recomputes the constants of the paper and identities between them, and it tests on examples the inequalities that the README names.
The command \texttt{python3 check.py} runs all nine parts.
A second program among the ancillary files, \texttt{check\_numbers.py}, reads the numbers printed in this paper from its \TeX{} source and checks the arithmetic between them.

\nobreak\bigskip


\begin{thebibliography}{99}
\bibitem{AB}
T. Alazard and D. Bresch,
\href{https://arxiv.org/abs/2004.03440v1}{Functional inequalities and strong Lyapunov functionals for free surface flows in fluid dynamics},
\emph{Interfaces Free Bound.} \textbf{26} (2024), 1--30.
\doi{10.4171/IFB/504}. Cited version \arx{2004.03440v1}.

\bibitem{Beckner95}
W. Beckner,
Pitt's inequality and the uncertainty principle,
\emph{Proc. Amer. Math. Soc.} \textbf{123} (1995), 1897--1905.
\doi{10.1090/S0002-9939-1995-1254832-9}.

\bibitem{Beckner}
W. Beckner,
\href{https://arxiv.org/abs/math/0701939v6}{Pitt's inequality and the fractional Laplacian: sharp error estimates},
\emph{Forum Math.} \textbf{24} (2012), 177--209.
\doi{10.1515/form.2011.056}. Cited version \arx{math/0701939v6}.

\bibitem{Bernis}
F. Bernis,
Integral inequalities with applications to nonlinear degenerate parabolic equations,
in \emph{Nonlinear Problems in Applied Mathematics}, SIAM, Philadelphia, PA, 1996, 57--65.

\bibitem{BD}
K. Bogdan and B. Dyda,
\href{https://arxiv.org/abs/0807.1825v1}{The best constant in a fractional Hardy inequality},
\emph{Math. Nachr.} \textbf{284} (2011), 629--638.
\doi{10.1002/mana.200810109}. Cited version \arx{0807.1825v1}.

\bibitem{BS}
A. N. Borodin and P. Salminen,
\emph{Handbook of Brownian Motion -- Facts and Formulae}, 2nd ed.,
Birkh\"auser, Basel, 2002.
\doi{10.1007/978-3-0348-8163-0}.

\bibitem{B90}
G. Bourdaud,
\href{https://www.numdam.org/item/SEDP_1990-1991____A4_0/}{Le calcul fonctionnel dans les espaces de Sobolev},
\emph{S\'eminaire \'Equations aux d\'eriv\'ees partielles (Polytechnique)} (1990--1991), expos\'e no.~4, 18 December 1990, pp.~IV-1--IV-4.

\bibitem{B92}
G. Bourdaud,
\href{https://www.numdam.org/item/PSMIR_1992___1_30_0/}{Le calcul fonctionnel dans les espaces de Sobolev},
\emph{Publ. Inst. Rech. Math. Rennes} (1992), fasc.~1, 30--40.

\bibitem{BK}
G. Bourdaud and M. E. D. Kateb,
Calcul fonctionnel dans l'espace de Sobolev fractionnaire,
\emph{Math. Z.} \textbf{210} (1992), 607--613.
\doi{10.1007/BF02571817}.

\bibitem{BM91}
G. Bourdaud and Y. Meyer,
Fonctions qui op\`erent sur les espaces de Sobolev,
\emph{J. Funct. Anal.} \textbf{97} (1991), 351--360.
\doi{10.1016/0022-1236(91)90006-Q}.

\bibitem{BM}
G. Bourdaud and Y. Meyer,
\href{https://ems.press/content/serial-article-files/38171}{Le calcul fonctionnel sous-lin\'eaire dans les espaces de Besov homog\`enes},
\emph{Rev. Mat. Iberoam.} \textbf{22} (2006), 725--746.
\doi{10.4171/RMI/472}.

\bibitem{CNSC}
M. J. Carro, V. Naibo and M. Soria-Carro,
\href{https://par.nsf.gov/servlets/purl/10530244}{Rellich identities for the Hilbert transform},
\emph{J. Funct. Anal.} \textbf{286} (2024), 110271.
\doi{10.1016/j.jfa.2023.110271}.

\bibitem{CFXYYZ}
Y. Chen, R. L. Frank, J. Xiao, D. Yang, W. Yuan and Y. Zhang,
\href{https://arxiv.org/abs/2611.22706v2}{Sharp fractional capacitary-distance Hardy inequalities},
\arx{2611.22706v2} (2026).

\bibitem{CW}
R. R. Coifman and G. Weiss,
\emph{Transference Methods in Analysis},
CBMS Regional Conf. Ser. in Math. \textbf{31}, Amer. Math. Soc., Providence, RI, 1977.
\doi{10.1090/cbms/031}.

\bibitem{DG}
S. Dipierro and H.-C. Grunau,
\href{https://arxiv.org/abs/1606.03110v2}{Boggio's formula for fractional polyharmonic Dirichlet problems},
\emph{Ann. Mat. Pura Appl.} \textbf{196} (2017), 1327--1344.
\doi{10.1007/s10231-016-0618-z}. Cited version \arx{1606.03110v2}.

\bibitem{Dyda}
B. Dyda,
\href{https://www.impan.pl/shop/en/publication/transaction/download/product/87745}{Fractional Hardy inequality with a remainder term},
\emph{Colloq. Math.} \textbf{122} (2011), 59--67.\newline
\mbox{doi:\nolinkurl{10.4064/cm122-1-6}}.

\bibitem{Haagerup}
U. Haagerup,
\href{https://eudml.org/doc/218383}{The best constants in the Khintchine inequality},
\emph{Studia Math.} \textbf{70} (1981), 231--283 (the first page of the article prints the year 1982).
\doi{10.4064/sm-70-3-231-283}.

\bibitem{HSW}
L. E. Hientzsch, R. Scandone and R. Wegner,
\href{https://arxiv.org/abs/2610.35584v1}{Boundedness and continuity of phase-corrected gradients on Sobolev spaces},
\arx{2610.35584v1} (2026).

\bibitem{INNT}
E. Ignatev, A. I. Nazarov, P. Nichitenko and A. Tursunbaev,
\href{https://arxiv.org/abs/2608.05433v1}{Truncations for fractional Laplacians},
\emph{Russ. J. Math. Phys.} \textbf{33} (2026), 721--725.
\doi{10.1134/S1061920826601187}. Cited version \arx{2608.05433v1}.

\bibitem{KP}
A. Ka\l amajska and J. Peszek,
\href{https://arxiv.org/abs/1104.1967v1}{On some nonlinear extensions of the Gagliardo--Nirenberg inequality with applications to nonlinear eigenvalue problems},
\emph{Asymptot. Anal.} \textbf{77} (2012), 169--196.\newline
\doi{10.3233/ASY-2011-1079}. Cited version \arx{1104.1967v1}.

\bibitem{KLM}
N. J. Kalton and C. Le Merdy,
\href{https://kaltonmemorial.missouri.edu/assets/docs/jot2002.pdf}{Solution of a problem of Peller concerning similarity},
\emph{J. Operator Theory} \textbf{47} (2002), 379--387.

\bibitem{KV84}
N. Krupnik and I. Verbitsky,
The norm of the Riesz projection,
in \emph{Linear and Complex Analysis Problem Book}, Lecture Notes in Math. \textbf{1043}, Springer, Berlin, 1984, 325--327.

\bibitem{LV}
P.-L. Lions and C. Villani,
\href{http://web.archive.org/web/20161020002935id_/http://cedricvillani.org:80/wp-content/uploads/2012/07/001.CRAS_.pdf}{R\'egularit\'e optimale de racines carr\'ees},
\emph{C. R. Acad. Sci. Paris S\'er. I Math.} \textbf{321} (1995), 1537--1541.
Cited from the copy posted by the second author.

\bibitem{Mazya}
V. G. Maz'ja [Maz'ya],
\emph{Sobolev Spaces}, Springer, Berlin, 1985.
\doi{10.1007/978-3-662-09922-3}.

\bibitem{MK}
V. G. Maz'ja [Maz'ya] and A. Kufner,
\href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN365956996_0056/LOG_0010.pdf}{Variations on the theme of the inequality $(f')^2\le 2f\sup|f''|$},
\emph{Manuscripta Math.} \textbf{56} (1986), 89--104.
\doi{10.1007/BF01171035}.

\bibitem{MN}
R. Musina and A. I. Nazarov,
\href{https://arxiv.org/abs/1701.04425v1}{A note on truncations in fractional Sobolev spaces},
\emph{Bull. Math. Sci.} \textbf{9} (2019), 1950001.
\doi{10.1142/S1664360719500012}. Cited version \arx{1701.04425v1}.

\bibitem{Oswald}
P. Oswald,
\href{https://dml.cz/handle/10338.dmlcz/118471}{On the boundedness of the mapping $f\to |f|$ in Besov spaces},
\emph{Comment. Math. Univ. Carolin.} \textbf{33} (1992), 57--66.

\bibitem{Pisier}
G. Pisier,
\href{https://www.numdam.org/item/SPS_1988__22__485_0/}{Riesz transforms: a simpler analytic proof of P.~A. Meyer's inequality},
in \emph{S\'eminaire de Probabilit\'es XXII}, Lecture Notes in Math. \textbf{1321}, Springer, Berlin, 1988, 485--501.
\doi{10.1007/BFb0084154}.

\bibitem{RS}
L. Rodman and I. M. Spitkovsky,
\href{https://arxiv.org/abs/math/0602318v1}{On generalized numerical ranges of quadratic operators},
in \emph{Recent Advances in Matrix and Operator Theory},
Oper. Theory Adv. Appl. \textbf{179}, Birkh\"auser, Basel, 2008, 241--256.\newline
\doi{10.1007/978-3-7643-8539-2_15}. Cited version \arx{math/0602318v1}.

\bibitem{SVY}
P. Salminen, P. Vallois and M. Yor,
\href{https://arxiv.org/abs/math/0612687v1}{On the excursion theory for linear diffusions},
\emph{Jpn. J. Math.} \textbf{2} (2007), 97--127.
\doi{10.1007/s11537-007-0662-y}. Cited version \arx{math/0612687v1}.

\bibitem{SW}
F. \v{S}tampach and J. Waclawek,
\href{https://arxiv.org/abs/2608.26936v1}{Optimal fractional discrete Hardy inequalities on the half-line},\newline
\arx{2608.26936v1} (2026).

\bibitem{SW2}
F. \v{S}tampach and J. Waclawek,
\href{https://arxiv.org/abs/2610.31171v1}{Optimal Hardy weights for the fractional discrete Dirichlet Laplacian on the half-line},
\arx{2610.31171v1} (2026).

\bibitem{VK80}
I. E. Verbitsky and N. Ya. Krupnik,
Exact constants in theorems on the boundedness of singular operators in $L_p$ spaces with a weight and their application (Russian),
\emph{Mat. Issled.} (1980), no.~54, 21--35.
\end{thebibliography}
\end{document}